\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=246mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}\usepackage{xurl}
\usepackage[colorlinks=true,allcolors=MidnightBlue,bookmarksnumbered=true,pdfstartview=FitH]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Integral spherical classes and undecidable retractions on spin six-manifolds}}
\microtypesetup{expansion=false}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=2.1em}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\definecolor{ink}{RGB}{20,82,91}
\newcommand{\Z}{\mathbb Z}\newcommand{\F}{\mathbb F_2}
\newcommand{\Sp}{\mathrm{Sp}}\newcommand{\Spin}{\mathrm{Spin}}
\newcommand{\ind}{\operatorname{ind}}\newcommand{\Arf}{\operatorname{Arf}}
\newcommand{\red}{\rho_2}

\newcommand{\Q}{\mathbb Q}
\newcommand{\PP}{\mathbb P}
\newcommand{\Sq}{\mathrm{Sq}}

\date{1 January 2027}

\title[Spherical classes on spin six-manifolds]{Integral spherical classes and undecidable retractions on spin six-manifolds}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}

\begin{abstract}
On a closed connected spin six-manifold an integral two-class $a$ is
spherical exactly when $a^2=0$ and $48$ divides
$\langle p_1(TM)a,[M]\rangle$, with arbitrary fundamental group
and torsion. We classify simultaneous degree spectra and affine
families of retracting spheres. The least second Betti number for
undecidable retraction on a fixed closed simply connected smooth
six-manifold lies in $[7,63]$, unchanged by requiring stable
parallelizability and vanishing third homology. We characterize
attainment at seven by integral points on two types of del Pezzo
surface. For varying stably parallelizable simply connected sources of rank seven with free homology, $b_3=0$ and nonzero cubic radical, retraction
is Turing equivalent to computing elliptic curve ranks over $\Q$.
The arithmetic construction gives universal quartics with $38$ nonnegative or
$43$ integral unknowns. We also determine relative multiplicities,
prove sharp metric bounds and construct a one-ended open five-manifold
with $\Sigma^1_1$-complete retraction despite solubility on every
compact piece. One can take $H_3=\Q$. For $H_3=\Z[1/p]$
the restriction spectrum of every fixed finite list of spheres is computably enumerable.
\end{abstract}
\maketitle

\section{Detecting an integral pullback}\label{sec:spin}
Fix the oriented generator $u\in H^2(S^2;\Z)$. A class
$a\in H^2(M;\Z)$ is \emph{spherical} if $a=f^*u$ for some continuous
$f:M\to S^2$. Given a smoothly embedded two-sphere, the value of $a$
on it is the degree of the restriction of $f$. Thus a retraction
exists precisely when some spherical class takes the value one.
The implication back to a retraction uses homotopy extension.

\begin{theorem}[Integral spin criterion]\label{thm:spin}
Let $M$ be a closed connected smooth spin six-manifold. For every
$a\in H^2(M;\Z)$,
\[
 a\text{ is spherical}\quad\Longleftrightarrow\quad
 a^2=0\quad\text{and}\quad
 \langle p_1(TM)a,[M]\rangle\equiv0\pmod {48}.
\]
Every square-zero class becomes spherical on doubling. Every torsion
square-zero class is spherical, as is every square-zero class on a
manifold with torsion $p_1$.
\end{theorem}

For $H^1(M;\F)=0$ compare \cite[Theorem~5.4]{Ganz}. Here and below
$\F=\Z/2$. The new step is to detect the obstruction in $H^5(M;\F)$
by twisting the spin index by every real line. All these differences
vanish for a quaternionified complex line. For general quaternionic
lines they are essential and give a classification
(Theorem~\ref{thm:arf}). The corresponding surface invariant is
the bordism form of the Pontrjagin dual description of Brumfiel and
Morgan \cite[\S2.1]{BM}, compared explicitly in
Theorem~\ref{thm:bordism}.

\subsection*{The results}
The multiplier cubic, the degree-one slice, the case with a bound
on missing common divisors and fixed-source retraction examples
also occur in Ganz \cite[Theorems~4.1, 7.1, 8.1, Corollary~10.1 and
Theorem~10.2]{Ganz}. The arguments for the spin criterion, quadratic
realization and retraction examples in the first version appear in
drafts dated 4 December 2026.

Here we remove the common-divisor assumption and characterize
which families share a compact source. The unrestricted
classification uses the Diophantine definition of $\Z$ in $\Q$
of Bhargava and Burungale \cite[Theorem~A]{BB}. The bounds on
the minimum second Betti number are independent of this input.

Let $b_{\min}$ be the least $b_2$ of a fixed closed simply
connected smooth six-manifold on which retraction onto a marked
primitive two-sphere is undecidable as the homology class varies.
Our bounds and the first possible case are
\[
 \boxed{7\le b_{\min}\le63}\qquad
 b_{\min}=7\ \Longleftrightarrow\
 \mathcal U_X\text{ is undecidable for some }X
 \text{ in Theorem~\ref{thm:seven}}.
\]
Here $\mathcal U_X$ asks which integral linear forms take value
one on the integral cone over $X$. Only normal quartic and sextic
del Pezzo surfaces of the specified types enter. The upper bound
comes from reading the input as the position of one tile in a
finite computation. This also gives undecidability for a single
quartic equation in $37$ integer unknowns.

\begin{center}\small
\renewcommand{\arraystretch}{1.12}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}Xr@{}}
\toprule
Problem & Conclusion & Results\\
\midrule
Simultaneous degrees & All enumerable sets containing zero and closed under integer scaling. & \ref{spin:cones}, \ref{thm:rank}\\
Affine markings & Exactly the enumerable unions of integral affine hyperplanes. & \ref{thm:hyper}\\
Fixed source & Decision through rank six and a two-surface criterion in rank seven. & \ref{thm:smallrank}, \ref{thm:seven}\\
Varying source & With a radical in rank seven, the Turing degree of elliptic curve rank. & \ref{thm:rankoracle}\\
Metric cost & Sharp exponent $1/2$ on every finite complex. & \ref{thm:cost}\\
Relative multiplicity & Exact formula from the cubic and characteristic classes. & \ref{thm:count}--\ref{cor:count}\\
Open manifolds & Analytic completeness with $b_3=1$ in dimension five. & \ref{thm:open}, \ref{thm:rankone}\\
Diophantine equations & Universal quartics with $38$ nonnegative or $43$ integer unknowns. & \ref{lem:trigger}, \ref{cor:pairs}\\
\bottomrule
\end{tabularx}
\end{center}

Two geometric results explain the scope of the first theorem.
For oriented six-manifolds without a spin structure the remaining
secondary operation can distinguish manifolds with the same ring,
Pontryagin classes and Stiefel--Whitney classes, even for $\pi_1=\Z$
(Theorem~\ref{thm:twotori}). In higher dimensions the same modulus
tests compression of a map to $\mathbb CP^\infty$ into
$\mathbb CP^{m-1}$ on a $(2m+2)$-manifold under the relative spin
condition $w_2(TM)=m\red a$ (Corollary~\ref{cor:projective}).

\tableofcontents

\subsection{The real-line test}
A class $a$ is spherical exactly when its classifying map to
$\mathbb CP^\infty$ compresses into $\mathbb CP^1$.

Write $q:KU^0\to K\Sp^0=KO^{-4}$ for quaternionification. For a complex line $L$ with
$c_1(L)=a$ set $e=q(L-1)$. The fibration $S^2\to BU(1)\to B\Sp(1)$ identifies the desired
lift with a trivialization of $qL$, whose underlying complex bundle is $L\oplus L^{-1}$.
Stabilization gives a bijection on bundles over a six-complex since the first homogeneous space
in the stabilization is $\Sp(2)/\Sp(1)=S^7$. Thus the condition is precisely $e=0$.

\begin{lemma}\label{lem:fil}
For the skeletal filtration on $\widetilde{K\Sp}^{\,0}(M)$, the positive associated graded
groups in degrees $4,5,6$ are respectively $H^4(M;\Z)$, $H^5(M;\F)$ and $H^6(M;\F)$. The
spin pushforward detects the last group. Multiplication of a filtration-five class by
$R_v-1$, where the real line $R_v$ has $w_1=v$, pairs its degree-five component with $v\in
H^1(M;\F)$.
\end{lemma}
\begin{proof}
The coefficient groups of real $K$-theory give precisely these three positive-degree terms
on the total-degree-zero diagonal of the Atiyah--Hirzebruch spectral sequence. The
degree-four edge map is $c_2$ up to generator sign. Its only possible outgoing
differential is $d_2=\mathrm{Sq}^2\red$; the Wu formula and $w_2=0$ make this zero. The
incoming terms vanish. The map from a disk-supported top class followed by the spin
pushforward $p_!$ for $p:M\to\mathrm{pt}$ is the coefficient Thom isomorphism by excision.
Hence the full top $\F$ survives.

Every $v$ survives in the degree-one term for $KO^0$, represented by $R_v-1$. Its product
with the degree-five term has coefficient $\eta\cdot\eta=\eta^2\ne0$ in $KO_*$ up to Bott
periodicity. There are no outgoing differentials from degree five within dimension six. If
a first incoming boundary killed a nonzero $y\in H^5(M;\F)$, choose $v$ with $\langle
vy,[M]_2\rangle=1$ by duality. The product rule for that differential would make the top
class a boundary, a contradiction. This gives the stated pairing on the whole of $H^5$.
Compare Gahlen's cell decomposition \cite[\S7]{Gahlen}.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:spin}]
The primary condition is $c_2(qL)=-a^2=0$. It puts $e$ in filtration five. For every $v\in
H^1(M;\F)$ the $KO$-module identity for quaternionification gives
\[
 (R_v-1)e=q\big(((R_v)_{\mathbb C}-1)(L-1)\big).
\]
Since $c_1((R_v)_{\mathbb C})$ is torsion, the complex class inside
$q$ has zero rational Chern character and hence zero complex index.
Complexification preserves the spin Thom class, so quaternionification
commutes with spin pushforward. Thus $(R_v-1)e$ has index zero.
It lies in filtration six, where the index is injective.
By Lemma~\ref{lem:fil} the filtration-five component of $e$ pairs
trivially with every $v$, and Poincaré duality kills it.

On degree $-6$ coefficients $q:\Z\to\F$ is reduction modulo two by Bott periodicity. Thus
the sole remaining obstruction is
\[
 p_! e=\ind_{\mathbb C}(D\otimes(L-1))\bmod2
      =\frac{\langle4a^3-p_1(TM)a,[M]\rangle}{24}\bmod2 .
\]
The second equality is the spin index formula \cite{ABS,AS}. For $a^2=0$ the numerator
reduces to $-\langle p_1a,[M]\rangle$, necessarily divisible by $24$. Vanishing gives the
claimed modulus and the assertion about $2a$.
\end{proof}

The inverse image of a regular value of $f$ is a spin four-manifold with framed normal
plane and represents the dual of $a$. Its signature is $\langle p_1(TM)a,[M]\rangle/3$.
Rokhlin's theorem therefore gives the divisibility directly for spherical classes. The
factor of two is sharp even on simply connected manifolds with torsion-free homology. Wall
realizes $H^2=\Z a$, zero triple product, $b_3=0$, and $\langle p_1a,[M]\rangle=24$ by his
parity and congruence conditions \cite{Wall}.

The spherical subgroup is $2\Z a$. Taking $p_1=0$ instead leaves the cohomology ring fixed
and makes the entire lattice spherical. Li, Pan and Wu describe the secondary cohomotopy
operation in the simply connected spin case \cite[Prop.~4.4]{Li}. The explicit Pontryagin
number above evaluates the obstruction with unrestricted fundamental group.

\section{Twisting a spin structure and measuring its Arf invariant}
For a closed spin manifold let $\Spin(M)$ denote its affine space of spin structures over
$H^1(M;\F)$. For a function $A$ on it write $\Delta_v A(s)=A(s+v)-A(s)$. The additive
structure on quaternionic lines below is stable addition of reduced classes, transported
to lines by the stable range.
Gahlen \cite[Theorem~7.6]{Gahlen} computed the abstract group as
$H^4(M;\Z)\oplus H^5(M;\F)\oplus\F$. The point here is to recover
a line from intrinsic measurements on the affine space of spin
structures, without choosing a splitting.

\begin{theorem}\label{thm:arf}
On a closed connected spin six-manifold the assignments
\[
 E\longmapsto (c,A_E),\qquad c=c_2(E),\quad A_E(s)=\ind_{K\Sp,s}(E-\mathbb H)
\]
identify the group of quaternionic lines with the pairs consisting of $c\in H^4(M;\Z)$ and
a function $A:\Spin(M)\to\F$ satisfying
\[
 \Delta_v\Delta_w A(s)=\langle\red(c)vw,[M]_2\rangle .
\]
For fixed $c$, values on an affine basis of spin structures determine $E$.
\end{theorem}
\begin{proof}
Twisting by $v$ tensors the Dirac operator by the flat real line $R_v$. Taking two
differences inserts $(R_v-1)(R_w-1)(E-\mathbb H)$, which lies in top filtration. Its
leading term is the product of $v,w$ with $\red(c)$, by the nonzero coefficient product
$\eta^2$. This proves the formula. It is alternating because its diagonal is the evaluation of
$\mathrm{Sq}^1(\red(c)v)$, which vanishes by orientation. Lemma~\ref{lem:fil} realizes
every $c$.

The differences of two functions at the same $c$ are affine linear, and multiplying a
filtration-five class by $R_v-1$ recovers its linear part by Poincar\'e duality. Hence all
linear parts are realized, and the disk-supported generator changes the constant by one.
The same filtration gives injectivity, and additivity follows from the index.
\end{proof}
\par A normally framed closed oriented surface in $M$ gives a Pontryagin--Thom map $M\to S^4$.
The inclusion $S^4\to\mathbb HP^\infty$ classifies the corresponding line since its next
cell has dimension eight. The zero set of a transverse section has dual class $c_2$. Its
spin structure is induced by the ambient spin and the framing. Under
$\Sp(1)\subset\Spin(4)$ the difference of the two spinor bundles is the reduced
quaternionic defining bundle up to sign.

The spin pushforward of this Euler class therefore evaluates the surface spin index, which
is the Arf invariant \cite{AtSpin}. Thus the theorem also classifies framed surfaces up to
framed cobordism, by their homology class and these Arf evaluations.

For the identity map of an oriented torus choose bounding spin structures on both
coordinate circles. Write $v=(v_1,v_2)$ in the dual basis. Only the twist nonbounding on
both circles has Arf invariant one.
\[
 \begin{array}{c|cc}
 \Arf(s+v)&v_1=0&v_1=1\\ \hline
 v_2=0&0&0\\
 v_2=1&0&1
 \end{array}
 \qquad A(v_1,v_2)=v_1 v_2,\qquad
 \Delta_{(1,0)}\Delta_{(0,1)}A=1 .
\]
The mixed difference is the intersection pairing of these two circle classes. This
description only uses the mapped fundamental class and pullbacks of twists, so it extends
to maps into arbitrary finite complexes.

\begin{theorem}[Bordism form of Brumfiel--Morgan {\cite[\S2.1]{BM}}]\label{thm:bordism}
For every connected finite CW complex $X$, the spin bordism group $\Omega^{\Spin}_2(X)$ of
maps of closed spin surfaces is isomorphic to the group of pairs
\[
 z\in H_2(X;\Z),\quad A:H^1(X;\F)\to\F,\qquad
 \Delta_v\Delta_w A=\langle vw,\red z\rangle .
\]
The isomorphism sends $(f:F\to X,s)$ to $z=f_*[F]$ and $A(v)=\Arf(s+f^*v)$.
\end{theorem}

\begin{proof}
The quadratic refinement on a spin surface gives the second
difference \cite{Johnson}, and the twists extend over bordisms.
Gluing representative triangles and separating vertex links realizes
$z$ by a closed oriented surface. Choose any spin structure.

At fixed $z$ two admissible functions differ by an affine function.
An odd spin torus mapped to a point changes the constant.
Every $\gamma\in H_1(X;\F)$ lifts integrally since $H_0(X;\Z)$ is free.
Map a torus through its first circle along a loop representing the lift.
Use the bounding spin structure on the first circle and the nonbounding
one on the second. Twisting gives $A(v)=\langle v,\gamma\rangle$.
Disjoint union realizes all $2|H_1(X;\F)|$ affine changes.

The spin bordism spectral sequence bounds the kernel of the map
to $H_2(X;\Z)$ by the same number, since the coefficient groups
in degrees one and two are both $\F$. Thus every pair is realized
exactly once up to bordism.
\end{proof}

More precisely, Brumfiel and Morgan give the Pontrjagin dual of
\emph{reduced} spin bordism. In the present coordinates their character
$(p,v)$, with $p\in H^2(X;\mathbb R/\Z)$ and $v\in H^1(X;\F)$, evaluates by
\[
       \langle p,z\rangle+\tfrac12\big(A(v)-A(0)\big)
                 \quad\text{in }\mathbb R/\Z .
\]
Here $\tfrac12$ sends $1\in\F$ to $1/2\bmod\Z$.
The second difference in Theorem~\ref{thm:bordism} gives precisely
their cross term $\tfrac12 vw$ in the character group law.
The omitted constant $A(0)$ is the Arf summand over a point.
Thus the two descriptions encode the same classification.
The direct proof above supplies geometric representatives for all
affine changes without choosing a natural splitting.

If $X$ is a closed spin manifold of dimension $d\ge6$, fix an ambient spin structure.
General position realizes maps of surfaces by embeddings and bordisms by embeddings in
$X\times[0,1]$. The compatible normal spin framing on a surface is unique up to homotopy,
and extends across a bordism relative to its ends, because $\Spin(d-2)$ is $2$-connected.
Thus Theorem~\ref{thm:bordism} also gives the framed embedded-surface classification in
every such dimension.

\section{Sections of bundles and maps to projective space}\label{sec:high}

The modulus in Theorem~\ref{thm:spin} persists in all even dimensions
starting at six. The appropriate spin condition is a condition on the
difference of two bundles. Write $e$ for the integral Euler class.

\begin{theorem}\label{thm:section}
Let $M^{r+2}$ be closed, connected, oriented and smooth, $r\ge4$.
Let $V$ be an oriented real $(r-2)$-plane bundle and let $L$ be a
complex line with $c_1(L)=a$. Suppose
$w_2(TM)=w_2(V)+\red a$. Then $V\oplus L$ has a nowhere zero
section if and only if
\[
       e(V)a=0,\qquad
       \langle(p_1(TM)-p_1(V))e(V),[M]\rangle\equiv0\pmod{48}.
\]
\end{theorem}

\begin{corollary}\label{cor:projective}
Let $m\ge2$ and let $M^{2m+2}$ be closed, connected, oriented and
smooth. For $a\in H^2(M;\Z)$ with $w_2(TM)=m\red a$, one has
\[
 \boxed{\quad\begin{gathered}
 a=f^*c_1(\mathcal O(1))\\ f:M\to\mathbb CP^{m-1}
 \end{gathered}
 \quad\Longleftrightarrow\quad
 a^m=0,\quad 48\mid\langle p_1(TM)a^{m-1},[M]\rangle .\quad}
\]
Thus for every even $m$ this tests all classes on every spin $M$.
For odd $m$ it tests every integral lift of $w_2(TM)$.
\end{corollary}
\begin{proof}
A map as stated is equivalent to $m$ generating sections of $L$,
or one nowhere zero section of $L^{\oplus m}$. Set
$V=L^{\oplus(m-1)}$. The correction term is $(m-1)a^{m+1}$,
zero when $a^m=0$.
\end{proof}

\subsection{The characteristic surface}
We recall the oriented characteristic surface formula in the form
needed here \cite{FK,KT}. We include the bordism argument to track
the spin structure even when the ambient first homology is nonzero.

\begin{lemma}\label{lem:characteristic}
Let $Y$ be a closed oriented smooth four-manifold, $L$ a complex line
and $s$ a spin structure on $TY-L$. A transverse zero surface $Z$ of
$L$ inherits a spin structure $s_Z$ by cancellation. Then
\[
         8\Arf(Z,s_Z)\equiv
         \langle c_1(L)^2,[Y]\rangle-\sigma(Y)\pmod {16}.
\]
\end{lemma}
\begin{proof}
Both sides are additive, and the induced spin surface up to bordism
is unchanged by a transverse homotopy. First suppose the self-intersection
and the Arf invariant both vanish. Join components of $Y$ by connected
sum away from the zeros and join components of $Z$ by oriented tubes.
The tubes can be made by a bordism of zeros with line and relative
spin structure extending. Indeed the trace of the surface surgery
in $Y\times I$ defines its divisor line by gluing the normal disk line
to the trivial line on the exterior using the radial section. Its
restriction at the incoming end is the original line with section,
so the relative spin structure extends by the cylinder retraction.
Thus we may assume the nonempty surface connected.

Its normal plane is now trivial. On the exterior, trivializing $L$
by its section gives a spin structure. On $Z\times S^1$ this is the
product of $s_Z$ with a circle spin structure. To see the surface
factor use the derivative to trivialize $L$ on the tube in the same
frame as the normal plane and restrict to a fixed radial direction.
The winding of the section changes only the circle factor.
Since the Arf invariant vanishes, $Z$ bounds a spin three-manifold
$B$. Replace $Z\times D^2$ by $B\times S^1$ with the matching
circle structure. Both pieces have signature zero, so Novikov
additivity and Rokhlin's theorem give $\sigma(Y)=0\bmod16$.
For the empty surface this follows directly.

A line in $\mathbb CP^2$ has Arf invariant zero and contributes
$(1,1)$ to the pair of self-intersection and signature. Adding
signed copies reduces to self-intersection zero. In this kernel a
smooth plane cubic together with nine negatively oriented line
examples has signature $-8$. It must have Arf invariant one by the
preceding paragraph. Adding this example if necessary proves the
congruence in both cases.
\end{proof}

\subsection{Removing a zero surface}
\begin{lemma}\label{lem:remove}
Let $E$ be an oriented real $r$-plane bundle over $M^{r+2}$ as in
Theorem~\ref{thm:section}, with a spin structure on $TM-E$.
A transverse zero surface with its induced spin structure represents
zero in $\Omega_2^{\Spin}(M)$ exactly when $E$ has a nowhere zero section.
\end{lemma}
\begin{proof}
A homotopy to a nowhere zero section gives the bordism. Conversely,
embed a spin nullbordism $W^3$ of the surface over $M$ in $M\times I$,
with product collar at zero and missing the top. Relative general
position applies since $r+3\ge7$. The derivative identification of
the normal bundle with $E$ on the end extends over $W$.
In detail, writing $p:W\to M$ for projection, the difference
$\nu_W-p^*E=p^*(TM-E)+1-TW$ has a spin structure trivialized
compatibly on the end. Over a relative three-complex this gives
a stable identification since $B\Spin$ is $3$-connected. It is
realized in rank $r$ relative to the boundary by the stable range
for $SO(r)\to SO$.

Fibrewise collapse about $W$ gives a homotopy in the fibrewise
one-point compactification $S^E$ from the zero section to infinity.
Indeed use parallel transport along the normal tubes and send their
exterior to infinity. On the initial slice this collapse is homotopic
to the given section by linearization at the zeros and contraction
of the complement of zero in each compactified fibre. The section
itself contracts to zero. Thus the bundle of paths from zero to
infinity has a section.

The meridians give a map from the unit sphere bundle of $E$ to this
path bundle. On fibres it is the suspension unit
$S^{r-1}\to\Omega S^r$ up to the choice of a return path.
For $r\ge5$ it is $(2r-3)$-connected by Freudenthal, sufficient
in dimension $r+2$. For $r=4$ it is $5$-connected and also injective
on $\pi_5$, since looping the Hopf classifying map $S^4\to BS^3$
gives a left inverse on fibres up to homotopy. Lift over the
five-skeleton up to homotopy. The obstruction on each six-cell
maps to zero in $\pi_5(\Omega S^4)$ and is therefore zero already
in $\pi_5(S^3)$. This gives the required section in all ranks.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:section}]
Fix a spin structure on $TM-V-L$. First take the zero four-manifold
$Y$ of a transverse section of $V$, then the zero surface $Z$ of
a section of $L$ transverse on $Y$. On $Y$ we have
$TY-L=(TM-V-L)|_Y$ stably. Lemma~\ref{lem:characteristic} and
the signature theorem give, for every twist $v\in H^1(M;\F)$,
\[
  24\Arf(Z,s_Z+v|_Z)\equiv
  \langle(3a^2-p_1(TM)+p_1(V))e(V),[M]\rangle\pmod {48}.
\]
The homology image of $Z$ is dual to $a e(V)$. When it vanishes,
the $3a^2$ term drops out. Hence the two stated conditions are
exactly the vanishing of the pair in Theorem~\ref{thm:bordism}.
Lemma~\ref{lem:remove} finishes the proof.
\end{proof}

\section{The nonspin obstruction and two mapping tori}\label{sec:nonspin}

On a simply connected nonspin six-manifold the square is the only
obstruction. With fundamental group $\Z$ a
secondary operation can survive even when the integral cohomology is
torsion-free. We first give the criterion and then construct two such
manifolds with identical rings and characteristic classes.

\subsection{The secondary operation}

Put $K_j(A)=K(A,j)$ and
\[
 D(X)=H^5(X;\F)\big/\Sq^2\red H^3(X;\Z).
\]
Consider the composite
\[
 K_2(\Z)\xrightarrow{-\iota^2} K_4(\Z)
             \xrightarrow{\Sq^2\red} K_6(\F),
\]
where $\iota$ is the universal integral class. It is null by the Cartan
formula, and its nullhomotopy is unique up to homotopy since
$H^5(\mathbb CP^\infty;\F)=0$. For $a\in H^2(X;\Z)$ with $a^2=0$,
compare the pullback of this nullhomotopy with the one obtained by
applying $\Sq^2\red$ to a nullhomotopy of $-a^2$. Their difference
defines
\[
                         \Theta(a)\in D(X).
\]
Changing the second nullhomotopy before applying the operation adds
$\Sq^2\red z$ for $z\in H^3(X;\Z)$, since the operation commutes with
suspension.

\begin{theorem}\label{thm:nonspin}
On a closed connected oriented smooth nonspin six-manifold $M$,
\[
 a\text{ is spherical}\quad\Longleftrightarrow\quad
                  a^2=0\quad\text{and}\quad\Theta(a)=0 .
\]
Every square-zero class becomes spherical on doubling. More generally,
the possible second Chern classes of quaternionic lines on $M$ are
precisely the $c\in H^4(M;\Z)$ with $\Sq^2\red c=0$.
For each such $c$ the isomorphism classes form a torsor for $D(M)$.
\end{theorem}

\begin{proof}
Write $P_j$ for the $j$th Postnikov section of
$B\Sp(1)=\mathbb HP^\infty$. The inclusion of $S^4$ induces
isomorphisms on homotopy groups through degree six. Thus $P_4=K_4(\Z)$
via $c_2$, and $P_5$ is the homotopy fibre of $\Sq^2\red$.
Indeed, the first invariant is nonzero since a product with $K_5(\F)$
would give a nonzero class in degree five on $B\Sp(1)$, and
$H^6(K_4(\Z);\F)$ is generated by $\Sq^2\red\iota_4$.
Consequently maps to $P_5$ amount to a class $c$ and a nullhomotopy
of $\Sq^2\red c$. Loops of the map representing $c$ act on these
choices by $\Sq^2\red H^3(M;\Z)$.

The invariant $P_5\to K_7(\F)$ defining $P_6$ restricts on the
fibre $K_5(\F)$ to $\Sq^2\iota_5$. To see that the restriction is
nonzero, let $\eta_j:S^{j+1}\to S^j$ be the suspended Hopf map.
Otherwise the generator on $S^5$ would extend over
$S^5\cup_{\eta_5}e^7$ in $P_6$, by first extending into $K_5(\F)$.
This would give an extension into $B\Sp(1)$ by dimension, contrary
to $\eta_4\eta_5\ne0$ in $\pi_6(S^4)$.

Every map of $M$ into $P_5$ lifts to $P_6$ by dimension.
The choices over a fixed representative differ by $H^6(M;\F)$.
Vertical loops of that representative indexed by $b\in H^4(M;\F)$
change a lift by $\Sq^2 b$. Indeed the fibre action
$P_5\times K_5(\F)\to P_5$ pulls the invariant back to the sum of
its two restrictions, since there are no mixed terms in degree seven.
Looping the second term gives the assertion. By Wu's formula,
\[
 \langle\Sq^2 b,[M]_2\rangle=\langle w_2(TM)b,[M]_2\rangle .
\]
This takes both values, so $[M,P_6]\to[M,P_5]$ is bijective.
The classification follows since $M$ has dimension six.

For the quaternionification of a line the classifying map to $P_5$
uses exactly the universal nullhomotopy above. At $c=-a^2=0$ its
difference from the trivial bundle is $\Theta(a)$. Finally
$\Theta(na)=n^2\Theta(a)$ for $n\in\Z$. Indeed multiplication by
$n$ on $K_2(\Z)$ induces multiplication by $n^2$ on the square,
and the resulting universal nullhomotopies agree up to homotopy by
the same degree-five vanishing.
\end{proof}

\begin{proposition}\label{prop:period}
Let $X$ be a finite simplicial complex. Let $T$ be the exponent of
the $2$-primary torsion of $H^4(X;\Z)$, taking $T=1$ if this
subgroup vanishes, and put $N=\operatorname{lcm}(4,2T)$.
On the integral zero locus of the cup square, $\Theta(a)$ is an
effectively computable function of $a\bmod NH^2(X;\Z)$.
\end{proposition}
\begin{proof}
Use the simplicial cocycle models for Eilenberg--Mac Lane spaces.
The square is represented by $A\mapsto -A\smile A$ on integral
two-cocycles, and the next operation by
$C\mapsto\red C\smile_2\red C$ on integral four-cocycles.
The composite has a universal nullhomotopy depending only on
$A\bmod4$. Indeed it factors through $K_2(\Z/4)$, where the
mod-two class $x$ lifts modulo four and
$\Sq^2(x^2)=(\Sq^1x)^2=0$. Choose a five-cochain primitive there.
Its pullback to $K_2(\Z)$ gives the unique choice up to homotopy
used in defining $\Theta$. This finite computation uses only the
six-skeleton of the mod-four cocycle model, which is finite in each
degree.

Choose a representative $A$ of a residue class and set $C=-A\smile A$.
Use Smith normal form on the integer coboundary in degree three,
and let $J$ be its rational right inverse on the image, dividing
by the nonzero invariant factors in Smith coordinates. Set the
remaining coordinates to zero. When $C$ is exact, $JC$ is integral.
For two cochains $C,C'$ congruent modulo $N$ the Smith quotients
in the nonzero positions, whenever integral, agree modulo two.
Indeed the $2$-parts of the invariant factors divide $T$, since the
torsion in the cokernel of the coboundary is exactly that of $H^4$.
Thus one reads off $JC\bmod2$ from $C\bmod N$ for any exact lift,
by dividing each coordinate by the $2$-part of the corresponding
factor and reducing modulo two. Failure of this divisibility
excludes the residue. The vanishing of the free coordinates will
be tested by the exact square equation.

For an exact lift the second nullhomotopy is computed by extending
$JC$ from one end of $X\times I$, with zero at the other end, and
taking its coboundary. Applying the second operation to this prism
uses only the mod-two reduction just computed. Comparing it with the
first nullhomotopy gives the required class, by slanting with the
interval and taking the quotient by $\Sq^2\red H^3$.
All choices of residue representative give the same answer on
residues supporting an exact lift, since one can represent a class
in that residue by $A+NB$ for an integral cocycle $B$. No decision
on existence of an exact lift in the residue is needed to tabulate
the test. On residues where the computations do not define a
cocycle one may assign an arbitrary value.
\end{proof}

\subsection{Identical cohomology and characteristic classes}

\begin{theorem}\label{thm:twotori}
There are closed connected oriented smooth six-manifolds $M_0,M_1$
with $\pi_1=\Z$ and torsion-free integral cohomology, and an
orientation-preserving isomorphism of their cohomology rings matching
all Pontryagin and Stiefel--Whitney classes. In common coordinates
$H^2=\Z a\oplus\Z d$ they have $w_2=\red d\ne0$ and
\[
 \{c\in H^2:c^2=0\}=\Z a,\qquad p_1a=0.
\]
Their spherical classes are $\Z a$ on $M_0$ and $2\Z a$ on $M_1$.
\end{theorem}

\begin{proof}
The fibre of both mapping tori is
\[
 N=(S^2\times S^3)_b\ \#\ (S^2\times S^3)_x\ \#\
           S(\mathcal O(1)\oplus\mathbb R^2)_y ,
\]
where the last sphere bundle is over $\mathbb CP^1$.
Write $b,x,y$ for the base sections in $H_2(N;\Z)=\pi_2(N)$,
$b^*,x^*,y^*$ for their duals and $z_b,z_x,z_y\in\pi_3(N)$ for
the fibre spheres, oriented to be intersection-dual to the sections.
The stable tangent bundle formula gives $w_2(N)=\red y^*$.
Write $v:N\to S^2$ for projection after pinching to the first summand.

\smallskip\noindent\emph{Hopf twists.}
On a product summand use the diffeomorphism
$T(p,q)=(q p q^{-1},q)$ of the unit imaginary and unit quaternions.
All summand diffeomorphisms used below preserve orientation and are
isotoped to fix a gluing disk before extending by the identity.
The twist $T_b$ acts trivially on homology and satisfies
\begin{equation}\label{eq:hopftwist}
 (T_b)_*\xi=\xi+(b\cdot h\xi)\,\eta_b,\qquad
 \eta_b=b\circ\eta_2,\qquad \xi\in\pi_3(N),
\end{equation}
where $h$ is the Hurewicz map and $\eta_2$ is the orbit Hopf map.
Indeed $z_b$ acquires the Hopf component and the two other fibres
are fixed. The kernel of $h$ comes from the wedge of the base
two-spheres, on which $T_b$ acts trivially on homotopy classes.
For this description, each sphere bundle has cells of dimensions
$0,2,3,5$ with trivial three-cell attachment, as is also seen by
trivializing over the open base cell. Taking the connected sum joins
the lower skeleta at a point and attaches a single top cell.
Conjugation by an orientation-preserving diffeomorphism replaces $b$
throughout \eqref{eq:hopftwist} by its image.

By Barden's realization theorem \cite[Theorem~2.2]{Barden}, any
automorphism of $H_2$ preserving $w_2$ on these simply connected
five-manifolds is induced by an orientation-preserving diffeomorphism,
since their torsion linking forms are vacuous. Choose $B$ on the first
two summands carrying $b$ to $b+x$ and fixing $x$. On the last two
summands choose $R$ carrying $y$ to $y+x$ and fixing $x$. Set
\[
        K=BT_b B^{-1}T_b^{-1},\qquad g_0=R,\qquad g_1=RK .
\]
We will choose $R$ more precisely below without changing its homology
action. Both $g_i$ fix $b^*,y^*$ and induce the same shear on homology.

\smallskip\noindent\emph{Characteristic numbers.}
For a diffeomorphism $g$ fixing $c\in H^2(N;\Z)$, let $c_g$ denote
its unique extension to the mapping torus $M_g$, by the Wang sequence
and $H^1(N;\Z)=0$. Both numbers
\[
 \langle c_g^3,[M_g]\rangle,\qquad
 \langle p_1(TM_g)c_g,[M_g]\rangle
\]
are additive under composition in the stabilizer of $c$. Indeed, form
the bundle over a pair of pants with the two given monodromies.
The invariant class extends since the base retracts to a graph, and
the vertical tangent bundle restricts stably to the tangent bundles
on the boundary. Both characteristic numbers therefore sum to zero
with boundary signs. Since $K$ is a commutator in the stabilizer of
every $c\in\Z b^*+\Z y^*$, these numbers agree for $g_0$ and $g_1$.

For $g_0$ the product summand indexed by $b$ is stationary. Its
projection $v$ extends to $M_{g_0}$ and a regular fibre is
$S^3\times S^1$. Hence for $a=(b^*)_{g_0}$ and $d=(y^*)_{g_0}$ all
cubic numbers involving $a$ vanish, and $p_1a=0$. Indeed $d$ restricts
trivially to this regular fibre, whose normal bundle is trivial.

We can arrange $\langle d^3,[M_{g_0}]\rangle\ne0$. On the last two
summands take $C$ carrying $x$ to $x+2y$ and fixing $y$, again by
Barden's theorem. Composing $R$ with $CT_xC^{-1}$ changes the cubic
number by $\pm8$. In fact $C^*y^*=2x^*+y^*$, and for $T_x$ the
summands contribute separately. The mapping tori are glued along
$S^1\times S^4$ after removing $S^1\times D^5$ from each, so
degree-two classes can be supported off the tubes by relative
cohomology. The stationary summand contributes zero. On the product
summand the mapping torus of $T_x$ is the projectivization over
$S^1\times S^3$ of the complex two-plane bundle clutched by the
identity $S^3=SU(2)\to SU(2)$. Its $c_2$ evaluates to $\pm1$ by
transgression, equivalently by pullback of the Hopf bundle along the
smash quotient to $S^4$. The projective bundle formula gives cubic
number $\pm1$ for the fibre generator, as required.

\smallskip\noindent\emph{The rings.}
Put $M_i=M_{g_i}$. Both have fundamental group $\Z$. The Wang sequence
shows their integral cohomology is free, since the only nontrivial
actions are elementary shears in degrees two and three.
In degree two use $a,d$ for the common extensions. Poincar\'e duality
and the cubic calculation give $a^2=ad=0$, $d^3\ne0$ and the stated
square-zero locus. They also identify $p_1$ on the two manifolds.

For clarity, write $t$ for the base generator in degree one. The Wang
sequence in degree three gives two classes from the coinvariants of
$H^2(N)$, represented by $b^*,x^*$, and two lifts of the invariants
in $H^3(N)$, Poincar\'e dual on $N$ to $b,x$. The first pair are
Gysin images from a fibre. They span an isotropic summand and pair
with the lifts by the identity matrix, by the projection formula.
Adding a Gysin class to one lift makes the two lifts pair to zero.
Thus the middle pairings match, as do all products evaluated on
$t$ by restriction to the fibre. These pairings and the cubic
determine the full ring by duality, since $t^2=0$. Restriction in
degree two is injective also modulo two, so $w_2=\red d$.
The other Stiefel--Whitney classes agree by Wu's formulas.
$w_3=w_5=0$, $w_4=w_2^2$, and $w_6=0$ by the Euler characteristic.

\smallskip\noindent\emph{The obstruction.}
For any $f:N\to S^2$ with $f^*u=b^*$, there is a map
$A:N\to SU(2)$ with $f=A\cdot v$. Indeed the pulled-back Hopf circle
bundles are isomorphic. For corresponding points $q,q'$ in their
fibres the quotient $q'q^{-1}$ defines $A$. Write
$f_*z_y=m\eta_2$. As $v$ is constant there, $m$ is the degree of
$A$ on that fibre. It is even. Indeed $h(z_y)$ is dual to $w_2(N)$ modulo two. For the generator $s\in H^3(S^3;\F)$,
\[
 m\bmod 2=\langle w_2(N) A^*s,[N]_2\rangle
        =\langle\Sq^2 A^*s,[N]_2\rangle=0 .
\]
On the other hand $R_*z_x$ has Hurewicz image $h(z_x-z_y)$ by
intersection duality. Any difference from $z_x-z_y$ comes from the
two-spheres $x,y$ in the last two summands, hence is killed by $f_*$.
By \eqref{eq:hopftwist}, $K_*z_x=z_x+\eta_{b+x}$. Since $R$ fixes
$b+x$ and $f$ has degree one there,
\[
              f_*(g_1)_* z_x=f_*z_x+(1-m)\eta_2 .
\]
A map on $M_1$ representing $a$ would restrict to such an $f$ with
$f g_1\simeq f$, forcing $m=1$. This contradicts parity.
Theorem~\ref{thm:nonspin} now gives exactly $2\Z a$ on $M_1$,
whereas $v$ gives $a$ on $M_0$.
\end{proof}

\section{Integral quadrics as restriction degrees}\label{sec:quadrics}
Let $\mathcal C$ consist of closed simply connected smooth stably parallelizable
six-manifolds with free integral cohomology and $b_3=0$. For disjoint oriented two-spheres
$S_1,\ldots,S_k\subset M$ let $R(M;S_1,\ldots,S_k)$ be the set of vectors of degrees of
restrictions of maps $M\to S^2$.

For the multiplier construction and the degree-one slice compare
\cite[Theorems~4.1 and 7.1]{Ganz}. Here is a deduction from
Wall's theorem and Theorem~\ref{thm:spin}.

\begin{theorem}\label{thm:marks}
As the spheres and the manifold in $\mathcal C$ vary, these sets are precisely the
integral linear images of the integral zeros of finitely many homogeneous integral
quadrics. On prescribing degree $1$ on one additional sphere, the possible sets are all
computably enumerable subsets of $\Z^k$. For coordinate projections the marked spheres may
represent part of a basis of $H_2$. All these manifolds are rationally formal.
\end{theorem}
\begin{proof}
For necessity the sphere criterion identifies pullbacks with the integral zeros of the
cup-square equations. Evaluation on each marked sphere is linear. For the converse take
quadrics $q_j(x)$, introduce independent multipliers $y_j$, and prescribe the symmetric trilinear form
whose diagonal cubic is a sufficiently divisible integral multiple of $\sum_jy_jq_j(x)$.
Clear denominators in the polarization and multiply by $24$.

Wall's parity and mod-$24$ conditions then hold with $p_1=0$ and $b_3=0$ \cite{Wall}. On
this simply connected spin six-manifold, $p_1/2=0$ since $H^4$ is free. The stable spin
bundle is classified through dimension six by $p_1/2$. This gives stable
parallelizability. For the realized lattice the square-zero condition is vanishing of the
gradient of the prescribed cubic by Poincar\'e duality:
\[
 \partial_{y_j}\sum_i y_iq_i=q_j(x),\qquad
 q_j(x)=0\ \forall j\quad\Longrightarrow\quad\nabla\Bigl(\sum_jy_jq_j\Bigr)(x,0)=0 .
\]
Represent the desired linear functionals, extended by zero on the $y$'s, by Hurewicz and
smooth general position. They give disjoint embedded spheres with trivial oriented normal
bundles since $w_2(M)=0$. Miller's formality theorem applies \cite{Miller}.

For prescribed degree one, construct a finite integral Diophantine presentation by
Davis--Putnam--Robinson--Matiyasevich \cite{DPRM}, using four squares for nonnegative
witnesses. This is effective in an enumerator for the desired set. Introduce one coordinate per gate, homogenize with $h$,
and impose $hz=xy$ for multiplication, $h(z-x-y)=0$ for addition, and $h(z-ch)=0$ for a
constant $c$.

Requiring degree one on the sphere dual to $h$ is $h=1$, so each accepted affine witness
lifts and each lift has the prescribed output. Conversely enumeration of simplicial
approximations on finite subdivisions enumerates all degree vectors.
\end{proof}

\begin{proposition}[The entire cone]\label{prop:whole}
For $s$ equations $q_j$ in $n$ coordinates the manifold can be taken
with $b_2=n+s$ so that the \emph{entire} set of spherical classes is
$\{(x,0):q(x)=0\}$. The corresponding equality of square-zero sets
holds over every field of characteristic zero.
\end{proposition}
\begin{proof}
Use
$G=\sum y_jq_j(x)+H(y)$ with $H$ a general rational cubic.
On the projective open $y\ne0$ the linear system spanned by the first
term and all cubics in $y$ is basepoint free. Bertini in characteristic
zero gives a member smooth there over $\overline{\Q}$, and we may
normalize the first coefficient to one. If the first term is zero
take a smooth cubic in $y$ alone. Thus the gradient vanishes only
at $y=0$, where its remaining equations are the $q_j$.
Clear denominators and scale as above. This also covers the empty
list by taking the zero cubic. One can search for $H$ by checking
the gradient ideals on the charts $y_j=1$ for the unit ideal.
\end{proof}

Dimension six is sharp for undecidability in this simply connected class of source
problems. In dimensions through four a degree-two class is spherical precisely when its
square vanishes, by classification of quaternionic lines in this range. In dimension four
one integral inhomogeneous quadratic remains after imposing the linear marking equations,
decidable by Grunewald--Segal \cite{GS}. For a simply connected closed five-manifold,
$H^4=0$. The reduced quaternionification lies in the top $\F$ filtration.

For a spin manifold the index detects this term and the complex index is zero since
$KU^{-5}(\mathrm{pt})=0$. In the nonspin case $d_2=\mathrm{Sq}^2\red:H^3(M;\Z)\to
H^5(M;\F)$ is onto by the Wu formula since every mod-two degree-three class lifts as $H^4=0$.
Hence all degree-two classes are spherical and the decision reduces to linear algebra.

\subsection{The unrestricted classification}
We remove the assumption in \cite[Theorem~8.1]{Ganz} that all
vectors of sufficiently large common divisor must be present.

\begin{theorem}[Unrestricted degree vectors]\label{spin:cones}
For fixed $k\ge1$ the sets $R(M;S_1,\ldots,S_k)$ are precisely the
computably enumerable subsets $E\subseteq\Z^k$ containing $0$ and
closed under multiplication by every integer. One can fix the Betti
numbers in terms of $k$ alone and take the disjoint framed spheres
to represent part of a basis of $H_2(M;\Z)$ on a member of
$\mathcal C$. Allowing arbitrary compact smooth sources gives
exactly the same list.
\end{theorem}
\begin{proof}
For any compact smooth source, simplicial approximation enumerates
the vectors, constant maps give zero and postcomposition gives
all multiples. For sufficiency
we first arrange that a rational witness forces an integral answer.
Start with a Diophantine presentation of $E$ over $\Z$ \cite{DPRM}.
Impose integrality of the input and original witnesses over
$\mathbb Q$ by the Diophantine definition of $\Z$ in $\mathbb Q$
\cite[Theorem~A]{BB}. For the new rational auxiliaries use Miller's
common denominator construction \cite[Lemma~6.1]{RM}. Write each as
$u_j/D$ with
\[
 D=1+z_1^2+z_2^2+z_3^2+z_4^2
\]
and clear denominators. No rational point has $D=0$. Conversely
every positive common denominator is available with integral $z_i$
by the four-square theorem. Thus the rational and integral solution
sets both project onto precisely $E$.

Write the equations with addition and multiplication gates and
homogenize to degree two with a coordinate $h$. A product $a=bc$
becomes $ha=bc$, and a sum $a=b+c$ becomes $h(a-b-c)=0$.
Constants $a=c_0$ give $h(a-c_0h)=0$. For each output $t_i$ add
\[
                         h v_i=t_i^2 .
\]
At $h=0$ these last equations force $t=0$. At $h\ne0$ division
by $h$ gives a rational witness for $t/h$, hence $t/h\in E$ and
$t\in E$. Every $t\in E$ lifts integrally at $h=1$.
Theorem~\ref{thm:marks} now applies to the coordinate projection.
Using the universal enumerable relation with the enumerator index
specialized as a coefficient fixes the numbers of variables and
equations. The construction of the cubic form in that theorem then
fixes the Betti numbers.
\end{proof}

The arithmetic input can also be recovered from the classification.
For example consider the cone
\[
                  \{(h,hn):h,n\in\Z\}.
\]
If this occurs on a member of $\mathcal C$, impose the single
linear condition that the first degree be one on the rational
cup-square equations. The possible second degrees are precisely
$\Z$. Indeed clearing denominators gives an integral pair $(h,hn)$
with $h\ne0$, and every $(1,n)$ occurs. Thus this one realization
implies an existential definition of $\Z$ in $\Q$.

\section{Which families fit on one closed manifold?}\label{sec:families}

A bound on the Betti numbers survives. The possibility of using
one compact source for all spectra does not.

\begin{theorem}\label{thm:rank}
Let $E_i\subseteq\Z^k$, $i\in\mathbb N$, contain zero and be closed
under integer multiplication. The following are equivalent.
\begin{enumerate}
\item The $E_i$ occur on one compact smooth manifold with a computable
sequence of $k$-tuples of marked homology classes represented by spheres.
\item There is a computable table $f(n,i)\in\Z^k$ whose $i$th column
has range $E_i$ and whose rows, as functions of $i$, span a
finite-dimensional vector space over $\Q$.
\item They occur on one $M\in\mathcal C$ with computable frames of
disjoint embedded two-spheres, each frame part of an integral homology
basis.
\end{enumerate}
If the minimum row rank is $r$, every realizing compact source has
$b_2\ge r$. The Betti numbers needed in the last assertion can be
bounded in terms of $r,k$ alone.
\end{theorem}
\begin{proof}
Enumerate all simplicial representatives on subdivisions, repeating
the constant map. Each row of evaluations factors through the same
free degree-two cohomology lattice, giving the rank bound.

Conversely choose $r$ scalar columns (a marking index and a component)
separating the row span. The integral group generated by the rows
embeds in $\Z^r$, hence has a basis $b_1,\ldots,b_r$. Each basis
function is computable, being a fixed finite integral combination
of rows. The coordinates $c_n\in\Z^r$ of each row are computable
from the separating columns by linear algebra. The choices of these
finite constants need not be uniform in an index for the table.
Apply Theorem~\ref{spin:cones} to
\[
              \bigcup_n\Z c_n\times\{0\}^k\subseteq\Z^{r+k}.
\]
Use the first $r$ marks with coefficients $b_j(i)$ and add the
last $k$ marks as an identity block. This makes every tuple a frame.
Its range is exactly $E_i$ by closure under multiples.
General position provides disjoint representatives, and the last
assertion follows from Theorem~\ref{spin:cones}.
\end{proof}

\begin{proposition}\label{prop:nofixed}
No finite collection of compact smooth manifolds realizes even all
finite unions of subgroups of $\Z$ containing $2\Z$ by varying one
marked sphere.
\end{proposition}
\begin{proof}
On a fixed source there are finitely many parity functionals on
$H^2$. For each one, the subgroup generated by the spherical classes
where it takes value one has a finite generating list drawn from
those classes. Thus the gcd of the odd part of any nonempty odd
spectrum is attained by a bounded number of its members, uniformly
in the mark. For distinct odd primes $p_1,\ldots,p_m$ put $P=\prod p_i$.
In
\[
                  2\Z\ \cup\ \bigcup_{i=1}^m(P/p_i)\Z
\]
the odd part has gcd one, but each odd member misses at most one
of the primes. At least $m$ members are necessary.
\end{proof}

\subsection{Families with arbitrarily large missing divisors}
Here is a positive result with explicit polynomial marks. It and
the prime theorem below use only integer Diophantine representation.

\begin{lemma}\label{lem:veronese}
Let $Q$ be a finite system of integral homogeneous quadrics on $V$
and let $d\ge2$. The integral tensors
\[
                  kV^{\otimes d},\qquad Q(V)=0,\quad k\in\Z,
\]
with $V$ integral, form the full integral zero set of a homogeneous
quadratic system in the symmetric tensor coordinates.
\end{lemma}
\begin{proof}
Use one coordinate per degree-$d$ monomial without multinomial
factors. Impose the $2\times2$ minors of the first flattening and
the squares of the linearizations of every $Q_j$ times each
monomial of degree $d-2$. A nonzero tensor has a one-dimensional
column space. By symmetry it belongs to the tensor power of that
line, hence is a rational multiple of $V^{\otimes d}$ for a
primitive integral generator $V$. Its entries have gcd one before
multiplication, so the scalar is integral. Some monomial of degree
$d-2$ is nonzero on $V$, proving the assertion.
\end{proof}

\begin{theorem}\label{thm:powers}
Fix $m,k\ge1$. One $M\in\mathcal C$ has frames polynomial of degree
at most $m$ in $e$ whose spectra run through exactly the computably
enumerable sets closed under integer multiples and containing
$q^m\Z^k$ for every integer $q\ge2$.
\end{theorem}
\begin{proof}
Enumerate these sets $E_e$ by adjoining the required vectors and
taking all multiples. Homogenize an integer circuit for $x\in E_s$
with anchor $h$ and add $hw=s^2$, $hv_i=x_i^2$. On the tensor
coordinates of degree $m+1$ take the $k$ linear forms given by
\[
              B_e^m x_i,\qquad B_e=(1+3e)h-3s .
\]
Apply Lemma~\ref{lem:veronese} and Theorem~\ref{thm:marks}.
When $h=0$ we have $x=0$. If $|B_e|\ge2$ all values are in the
required set, and $B_e=0$ gives zero. If $|B_e|=1$ then
$\gcd(h,s)=1$ and $h\mid s^2$, whence $h=\pm1$.
Now $B_e/h\equiv1\bmod3$ gives $B_e/h=1$ and $s/h=e$.
Division by $h$ recovers an integral witness. Every desired value
occurs at $h=1,s=e$. Dummy coordinates forced to zero by their
squares supply an identity block as before.
\end{proof}
For $m=2$ every squarefree content can be omitted, even arbitrarily
far out. For example, the union of the required sublattices alone
omits every vector of nonzero squarefree content.

\subsection{One moving sphere}
For an embedding $j:S^2\to M$, let $E(M,j)=\{\deg(fj): f:M\to S^2\}$.
A particular sphere map extends precisely when its degree lies in
this set by homotopy extension.

\begin{theorem}\label{thm:prime}
On one $M\in\mathcal C$ there are two elements $P,Q$ of a homology
basis such that the framed spheres $j_e$ of class $P+eQ$ satisfy
\[
 E(M,j_e)=\{0\}\cup\{\pm n:n\text{ is a positive composite}\}
              \cup\{\pm p:p\in A_e\},
\]
where $A_e$ is a standard enumeration of the computably enumerable
sets of primes. For one fixed pair $(M,j)$, extension on prime inputs
is therefore halting-complete.
\end{theorem}
\begin{proof}
Use the same circuit and tensor construction with $m=k=1$,
replacing the input by a positive
variable $y$ testing $y$ composite or $y\in A_s$. Add
$h(y-2h)=\sum_{i=1}^4 u_i^2$ and retain $hv=y^2$.
Every nonzero value is $k' B_e y$ with $|y|\ge2|h|\ge2$.
If its absolute value is prime, $|B_e|=|k'|=1$, so the preceding
unit argument forces $s/h=e$ and yields an accepted prime.
Conversely $h=1,s=e$ realizes every accepted positive value, and
negation gives both signs. Two dummy zero coordinates with
coefficients $1,e$ make $P,Q$ part of a basis.
\end{proof}

\begin{corollary}\label{cor:prime-complexity}
For a fixed pair with complete prime trace, neither the least subdivision
depth of a simplicial witness nor its least Lipschitz constant for fixed
piecewise Euclidean metrics has a computable upper bound in the prime
input. Yet the inclusion splits after one suspension and over every
proper overring of $\Z$ in $\mathbb Q$.
\end{corollary}
\begin{proof}
A depth bound makes membership decidable by finite search. A Lipschitz
bound gives such a depth by subdividing until the image of each vertex
star has diameter below a Lebesgue number of the target open stars.
After suspension, pinch and take a Bézout combination of restriction
degrees $4$ and $9$. Over a proper overring some prime $p$ is invertible,
and the degree $p^2$ is available.
\end{proof}

\begin{corollary}\label{spin:comparison}
On a single closed simply connected stably parallelizable six-manifold,
inclusion and equality of extension-degree sets of primitive framed
spheres are $\Pi^0_2$-complete, even within a single affine family
whose members all split after suspension and over every proper overring
of $\Z$ in $\mathbb Q$.
\end{corollary}
\begin{proof}
Use the family $j_e$ of Theorem~\ref{thm:prime} for a standard
enumeration of the computably enumerable sets of primes. The two
relations on its degree sets are precisely inclusion and equality on
the prime traces. Each has a universal-existential definition by
comparing enumeration stages. For hardness fix one index listing all
primes. Given a machine, enumerate the $i$th prime when it halts on
input $i$. Containment of the full trace, equivalently equality with
it, tests totality. The common degrees $4,9$ and $p^2$ give the
splittings as in Corollary~\ref{cor:prime-complexity}.
\end{proof}

\subsection{A quantitative retraction bound}

Each unknown and each equation contributes one to the second Betti
number. The bounds below use a direct encoding of computation by
local transitions. Section~\ref{sec:arith} proves the arithmetic
statements independently of the topology.

\begin{proposition}\label{prop:upper}
Every computably enumerable subset of $\mathbb N$ occurs on a
degree-one slice with $b_2\le74$. Every computably enumerable
subset of $\mathbb N^2$ occurs on such a slice with $b_2\le81$.
In particular a single three-marked manifold suffices for a
universal relation on pairs.
\end{proposition}
\begin{proof}
Homogenize the second system of Theorem~\ref{thm:quartic}
with a coordinate $h$. Mark $h$ and the input $x$ and use
Theorem~\ref{thm:marks}. The cost is $2+43+29=74$.
For pairs $a,b$ represent the image under
\[
        p=a+b,\qquad x=4p^2+2p+b+1,
\]
using $p$ by substitution. Add this equation for $x$ and express
$8ab+3$ as a sum of three squares, equivalent to $ab\ge0$ by
Legendre's theorem. Thus the input coordinates are both nonnegative or both nonpositive. For $p=k\ge0$ the values fill the interval
$[4k^2+2k+1,4k^2+3k+1]$, and for $p=-k<0$ they fill
$[4k^2-3k+1,4k^2-2k+1]$. The latter lies strictly between the
positive-side intervals for $k-1$ and $k$. Hence the image set
selects exactly the intended pairs. This adds five variables and
two equations.
\end{proof}

For the fixed-manifold retraction examples, degree sets and splittings
compare \cite[Corollary~10.1 and Theorem~10.2]{Ganz}.

\begin{corollary}\label{cor:retract}
One $M\in\mathcal C$ with $b_2\le63$ admits a computably enumerable
complete retraction problem on an affine family of primitive
spheres. With $b_2\le68$ one can also require the spectra to be
$\Z$ and $\Z\setminus\{-1,1\}$ according to acceptance and rejection,
with all inclusions splitting after suspension and over every
proper overring of $\Z$ in $\Q$.
\end{corollary}
\begin{proof}
Use the homogenized equations of Lemma~\ref{lem:trigger}.
Take $E$ complete. The cost is $2+37+24=63$. For each integer $n$
take the primitive marking $(1+an)h-ax$ with $a$ as in the lemma.
Value one forces $h=1$ and $x=n$. Conversely every accepting witness at
$n$ lifts by setting $h=1$ and the multipliers equal to zero.
The lemma gives completeness already on a computable subsequence.

For the two spectra add just five coordinates $v,b,u_1,u_2,u_3$.
In the cubic of Proposition~\ref{prop:whole} add the term
\[
 h Q,\qquad Q=8vb+3b^2-u_1^2-u_2^2-u_3^2 ,
\]
and in the marking add $2v+3b$. The same Bertini argument with
general pure multiplier cubic excludes critical points with a
nonzero multiplier. At zero multipliers the new equations are
$Q=0$ and $h\nabla Q=0$, in addition to the original system.
Since $Q$ is nondegenerate, when $h\ne0$ the computation is
unchanged. At $h=0$ we have $x=0$. With $b=0$ we get all even
values. With $b\ne0$ the inequality $8vb+3b^2\ge0$ gives
$|2v+3b|\ge9|b|/4$. Taking $b=1$ and $v\ge0$ realizes every odd
value at least three, since $8v+3$ is a sum of three squares.
All old coordinates may be zero here. Negation supplies both signs.
Degree one is equivalent to retraction by homotopy extension.
The splittings follow as in Corollary~\ref{cor:prime-complexity}.
\end{proof}

\subsection{The exact sets of affine parameters}
The parameter domain matters in higher rank. Write $\mathbb N=\{0,1,\ldots\}$.

\begin{theorem}\label{thm:hyper}
For $t\in\Z^d$ mark a smoothly embedded sphere of class $P+\sum_i t_iQ_i$ on a
fixed compact smooth manifold. The possible sets of parameters
admitting retraction are exactly the computably enumerable unions
of integral affine hyperplanes, allowing the empty and full sets.
Here a hyperplane means the solutions of one integer linear equation
with a constant term. On restricting to $\mathbb N^d$ one obtains
\emph{every} computably enumerable set.

The realizations can be taken in $\mathcal C$, with $P,Q_1,\ldots,Q_d$
part of a basis. The spectra are $\Z$ on the set and
$\Z\setminus\{-1,1\}$ off it, with both splittings of
Corollary~\ref{cor:retract}. One affine family in $d+1$ parameters
suffices for all enumerable subsets of $\mathbb N^d$ by fixing
the first parameter. For $d=1$ this universal two-parameter family
can be taken with $b_2\le88$.
\end{theorem}

\begin{proof}
Each map to $S^2$ gives one integral affine function of $t$.
Equating it to one gives the required hyperplane, and simplicial
approximation enumerates the functions.

Conversely let $a_0+\sum a_i t_i=0$ range over a computably
enumerable list. Homogenize an integer circuit for membership of
$a=(a_0,\ldots,a_d)$ in the coefficient list with anchor $h$,
adding $hw_i=a_i^2$ for every $i$. Use the marking
\[
                    h+3\Big(a_0+\sum_i a_i t_i\Big).
\]
Value one forces $h=\pm1$ since every prime dividing $h$ divides
every $a_i$, and $h=0$ gives only zero. Thus $h=1$ modulo three
forces $h=1$, recovering a listed equation satisfied at $t$.
Every such equation gives a lift. Add the five coordinates and the cubic
term of Corollary~\ref{cor:retract} and its term $2v+3b$.
At $h=0$ these give precisely the nonunits. Use
Proposition~\ref{prop:whole} and add the first $d+1$ multiplier
coordinates to the constant and linear coefficients respectively.
They vanish on the entire spherical locus and supply an identity
block. Zero equations may be appended if needed.

To isolate $s\in\mathbb N^d$ inside the orthant put
$p=\sum s_i$, $B=p+2$, and take the single equation
\[
 B^{d-1}\sum_{i=1}^d t_i+\sum_{i=2}^d B^{i-2}t_i
   = B^{d-1}p+\sum_{i=2}^d B^{i-2}s_i .
\]
The right side is less than $B^{d-1}(p+1)$, so $\sum t_i\le p$.
Uniqueness of base-$B$ digits forces $t=s$.
Apply this to the universal enumerable relation including its index.

For the numerical bound take a universal enumerable set of pairs
$(a,b)$ of nonnegative integers, and put $p=a+b$.
Use the encoding $x=4p^2+2p+b+1$ and the degree-one model of
Proposition~\ref{prop:upper}. Add $hw=x^2$ and the five coordinates
of Corollary~\ref{cor:retract}. For input $(e,t)$ take
\[
          h+3\big((e+t)(4p+2h)+th+h-x\big)+2v+3b',
\]
where $b'$ denotes the extra coordinate called $b$ there.
Every prime dividing $h$ divides $x$ and then $p$ except possibly
the prime two. The coefficient $4p$ also vanishes modulo two.
At $h=0$ both $x,p$ vanish. Thus value one forces $h=1$, and then
$(4p+2)(e+t)+t=(4p+2)p+b$.
It follows that $e+t\le p$, and reduction modulo $4p+2$ gives
$t=b$ and $e=a$. Conversely this pair gives value one.
The multiplier coordinates supply the basis block as before,
so the cost is $81+2+5=88$.
\end{proof}

\section{Ordinary degrees over an aspherical base}
\begin{theorem}\label{thm:asph}
Let $B$ be any closed connected oriented smooth aspherical four-manifold, and let
$S\subseteq\Z$ be the image of the integral zeros of homogeneous integral quadrics under
an integral linear functional. There is a closed connected oriented smooth six-manifold
$P$ and a map $g:P\to B$ inducing an isomorphism of fundamental groups such that
\[
  \{\deg(f,g):f:P\to S^2\}
       =D(P,S^2\times B)=S .
\]
In particular one can take $B=T^4$. If $B$ is spin, $P$ can be taken spin.
\end{theorem}
\begin{proof}
In the construction of Theorem~\ref{thm:marks} choose a framed
sphere representing $\ell$ and evaluating to zero on all multiplier
classes. Replace its tube in $M$ by a punctured product, writing
\[
 C=M\setminus(S^2\times\operatorname{int}D^4),\qquad
 P=C\cup_{S^2\times S^3}\bigl(S^2\times(B\setminus\operatorname{int}D^4)\bigr).
\]
Extend the projection to $B$ over $C$ by contracting the boundary
projection in the ball along a collar. Codimension four makes $C$
simply connected. Thus $g_*$ is an isomorphism by van Kampen, and
every $h:P\to B$ factors up to homotopy as $\phi g$ by asphericity.

By the Thom sequence $f^*u|_C$ lifts uniquely to $a\in H^2(M;\Z)$
with $a^2$ a multiple of the marked sphere's dual. Pairing with the
multipliers gives $q_j(x)=0$ for its input coordinates $x$. A fibre
in the product piece is parallel to the marked sphere, so
$\deg(f,h)=\deg(\phi)\ell(x)\in S$ by homogeneity.
Conversely every zero $x$ gives a spherical class $(x,0)$ on $M$.
Pull it back by the map $P\to M$ fixing $C$ and mapping the punctured
base into the ball relative to its boundary. This realizes $\ell(x)$
over $g$. Spin structures glue along the simply connected boundary.
\end{proof}

\begin{corollary}[A fixed aspherical factor]\label{spin:ordinary}
For each closed connected oriented smooth aspherical four-manifold
$B$, the sets $D(P,S^2\times B)$, as the closed connected oriented
smooth six-manifold $P$ varies, are exactly the computably enumerable
subsets of $\Z$ containing zero and closed under all integer multiples.
The same list is obtained using only maps inducing an isomorphism
on fundamental groups, with $P$ chosen as in Theorem~\ref{thm:asph}.
For spin $B$ one may restrict to spin sources.
\end{corollary}
\begin{proof}
Finite triangulations and simplicial approximation enumerate degrees.
Postcomposition on $S^2$ supplies all multiples. For the converse
combine Theorems~\ref{spin:cones}, \ref{thm:marks} and \ref{thm:asph}.
All pairs $(f,g)$ in the last construction induce the same
isomorphism on fundamental groups.
\end{proof}

The unrestricted list is unchanged even for closed connected oriented
\emph{topological} six-manifold sources. Indeed a fixed such source
is a retract of a finite polyhedron, by embedding it in Euclidean
space and taking a finite polyhedral neighbourhood inside a
neighbourhood of retraction. Enumerate maps from this polyhedron
to the target and evaluate on the fixed image of the fundamental
class. Every map from the source occurs by composition with the
retraction.

\section{The minimum second Betti number}\label{sec:smallrank}

To bound the minimum in \cite[Question~30.1]{Ganz}, we study the
projective singular locus of the cup cubic before imposing the
inhomogeneous degree conditions.

\begin{theorem}\label{thm:smallrank}
On every closed connected oriented smooth six-manifold with
$b_2\le6$, simultaneous restriction degrees on any finite list of
marked two-spheres are decidable. There are no restrictions on the
fundamental group or torsion. The algorithm takes the triangulation
and markings. In the spin case the integral cup products, first
Pontryagin class and markings suffice.
In particular $b_{\min}\ge7$.
\end{theorem}

Write $V=H^2(M;\Q)$, $F(x)=\langle x^3,[M]\rangle$, and let
$L$ evaluate on the markings. For a nonzero prescribed vector $d$ put
$W=L^{-1}(\Q d)$, after checking $d\in L(V)$. Write
$R=\{v\in V:\partial_v F=0\}$, with vanishing as a polynomial.
\begin{corollary}\label{cor:essentialrank}
Without a bound on $b_2$, the same decision holds if
$\dim(V/R)\le5$, or if $\dim\ker L\le3$, or if
$\dim\ker L=4$ and $F|_W\ne0$.
\end{corollary}

\subsection{The possible directions}
For a cubic $G$ let $Z(G)$ denote the reduced projective zero locus
of its first partials. We only need a finite cover of its rational
points by subvarieties contained in it.

\begin{lemma}\label{lem:smallgeometry}
For a rational cubic in at most six variables such a cover can be
computed using linear spaces, quadrics in linear spaces, geometrically
integral curves of geometric genus at most one, and two further
possibilities in $\PP^5$,
\[
 \text{the Veronese surface},\qquad
 \text{a cone over a rational normal quartic}.
\]
The descriptions are geometric, allowing rational forms.
In at most five variables all curves needed have genus zero.
For a nonzero cubic in five variables every piece except a possible
rational normal quartic lies in a proper linear subspace.
\end{lemma}

\begin{proof}
Work first over $\overline{\Q}$. The zero cubic gives the whole space.
Let $X$ be a positive-dimensional irreducible component spanning
$\Lambda=\PP^r$. If $G|_\Lambda=0$, at most $5-r$ normal derivatives
cut out $Z(G)\cap\Lambda$. Thus in a hyperplane $\PP^4$ we have
at most one quadric. In $\PP^3$ two independent quadrics containing
a spanning irreducible curve have no common factor, since a reducible
quadric cannot contain it. The curve has degree at most four by
B\'ezout and genus at most one by Castelnuovo's bound. In the plane
a proper spanning curve cut out by quadrics is a conic.
With at most five variables only one normal derivative is available
in $\PP^3$.

Suppose $G|_\Lambda\ne0$. Choose a general smooth $p\in X$ and write
\[
 G|_\Lambda=tQ(y)+C(y),\qquad p=[1:0].
\]
The polar $Q$ is nonzero because $X$ spans $\Lambda$.
Projection from $p$ has nondegenerate image closure $Y$ in
$\PP^{r-1}$, with
\[
 Q=C=0,\qquad t\nabla Q=-\nabla C.
\]
Thus $Q$ is irreducible. Away from its vertex the last equation
determines $t$, so the projection is birational. Also $Q\nmid C$,
since otherwise $X$ lies in the hyperplane $t+C/Q=0$.
Consequently $Y$ lies in the singular locus of the complete
intersection $(Q,C)$. This excludes $r\le3$. For $r=4$ the
intersection is a curve of degree six, generically nonreduced along
$Y$. Hence $\deg Y\le3$ and $\deg X=1+\deg Y\le4$.
A spanning curve of this degree is a rational normal quartic.

It remains to consider $r=5$. If the singular locus is a curve,
Laza's classification \cite[Proposition~6.9]{Laza} gives degree at
most six for $X$, hence genus at most one. In higher dimension
\cite[Proposition~6.5]{Laza} gives the two displayed surfaces as
the entire singular locus, or a plane or quadric surface in that
locus. We check that the last alternative precludes any spanning
component, including one of smaller dimension.

For a singular plane $y=0$ write
$G=\sum_{i=1}^3 x_i q_i(y)+g(y)$, with three $y$-variables.
The projection of a spanning component would span the $y$-plane
inside the common zeros of the $q_i$. If some $q_i\ne0$, they are
multiples of one irreducible conic. The cubic then uses at most
four variables. If all vanish it uses at most three. In either case
its singular locus is a cone over the lower-dimensional locus,
with no spanning component by the preceding argument.
For an irreducible singular quadric surface $q(x)=0$ in
$y=z=0$, the cubic vanishes on its span by the secant lines.
The two normal derivatives on the span are multiples of $q$.
If both vanish there is a singular plane. Otherwise change coordinates
to write
\[
 G=yq(x)+y^2\ell_1(x)+yz\ell_2(x)+z^2\ell_3(x)+g(y,z).
\]
Where $y\ne0$, the $x$-derivatives determine $x$ modulo the
radical of $q$ as a linear combination of three fixed vectors
with coefficients $y,z,z^2/y$. Since $q$ has rank at least three,
the vectors $(x,y,z)$ so obtained span a space of dimension at most
four. This rules out a spanning component.

For descent, replace each component not defined over $\Q$ by
the intersection of its conjugates and decompose again.
This preserves its rational points and lowers dimension.
For curves and linear spaces it gives only finite sets or linear
spaces. For quadrics, take the intersection of their spans first.
It has dimension at most three unless all spans are the same
$\PP^4$, in which case the single normal equation allows only
one irreducible quadric there. In dimension at most three the same
degree-four argument works for arbitrarily many quadrics, by taking
two independent ones on the span of each nonlinear curve component.
In at most five variables the spans of distinct conjugate quadric
surfaces intersect in dimension at most two, since a common
$\PP^3$ would again allow only one equation.
The two exceptional surfaces are already defined over $\Q$ since
each is the entire reduced locus. All these operations use factorization,
geometric irreducible decomposition and linear algebra over number fields.
\end{proof}

\subsection{Integral points on the cones}
We impose integral affine linear equations and arbitrary prescribed
residue classes on the integral vectors in each cone.
Linear spaces and single quadrics are handled by Smith normal form
and the algorithm of Grunewald and Segal \cite{GS}. We give the
details for the other pieces, where passing from directions to
integral vectors is essential.

\begin{lemma}\label{lem:smallarithmetic}
The test is decidable on each cone in Lemma~\ref{lem:smallgeometry}
if some equation is $D(x)=a$ with $D$ linear and $a\ne0$.
Only the genus-one case needs this last condition.
\end{lemma}
\begin{proof}
For a curve of geometric genus one, the slice $D(x)=a$ is empty
or an affine curve of the same geometric genus. Project it
birationally to a plane by two integral linear forms. Indeed, take a
nonconstant coordinate and then a primitive element for the resulting
finite separable function field extension, given by a general integral
linear combination of the coordinates. One can search for the forms
and an inverse by polynomial identities. Baker and Coates \cite{BC}
compute all integral points on the plane image closure.
The fibres on the original affine curve are finite and can be solved
by elimination. Test the further conditions on this finite list.

For genus zero, treat singular points separately and compute the
normalization. Its anticanonical conic has a decidable rational
point test. In the split case parametrize over $\Q$ by a tuple
$P(u)$ of integral binary forms of the same positive degree,
without a common projective zero. The Veronese surface also has
such a parametrization, now by ternary quadrics. Indeed
$\omega^{-1}\otimes\mathcal O(-1)$ on the surface descends the
linear system of lines on $\PP^2$, so it identifies the surface
over $\Q$ with $\PP^2$. One may search for a rational projective
change taking the standard Veronese surface to the given one.

In both parametrizations the homogeneous Nullstellensatz gives
integers $N,m>0$ such that $Nu_i^m\in(P_j)$ over $\Z$ for each $i$.
Hence $\gcd_j P_j(u)$ divides $N$ for primitive $u$. All integral
vectors on the parametrized directions are therefore exactly
\[
 x=\frac{k}{N}P(u),\qquad k\in\Z,\quad u\in\Z^s,
 \qquad kP(u)\equiv0\pmod N .
\]
Primitivity of $u$ is dispensable in this formula. Integrality and
all further congruences are finite residue tests on $(k,u)$.

If all right sides vanish, impose the homogeneous linear equations
on the projective directions first. A proper section of a curve is
finite and a proper section of the Veronese surface reduces on
$\PP^2$ to lines, conics and points. Parametrize the resulting
rational curves in the same way. Once only residues remain, finite
search suffices. The origin is always tested separately.

Otherwise $k\mid Na$. For any other equation $D'(x)=a'$ impose
$aD'-a'D=0$ on the directions first. As above this either leaves
the variety unchanged or reduces its dimension. For a fixed
nonzero $k$ we are left with
\[
 D(P(u))=Na/k .
\]
For ternary quadrics apply \cite{GS} after substitution of the
allowed residues. For a binary form, factor over $\Q$ and assign
to each primitive integral factor a signed divisor of the nonzero
right side. Two distinct factors force finitely many directions,
by raising their prescribed values to a common degree and eliminating
the scale. A single factor of degree at most two is handled by
linear algebra or \cite{GS}, and one of higher degree by Baker's
effective Thue theorem \cite{Baker}.

Finally the vertex of the quartic cone is its unique singular point,
hence rational. Split off a primitive generator in the integral
lattice. Eliminating that coordinate from the linear equations
and residue conditions leaves linear equations and congruences on
the cone over a genus-zero curve. The case of zero right sides
above is needed precisely because elimination may remove the
inhomogeneous equation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:smallrank} and
Corollary~\ref{cor:essentialrank}]
Zero degree data are realized by a constant map. Otherwise split
off the torsion of $H^2(M;\Z)$ and enumerate its possibilities.
The torsion part of the square in $H^4(M;\Z)$ depends only on
residues modulo its torsion exponent. The free part vanishes exactly
when $\nabla F=0$ by Poincar\'e duality. Theorem~\ref{thm:spin}
adds one congruence in the spin case. In the nonspin case apply
Theorem~\ref{thm:nonspin} and the finite residue test of
Proposition~\ref{prop:period}. The Stiefel--Whitney class $w_2$ is
computable by Wu's formula. In the spin case the rational Pontryagin
class, which suffices for these integral evaluations, is computable
from a smooth triangulation by the local formula of Gaifullin
\cite{Gaifullin}.
The two lemmas now prove the theorem.

For $\dim(V/R)\le5$, split off the saturated radical lattice.
Eliminating its coordinates leaves linear equations and congruences.
No genus-one curve occurs in the quotient, so the second lemma
applies even if all remaining right sides vanish.
Finally $\dim\PP(W)=\dim\ker L$. The restricted gradient equations
are quadrics on $\PP(W)$. In dimension at most three the first
lemma's argument for arbitrary quadrics gives only linear spaces,
quadrics and curves of genus at most one. In dimension four, if
$F|_W\ne0$, first impose the derivatives tangent to $W$.
Their locus consists of pieces in proper subspaces and possibly a
rational normal quartic. The remaining quadrics cut the latter in
a finite set unless they vanish on it, and the proper subspaces
are covered by the previous case.
\end{proof}

\subsection{The minimum is independent of the tangential restrictions}
\begin{theorem}\label{thm:samerank}
The least $b_2$ for undecidable retraction on primitive sphere
classes is the same for closed simply connected smooth six-manifolds
as for members of $\mathcal C$. This common minimum lies in $[7,63]$.
More generally, on any fixed closed connected oriented smooth
six-manifold, simultaneous restriction with a primitive prescribed
degree vector reduces to a finite disjunction of the same tests on
fixed members of $\mathcal C$ of the same $b_2$. Their cup cubics
are rationally equivalent to the original up to a scalar, and their
integral triple products can all be taken even.
\end{theorem}

\begin{proof}
Write $\Lambda=H^2(M;\Z)/\mathrm{torsion}$. By
Theorem~\ref{thm:spin}, Theorem~\ref{thm:nonspin} and
Proposition~\ref{prop:period}, the images of the spherical classes
are precisely
\[
 \{x\in\Lambda:\nabla F(x)=0,\ x\bmod N\in A\}
\]
for some fixed $N\ge2$ and $A\subseteq\Lambda/N\Lambda$.
Indeed take a common period for the secondary test or the index,
and for the torsion part of the square. Take the union over all
possible torsion lifts in a fixed splitting.

For each $r\in A$ take the full rank lattice
$\Lambda_r=N\Lambda+\Z\widetilde r$, with $\widetilde r$ any lift.
Realize a sufficiently divisible multiple of $F|_{\Lambda_r}$ on
a member $M_r$ of $\mathcal C$ by Wall's theorem as in
Theorem~\ref{thm:marks}. Multiplying once more by two makes the
integral triple products even. The spherical classes on $M_r$ are
exactly the vectors of $\Lambda_r$ with $\nabla F=0$, since
$\Lambda_r$ spans the original rational space.

Let $L:\Lambda\to\Z^k$ be the current markings and $d$ the prescribed
primitive vector. Retain just those $r$ for which $Lr=d\bmod N$.
Then
\[
 \boxed{\quad x\in\Lambda_r,\quad Lx=d
               \quad\Longrightarrow\quad x=r\bmod N .\quad}
\]
Indeed $x=tr\bmod N$ implies $(t-1)d=0\bmod N$, hence $t=1\bmod N$
by primitivity. Thus it suffices to test $L|_{\Lambda_r}$ on each
retained $M_r$. Conversely every original solution lies on one
such lattice. These restricted markings have disjoint embedded
representatives by simple connectivity and general position.

For one marking and $d=1$ each retained functional is primitive
provided the original one is. Its image contains $N$ and a number
congruent to one modulo $N$. A nonprimitive functional cannot give a
retraction. If all the finitely many primitive retraction problems
on the $M_r$ were decidable, so would be the original one. This
proves equality of the minima, including the extra requirement of
even triple products. The bounds follow from
Theorem~\ref{thm:smallrank} and Corollary~\ref{cor:retract}.
\end{proof}

\subsection{An obstruction to undecidability in every rank}
\begin{theorem}\label{thm:fixedsource}
Fix a closed connected oriented smooth six-manifold. Suppose that
$Z(F)(\Q)$ is covered by finitely many subvarieties of $Z(F)$ defined
over $\Q$, each a linear space, a quadric, or a projective cone over
a geometrically integral curve or a Veronese surface. Allow an empty
vertex and curves of any genus. Then simultaneous restriction is
decidable for all markings and degree vectors on this fixed manifold.

In particular this holds whenever $\dim(V/R)\le6$, regardless of
$b_2$. If $b_2=7$ and retraction is undecidable, the cubic has zero
radical and its projective singular locus must have a component
of dimension at least two.
\end{theorem}
\begin{proof}
Split off each rational vertex by a lattice basis and eliminate its
coordinates as in Lemma~\ref{lem:smallarithmetic}. For the fixed
curves treat singular points separately. For genus at least two the
rational directions are a finite list by Faltings's theorem
\cite{Faltings}. This list may be built into the algorithm for
the fixed source. By the two lemmas, only one case still needs
attention, a genus-one curve with homogeneous linear conditions
and variable congruences. Proper linear sections give finite lists
by elimination.

If the normalization has a rational point, fix an origin and a
finite list of generators of its elliptic curve $E(\Q)$ by
Mordell--Weil \cite[Ch.~VIII]{Silverman}. Otherwise there is nothing
to test. Let $f:E\to\PP^s$ be the normalization map. For each
prime power $p^a$ in the modulus, reduction of $f(P)$ in primitive
$p$-integral coordinates defines a locally constant map on the
compact group $E(\Q_p)$ into $\PP^s(\Z/p^a\Z)$. An open subgroup
preserves its fibres, by compactness and continuity of translation.
Hence some positive multiple of every generator preserves all
these reductions.

One can find such a multiple. For each candidate $m$ and generator
$G$, take the projective graph of
$P\mapsto(f(P),f(P+mG))$, including the coordinate $P$.
Search modulo increasing powers of $p$ for a level admitting
no solution of the cleared graph equations with distinct last
two reductions modulo $p^a$. Require a unit in each coordinate
block. Compactness gives a certificate at a finite level whenever
$m$ works. Dovetail this search over $m$ for all the generators
and primes at once. Enumerate generator coefficients modulo a
successful $m$. Each resulting rational direction contributes
all integer multiples of a primitive integral representative.
The residue set of these multiples depends only on the projective
reductions, by the Chinese remainder theorem. This completes the test.

Apply Lemma~\ref{lem:smallgeometry} in the quotient by $R$ to
obtain the rank assertion. If the entire singular locus has
dimension at most one, its components defined over $\Q$ and the
finite intersections of distinct conjugate curves suffice.
\end{proof}

Theorem~\ref{thm:smallrank} is uniform in the manifold. Theorem~\ref{thm:fixedsource}
uses finite arithmetic data attached to a fixed list of curves.
The distinction matters when a vertex absorbs the prescribed degree
and removes the last inhomogeneous equation.

\subsection{The geometry in seven variables}\label{sec:rankseven}

Two surface models suffice at the next rank. One comes from two
normal derivatives on a four-plane. The other comes from a cubic
singular along a surface spanning the ambient six-space.
For the smooth sextic model and its determinantal secant cubic
see Dolgachev \cite[Theorem~8.4.1]{DolgachevCAG}. Ciliberto and
Russo \cite[\S9]{CilRus} study surfaces of minimal secant degree.
Here we recover the cubic from its singular locus, allowing singular
components and determining the other components at the same time.
We first work over $\overline{\Q}$ and then descend.

\begin{lemma}\label{lem:sextic}
Let $F$ be a cubic in seven variables with zero radical. Suppose
$Z(F)$ has an irreducible component $X$ of dimension at least two
spanning $\PP^6$. Then $X$ is a surface and $F$ is the determinant
on a seven-dimensional subspace $W$ of the $3\times3$ matrices.
The pencil $\PP(W^\perp)$ of linear equations contains no rank-one
matrix. The entire reduced locus $Z(F)$ is the rank-one section of
$\PP(W)$. It is either a rational normal quintic scroll and a plane,
or the normal sextic surface
\begin{equation}\label{eq:cyclicsection}
 \{([u],[v])\in\PP^2\times\PP^2:
              u^{\mathsf t}v=u^{\mathsf t}A v=0\},
 \qquad ([u],[v])\longmapsto[uv^{\mathsf t}],
\end{equation}
where $A$ is cyclic, meaning that its minimal polynomial has degree
three. In the latter case the embedding is anticanonical.
\end{lemma}

\begin{proof}
\emph{Tangent spaces.}
Let $T_p$ denote the vector tangent space to the affine cone over
$X$ at a general point $p$. The polar quadric at $p$ has kernel
containing $T_p$ and vanishes on $X$. It has rank at least three
since $X$ spans and the radical is zero. Hence $\dim X\le3$.
The secant lines lie in the cubic. Differentiating addition on the
affine cone gives $\dim(T_p+T_q)\le6$ for general $p,q$.

The spaces $T_p$ have no common nonzero vector. Otherwise projection
from the corresponding point drops dimension in characteristic zero,
so $X$ is a cone with that vertex. Polarization along the generating
lines then puts the vertex in the radical of $F$ since $X$ spans.
Write $k=\dim T_p$. If two general spaces intersect in dimension
$k-1$, a third general one lies outside their sum and must contain
their intersection, an impossibility. Indeed its intersections
with the first two have dimension $k-1$ inside its proper
intersection with their sum.

If $k=4$, general pairs therefore meet in vector dimension two.
A third space lies outside their six-dimensional sum, so three
general spaces meet in a line, and four have zero common intersection.
The four triple intersections are independent, as each misses
the one space omitted. Let $D$ be their four-dimensional span.
Each pair intersects in the span of the corresponding two lines.
A fifth general space meets each of these six coordinate two-planes
of $D$ in a line different from the coordinate axes. Its intersection
with $D$ thus has dimension at least three, by taking the three
planes through one axis. Projection from $\PP(D)$ has zero
differential on $X$, contradicting nondegeneracy.

Now $k=3$. If two general spaces meet in a line, fix two of them
and let $D$ be their five-dimensional sum. A general $T_p$ meets
$D$ in dimension two, since its intersections with the fixed spaces
are distinct. Two general $T_p$ have distinct images in the
two-dimensional quotient by $D$, or $X$ would lie in a hyperplane.
Thus the projective lines $\PP(T_p\cap D)$ meet pairwise.
Such a family is concurrent or coplanar, as is seen by fixing two
members. Concurrence gives a common tangent vector and coplanarity
gives a projection with zero differential. Both are impossible.
Consequently general $T_p,T_q$ have zero intersection. In particular
the secant variety is a hypersurface, and projection from
$\PP(T_p)$ has two-dimensional image.

\smallskip\noindent\emph{The polar quadric.}
Use coordinates $[x:s:z]$ with $s$ a column of length two,
$z$ a column of length four, $p=[1:0:0]$ and $T_p=\{z=0\}$.
The cubic has the form
\begin{equation}\label{eq:polarnormal}
 F=xQ(z)+s^{\mathsf t}M(z)s+b(z)^{\mathsf t}s+C(z)
\end{equation}
with $M$ symmetric linear and $b$ quadratic.
Indeed, locally at $p$ on $X$ we have $x=1$ and $z=z(s)$ of
order at least two. The degree-two terms of $F_s=0$ rule out a
pure cubic in $s$. Projection to $z$ is dense in the irreducible
quadric $Q=0$ by the preceding paragraph.

Write $Q(z)=z^{\mathsf t}Hz$ and $s^{\mathsf t}M(z)s=U(s)^{\mathsf t}z$.
With $z_{(2)}$ the quadratic term of $z(s)$, the equations
$F_z=F_x=0$ give
\[
               U=-2Hz_{(2)},\qquad Q(z_{(2)})=0 .
\]
Thus $U$ takes values in the dual null cone on $\operatorname{im}H$,
with its nondegenerate form induced by $H$. The coordinates of $U$
span a space of dimension at most three. If they span two, their
projective image is a line, so the two-dimensional span is totally
isotropic. This possibility will be treated separately.

\smallskip\noindent\emph{Three independent quadrics.}
The image of $[U]$ is a smooth plane conic. Its plane carries a
nondegenerate restricted form. Taking the three entries of $M$ as
coordinates and completing by an orthogonal coordinate $h$, we have
$Q=\det M$ or $Q=\det M+h^2$ after scaling.
From $2Ms+b=0$, on $h=\det M=0$ we obtain
$\operatorname{adj}(M)b=0$. In the rank-four case this follows
by first using
\[
          4C\det M=b^{\mathsf t}\operatorname{adj}(M)b
                     \quad\text{on }Q=0,
\]
which holds on the dense open $\det M\ne0$ by substitution in $F$.
The adjugate has rank one on the nonzero conic.
In rank three the equation $\operatorname{adj}(M)b=0$ holds on the
whole quadric by density. Dividing by $\det M$ and multiplying by
$M$ shows that $b=M\ell$ in rank three, and $b=M\ell+hL$ in rank
four, for linear columns $\ell,L$.
Translate $s$ to remove $M\ell$. In rank three the remaining $C$
vanishes on $Q=0$ by $Ms=0$ and $F=0$. Translating $x$ then
eliminates $h$ from the cubic, contradicting zero radical.

In rank four put $v=L/2$, $J=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$,
$P=Js$ and $N=M+hJ$. The identity for $C$ now gives
$C=-v^{\mathsf t}\operatorname{adj}(M)v$ modulo $Q$. Another change
of $x$ gives
\[
            F=\det\begin{pmatrix}
              x&(P+v)^{\mathsf t}\\ -(P-v)&N
            \end{pmatrix}.
\]

\smallskip\noindent\emph{Two independent quadrics.}
Here $H$ has rank four and the isotropic plane gives
$Q=z_1w_1-z_2w_2$ with $M$ depending just on $z_1,z_2$.
The binary determinant $\det M$ is nonzero, since a projective
line cannot lie on the conic of rank-one symmetric matrices.
There are two cases up to a change of the two $s$-coordinates.
In the secant case $M=\operatorname{diag}(z_1,z_2)$, and in the
tangent case $M=\left(\begin{smallmatrix}z_1&z_2\\z_2&0\end{smallmatrix}\right)$.
In either case write $r_i=b_i/2$. We have
\[
 C= r^{\mathsf t}M^{-1}r
       \quad\text{in the function field of }Q=0.
\]
Parametrize $Q=0$ by
$(z_1,z_2,w_1,w_2)=(p\alpha,q\alpha,q\beta,p\beta)$.
The expressions $r_i$ have bidegree $(2,2)$ in
$(p,q),(\alpha,\beta)$. In the diagonal case
$\alpha C=r_1^2/p+r_2^2/q$. Hence $p\mid r_1$ and $q\mid r_2$.
At $\alpha=0$ both $r_i$ vanish, since $-p/q$ is not a square.
Thus $s_1=-r_1/(p\alpha)$ is linear in the four quadric coordinates,
contrary to spanning.

In the tangent case
$\alpha C=2r_1 r_2/q-p r_2^2/q^2$, so $r_2=q\rho$ and
$\alpha C=\rho(2r_1-p\rho)$. We have $\alpha\nmid\rho$,
since otherwise $s_1=-\rho/\alpha$ would again be linear.
Translate $s_1$ by a linear form to remove the terms of $\rho$
divisible by $\alpha$. Indeed their quotient has bidegree $(1,1)$.
Thus $\rho=\beta h(w)$ for a linear form $h$.
Now $r_2=w_1 h$ and $r_1=w_2h/2+z_1 A+z_2 B$ on the quadric,
with $A,B$ linear, by divisibility of $2r_1-p\rho$ by $\alpha$.
Translate $s_2$ to remove $z_2 B$. The new $C$ is $2w_2hA$
modulo $Q$. Absorbing multiples of $Q$ into $x$ gives
\[
 F=xQ+(s_1,h)
 \begin{pmatrix}z_1&z_2\\w_2&w_1\end{pmatrix}
 \binom{s_1+2A}{2s_2}.
\]

\smallskip\noindent\emph{At most one independent quadric.}
No nonzero constant column can be in the kernel of every $M(z)$.
Otherwise the corresponding $s$-derivative vanishes on $Q=0$,
and its multiple of $Q$ can be absorbed into $x$, producing a
radical. Thus the quadratic term in $s$ is $z_1s_1s_2$ after a
change of variables. The isotropy of $U$ allows
$Q=z_1z_4-z_2z_3$, with $z_3=z_2$ and a further free coordinate
in rank three. Write $b=(b_1,b_2)^{\mathsf t}$.
On the quadric $z_1 C=b_1 b_2$ by substitution.
Neither $b_i$ is divisible by $z_1$ modulo $Q$, since
$s_{3-i}=-b_i/z_1$ on the dense open $z_1\ne0$.
Reducing modulo $z_1$ gives $z_2z_3\mid b_1 b_2$ there.
Consequently, after interchange, $b_1=z_2 A$, $b_2=z_3 B$
for linear $A,B$, up to terms divisible by $z_1$ that translations
of $s$ remove. This argument also works for $z_3=z_2$.
Hence after changing $x$ we get
\[
 F=xQ+(s_1,B)
 \begin{pmatrix}z_1&z_2\\z_3&z_4\end{pmatrix}
 \binom{s_2}{A}.
\]

\smallskip\noindent\emph{The determinant section.}
Both last displays are bordered determinants, by the identity
\[
 x\det D+r^{\mathsf t}Dc
   =\det\begin{pmatrix}x&r^{\mathsf t}\\-c&\operatorname{adj}(D)\end{pmatrix}
       \qquad(D\text{ of size two}).
\]
In all cases the linear matrix map is injective by zero radical.
The pencil of equations of its image $W$ cannot account for a
spanning component consisting generically of rank-two points.
Indeed at such a point the cofactor matrix belongs to the pencil
and has rank one. If the pencil contains only finitely many rank-one
matrices, one cofactor direction is fixed on $X$, forcing fixed left
and right kernels. If the whole pencil has rank one, it has a common
left or right factor, forcing a fixed kernel on one side. Either
possibility puts $X$ in a matrix space of vector dimension at most
six. Thus $X$ consists of rank-one matrices. A rank-one equation
on $uv^{\mathsf t}$ would factor as a product of linear forms in
$u$ and $v$, again contradicting spanning. This proves the assertion
about the pencil and excludes every rank-two singular point.

We have two independent irreducible bilinear equations on
$\PP^2\times\PP^2$, a complete intersection of degree six in the
Segre embedding. Since $\deg X\ge5$, either it is integral or
it consists of $X$ of degree five and a plane, with no embedded
components. In the latter case $X$ is a rational normal scroll
by the minimal-degree theorem \cite[Theorem~0.1]{EGHP}.

Suppose the section is integral. The pencil has an invertible
member. Otherwise its adjugate factors as a column times a row
of homogeneous polynomials in the two pencil parameters, with
degrees adding to two. Indeed take a primitive column direction
and use unique factorization. A constant kernel on either side
would give a plane component. If both kernels vary linearly, write
them as $u_0+t u_1,v_0+t v_1$ for the pencil $D_0+tD_1$.
Then $u_i^{\mathsf t}D_jv_k=0$ for all $i,j,k\in\{0,1\}$,
by comparing coefficients in the two kernel identities.
This gives a quadric surface component, also impossible.
Normalizing an invertible member to the identity gives
\eqref{eq:cyclicsection}. Every eigenspace of $A$ is one-dimensional
by absence of rank-one members. At a singular point of the section,
$u,v$ must be the two kernel directions of a singular pencil member.
There are finitely many such points, giving normality by the
complete intersection property. Adjunction gives
$\omega_X=\mathcal O_X(-1,-1)$.
\end{proof}

\begin{lemma}\label{lem:nonnormalfour}
A geometrically integral nonnormal intersection of two quadrics in
$\PP^4$ defined over $\Q$ is a cone, is ruled by lines over a
conic, or is parametrized over $\Q$ by five ternary quadrics
without a common projective zero. In the last case the parametrization
is an isomorphism away from a line in the target.
\end{lemma}
\begin{proof}
Work first geometrically. Every pencil member has rank at least
three by spanning. A singular point of the intersection lies in the
kernel of some member, and these points are infinite by nonnormality.
If there is a common kernel we have a cone. Otherwise the kernels of
distinct singular members are mutually orthogonal for both forms,
by taking linear combinations. If there are finitely many singular
members, a vertex line must be contained in the intersection.
All singular points outside it would span with it a plane in the
surface, which is impossible. If all members are singular, take a
kernel vector for the generic member over the rational function field.
Its varying projective values lie in the intersection, by differentiating
the quadratic identity with respect to the parameter. They span a
totally isotropic subspace for both forms, hence a line. Any further
singular point is again orthogonal to the entire line for both forms.
This proves uniqueness of the singular line, hence its descent to $\Q$.

With coordinates $[l_1:l_2:w]$ in which the line is $w=0$, the two
gradients along the line form a pencil of matrices of rank at most
one. Such a pencil has a common row or column factor. Thus either a
quadric is independent of the $l_i$, defining a smooth conic in the
$w$-plane, or the equations can be written over $\Q$ as
\[
                  l_i w_1=B_i(w)\qquad (i=1,2).
\]
In the first case the other equation is linear along the plane over
each direction of the conic after cancelling the factor of the
singular line. This gives a ruling on a dense open, with only the
singular line and finitely many exceptional fibres to check.
In the second case the map
$w\mapsto[B_1(w):B_2(w):w_1w]$ has no base point, since a common
zero on $w_1=0$ would give a plane in the intersection.
Projection from the line gives its inverse off the line.
\end{proof}

\begin{proposition}\label{prop:sevenmodels}
For a fixed rational cubic in seven variables with zero radical,
its rational singular directions are covered by finitely many
subvarieties over $\Q$ of the following kinds:
\begin{enumerate}
\item the pieces in Theorem~\ref{thm:fixedsource},
surfaces ruled by lines over a genus-zero curve, and the
quadratic parametrizations of Lemma~\ref{lem:nonnormalfour},
\item geometrically integral normal nonconical intersections
of two quadrics in $\PP^4$,
\item rational forms of the sextic in \eqref{eq:cyclicsection}.
\end{enumerate}
Both of the last two types are anticanonically embedded del Pezzo
surfaces. At most one geometric component of these two types occurs,
and it is defined over $\Q$.
\end{proposition}
\begin{proof}
A spanning component of dimension at least two is handled by
Lemma~\ref{lem:sextic}. Otherwise take the span of each geometric
component of dimension at least two. If the restricted cubic is
nonzero, Lemma~\ref{lem:smallgeometry} on that span leaves only
the Veronese surface and the quartic cone as spanning possibilities.
If it vanishes, the normal derivatives give at most one quadric
on a five-plane and at most two on a four-plane.
In smaller spans a spanning surface is linear or a quadric.
On a four-plane two independent quadrics containing the spanning
surface are irreducible, hence give degree at most four.
Degree three gives a rational normal scroll by
\cite[Theorem~0.1]{EGHP}. Degree four gives the whole complete
intersection by unmixedness, with dualizing sheaf $\mathcal O(-1)$.
Apply Lemma~\ref{lem:nonnormalfour} if necessary.

For descent intersect conjugates as in Lemma~\ref{lem:smallgeometry}.
Distinct surface components contribute at most curves. Larger
nonlinear components are irreducible quadrics in four- or five-planes.
For a quadric spanning a five-plane the cubic is a product of the
defining linear form and an irreducible quadric. The linear factor,
and hence this component, is unique. In a four-plane at most one
such quadric can occur since all normal equations there are
proportional. Thus distinct conjugates meet inside a space of
dimension at most three, where intersections of quadrics contribute
only linear spaces, quadrics and curves. Conjugate linear components
intersect linearly.
The scrolls have a unique covering family of lines, since a surface
doubly ruled by lines is a plane or a quadric. Their ruling therefore
descends to a genus-zero curve. On a rational form of the sextic
the anticanonical identification descends since a line bundle that
becomes trivial over $\overline{\Q}$ was already trivial.

For uniqueness assume a normal nonconical quartic occurs on $y=0$.
Write
$F=y_1 q_1(x)+y_2 q_2(x)+O(y^2)$.
The pencil of quadrics is regular. Otherwise the varying kernels
give a singular line as in Lemma~\ref{lem:nonnormalfour}, or a
common kernel gives a cone. Outside $y=0$, fix $[y_1:y_2]$ and
normalize a nonzero coordinate to one. The five $x$-derivatives
determine $x$ uniquely off the finitely many singular pencil
members. At each exceptional parameter they leave at most an
affine plane since every member has rank at least three. Thus the
only other components have dimension at most one or are linear
planes. In the sextic case uniqueness already follows from
Lemma~\ref{lem:sextic}. Uniqueness implies descent.
\end{proof}

\subsection{Integral vectors on a family of linear spaces}\label{sec:ruling}

For rational scrolls and the related genus-one reductions
compare \cite[Lemmas~3.12--3.13 and Theorem~3.3]{GanzFrontier}.
We allow a base of any genus and a vector bundle of arbitrary rank.
The condition on a
fibre is a divisibility test in its \emph{saturated} lattice.
In particular, a chosen collection of rational generators of a
ruling line need not be an integral basis.

\begin{lemma}\label{lem:ruling}
Fix a smooth geometrically integral projective curve $C/\Q$ and a
morphism $C\to\operatorname{Gr}(e,n)$ with corresponding subspaces
$U_t\subset\Q^n$ for $t\in C(\Q)$. On the union
\[
                 \bigcup_{t\in C(\Q)} (U_t\cap\Z^n)
\]
existence subject to arbitrary integral linear equations and
congruences is decidable. The test is uniform in the family for
genus zero.
\end{lemma}

\begin{proof}
For genus at least two use the fixed finite list of rational
points by \cite{Faltings}. In genus one fix Mordell--Weil data
as in Theorem~\ref{thm:fixedsource} if $C(\Q)\ne\varnothing$.
In genus zero decide rational solubility of the conic and use
$\PP^1$ in the soluble case.

Combine the congruences into a finite list of residues $x\equiv r
\bmod N$. Intersect the family with the homogeneous equations first.
If $D(x)=a\ne0$ is one of the equations, make every other equation
$D'(x)=a'$ homogeneous by replacing it with $aD'-a'D=0$.
Compute the intersection subspaces over $\Q(C)$ and extend the
resulting rational Grassmannian map to the whole smooth curve.
This is effective by taking the graph closure. At the finitely many
rank jumps the limiting spaces still satisfy all homogeneous
constraints by closedness. Test the actual larger spaces separately
by Smith normal form. We may thus use the notation $U_t$ again
for the new family, treating a constant family directly.

Let $h(t)$ be a primitive integral Pl\"ucker vector and write
$\Lambda_t=U_t\cap\Z^n$. At every prime $p$ its projective
reduction modulo $p^b$ determines $\Lambda_t$ modulo $p^b$.
Indeed the wedge of a basis of this direct summand is $\pm h(t)$,
and membership modulo $p^b$ is equivalent to $x\wedge h(t)=0$
there. With one remaining equation put $s=\iota_D h$, contraction
by $D$. Then
\[
             D(\Lambda_t)=\gcd_j(s_j(t))\,\Z .
\]
This follows by extending a lattice basis to one of $\Z^n$ and
computing in that basis. At $p$, existence with the specified
residue is detected modulo $p^{1+v_p(a)+v_p(N)}$. A solution
to this precision forces $v_p(\gcd_j s_j)\le v_p(a)$, so the
error can be corrected in $N(\Lambda_t\otimes\Z_p)$. For fixed
$t$ these local tests at all primes are equivalent to a global
solution by Smith normal form. Without $D$ only the reductions
modulo $N$ are needed.

Any finite collection of these reduction conditions is decidable.
In genus one use the translation and projective graph argument of
Theorem~\ref{thm:fixedsource} for the new Pl\"ucker morphism.
In genus zero write $h=P(u,v)/\gcd_j P_j(u,v)$ up to sign for
a primitive pair and integral binary forms without common projective
zero. Their gcd divides a computable $B$ by the homogeneous
Nullstellensatz. Thus projective reductions at $p^b$ require only
$(u,v)$ modulo $p^{b+v_p(B)}$. A pair of residues modulo $m$ lifts
to a primitive pair precisely when the two residues and $m$ are
coprime. Indeed take a nonzero representative of the first and
avoid its prime factors away from $m$ in the second.

Suppose now that $D$ is present. If $s$ vanishes identically the
test fails. If its coordinates have no common geometric zero on
$C$, the projective Pl\"ucker image misses the linear space
$\iota_D h=0$. A homogeneous Nullstellensatz certificate gives a
finite list of primes outside which a primitive $h$ on this image
has a unit contraction coordinate. Including the primes dividing
$aN$ leaves only finitely many reduction tests.

Assume the common zero set $Z$ is finite and nonempty. In genus
zero factor
\[
                      \iota_D P=H R
\]
with $H$ the primitive common homogeneous factor of positive degree
and the coordinates of $R$ coprime over $\Q$. At a primitive pair
the gcd of the latter values divides a computable integer $B'$.
Necessarily $H(u,v)\mid Ba$. For each nonzero signed divisor $c$
impose $H(u,v)=c$. Now primitivity needs checking only at primes
dividing $c$, and all local conditions away from the primes
dividing $aNcB'$ are automatic. The resulting binary form equation
with finitely many residue conditions is decidable as in
Lemma~\ref{lem:smallarithmetic}.

In genus one we show that the variable divisibility condition
forces \emph{ordinary} integrality after a computable scaling.
Choose two rational functions $f,g$ regular on $C\setminus Z$
which generate $\Q(C)$ over $\Q$. Such functions exist by
Riemann--Roch and the primitive element theorem, or by taking a
birational plane projection of the affine curve $C\setminus Z$.
The nonconstant Pl\"ucker morphism is finite onto its image.
On the affine chart $s_j\ne0$ of this image, $f$ therefore
satisfies a monic relation
\[
                  f^d+\sum_{i<d} P_i(h/s_j) f^i=0
\]
with rational polynomial coefficients in the indicated ratios.
Use such a relation for every nonempty chart and both functions.
All these data can be found by searching for rational functions,
a rational inverse on the plane image and polynomial identities
in the curve's function field. Let $B$ clear the coefficient
denominators and $m$ bound the polynomial degrees. At an admissible
$t$, for each prime $p$ some $s_j(t)$ has valuation at most
$v_p(a)$. Hence $Ba^m P_i(h/s_j)$ is $p$-integral. The scaled
monic relation gives
\[
                      Ba^m f(t),\ Ba^m g(t)\in\Z .
\]
Compute all integral points of the scaled plane image closure by
\cite{BC}. Pull back these finitely many points, discarding $Z$,
and test the individual lattices. This proves the assertion.
\end{proof}

In particular the test applies to a fixed surface birationally
parametrized by a family of projective linear spaces over a curve,
provided the whole family lies on the surface. On an open set
the inverse gives a rational parameter for every rational point.
The complement consists of fixed curves and points, covered by
Theorem~\ref{thm:fixedsource}. Projective cones over these surfaces
are allowed as well, by adjoining the rational vertex to each
linear space.

The last parametrization in Lemma~\ref{lem:nonnormalfour} works
exactly as for the Veronese surface in
Lemma~\ref{lem:smallarithmetic}. The five ternary quadrics have no
common projective zero, so the same bounded gcd and binary or
ternary quadratic tests apply. The exceptional line is tested
separately. This also permits cones by elimination of the vertex
coordinates. Thus the first group in
Proposition~\ref{prop:sevenmodels} is decidable even for homogeneous
right sides with congruences.

\subsection{The two surface problems}\label{sec:reverse}

For a geometrically integral surface $X\subset\PP^{m-1}$ over $\Q$
let $\widehat X$ be its affine cone. Write
\[
        \mathcal U_X=\{D\in(\Z^m)^*:
                   D(x)=1\text{ for some }x\in\widehat X(\Z)\}.
\]
The integral lattice is part of the model. Consider the following two types.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A normal nonconical complete intersection of two quadrics in $\PP^4$.
\item A normal surface in $\PP^6$ projectively equivalent over
$\overline{\Q}$ to the cyclic section \eqref{eq:cyclicsection}.
\end{enumerate}

\begin{lemma}\label{lem:properslice}
On either cone, integral linear equations $Lx=d$ with $d\ne0$
and arbitrary congruences are decidable uniformly if
$\operatorname{rank}L\ge2$.
\end{lemma}
\begin{proof}
After checking $d\in\operatorname{im}(L\otimes\Q)$, choose a nonzero
linear form vanishing on $L^{-1}(\Q d)$. The resulting hyperplane
section $H$ is proper since $X$ spans. In type \textup{(ii)}
this follows, for instance, by twisting the Koszul resolution of
the two bilinear equations by $\mathcal O(1,1)$. Even when $H$ is nonreduced,
$h^1(\mathcal O_H)=1$. Indeed, over $\overline{\Q}$ the first
case is a complete intersection of two quadrics in $\PP^3$ and
the second is a complete intersection of three divisors of type
$(1,1)$ on $\PP^2\times\PP^2$. In the Koszul resolutions the only
nonzero higher cohomology of the terms is the one-dimensional
top cohomology of the last term, respectively $\mathcal O(-4)$
and $\mathcal O(-3,-3)$. Restriction to any reduced irreducible
component induces a surjection on $H^1$ by dimension, as does
passage to the normalization. Thus every component has geometric
genus at most one. Take conjugate intersections as in
Lemma~\ref{lem:smallgeometry} and apply
Lemma~\ref{lem:smallarithmetic}.
\end{proof}

\begin{corollary}\label{cor:reverse}
For every fixed surface of either type there is a fixed
$M_X\in\mathcal C$ with $b_2=7$ on which retraction for primitive
sphere classes is decidable if and only if $\mathcal U_X$ is.
The reduction from unit evaluation uses a linear inclusion of
marking lattices preserving primitivity. In type \textup{(ii)}
the two problems coincide on the whole lattice.
\end{corollary}
\begin{proof}
By the proof of Theorem~\ref{thm:marks} we can realize a
sufficiently divisible scalar multiple of a rational cubic on
$\Z^7$ by \cite{Wall}. Retraction then tests unit evaluation on
the integral critical locus.

In type \textup{(i)} write $X=V(Q_1,Q_2)$ and use
$F=y_1Q_1(x)+y_2Q_2(x)$. Every critical point projects to
$\widehat X$ and every point of $\widehat X$ lifts with $y=0$.
This gives the inclusion $D\mapsto(D,0)$. For the converse,
where $x\ne0$ and $[x]$ is smooth the $x$-derivatives force
$y=0$. Over a rational singular point $[x_0]$ the additional
solutions are contained in the linear space
\[
 x\in\Q x_0,\qquad
 y_1\nabla Q_1(x_0)+y_2\nabla Q_2(x_0)=0,
\]
which consists of critical points. There are only finitely many
such points by normality. Test these spaces and $x=0$ by integral
linear algebra. If none works the only query left is the restriction
of the marking to $y=0$.

In type \textup{(ii)} the restricted determinant in the given
geometric coordinates has singular locus exactly $X$. Indeed the
pencil generated by $I,A$ contains no rank-one matrix by cyclicity,
so a rank-two matrix cannot have zero differential on the section.
The determinant is defined up to scalar over $\Q$. To see this,
take $v,Av,A^2v$ independent, let $u$ annihilate $v,Av$ and
let $u'$ annihilate $Av,A^2v$, with $u,u'$ nonzero. The two
points $uv^{\mathsf t},u'(Av)^{\mathsf t}$ are smooth on the
section, since locally each first factor is determined by the
second. Their affine Segre tangent spaces intersect in the span
of $u(Av)^{\mathsf t},u'v^{\mathsf t}$. The two linear constraints
are independent there since
\[
         u^{\mathsf t}Av=0,\qquad
         u^{\mathsf t}A^2v\ne0,\qquad (u')^{\mathsf t}v\ne0 .
\]
The two section tangents thus have zero intersection. The
differential of addition shows that the secant variety has
dimension five. It lies on the restricted determinant, which is
nonzero since three general rank-one points have both triples of
factors independent. Indeed both projections are dominant. No
nonzero quadric contains the secant variety, since its polarization
would vanish on $X\times X$ and $X$ spans. Hence the irreducible
secant hypersurface has precisely this cubic as its equation.
It is defined over $\Q$ since $X$ is, so a rational cubic is
available in the original lattice coordinates, even for a nonsplit
surface. This gives equality of the tests. A nonprimitive marking
can always be rejected directly.
\end{proof}

\begin{theorem}[Rank seven]\label{thm:seven}
The common minimum in Theorem~\ref{thm:samerank} equals seven
if and only if $\mathcal U_X$ is undecidable for one fixed integral
model of type \textup{(i)} or \textup{(ii)}.
More precisely, in rank seven every fixed-source problem with
primitive degree vector reduces to finitely many unit tests of
these types and decidable conditions. The surfaces, when needed,
are all rationally projectively equivalent. On a member of
$\mathcal C$ only one integral model is needed. A marking map of
rank at least four always gives a decidable problem in this rank.
\end{theorem}
\begin{proof}
Use Theorem~\ref{thm:samerank} to pass to finitely many full
lattices. The rational projective singular locus is unchanged.
A nonzero radical is covered by Theorem~\ref{thm:fixedsource}.
Otherwise Proposition~\ref{prop:sevenmodels} and the preceding
arithmetic tests leave at most one surface. Take a basis of the
saturated lattice in its span and restrict the markings to it.
By Lemma~\ref{lem:properslice} only rank one with image line
$\Q d$ needs attention. Primitivity gives $Lx=D(x)d$ for an
integral form $D$, so the condition is exactly $D(x)=1$.
The span has codimension at most two, giving the rank-four
assertion. For $\mathcal C$ one uses the original lattice directly.
The reverse implication follows from Corollary~\ref{cor:reverse}
and the lower bound of Theorem~\ref{thm:smallrank}.
\end{proof}

\begin{proposition}\label{prop:unitboundary}
For either model there is a uniform decision procedure for
$D(x)=a\ne0$ with arbitrary congruences under either of the following
effectively recognizable conditions.
\begin{enumerate}
\item Some rational linear form $A$ independent of $D$ has $A/D$
bounded on the real complement of $D=0$ in $X$.
\item Over $\Q$ or an imaginary quadratic field there is a
hyperplane $A=0$ distinct from $D=0$ whose section on $X$ is
supported on the section $D=0$.
\end{enumerate}
\end{proposition}
\begin{proof}
Assume $D\ne0$. In the first case real quantifier elimination
gives the real vector space of forms with bounded ratio, hence a
basis over the real algebraic numbers by successive independent
choices. Compute its rational part by expanding defining equations
in a number field basis. Scale an independent rational member
to be integral and find an integral bound for its ratio. Only
finitely many values of $A(x)$ remain.

For the second case compute the constructible set of such
hyperplanes by elimination over the algebraic closure. This set
is finite. The geometric components of the section of $D$ allow
only finitely many effective divisors of the required degree
supported there. Two linear forms with the same divisor are
proportional by projectivity, normality and spanning. Thus fields
of definition can be checked directly. After clearing denominators
take $A$ with algebraic integer coefficients. A Nullstellensatz
identity on the cone gives $B D^k=A P$ there for a nonzero integer
$B$ and a polynomial $P$ with algebraic integer coefficients in the
same field. Thus $A(x)$ divides $B a^k$. Its possibilities are
effectively finite since the integers of the field are discrete
in $\mathbb C$ and the absolute norm is bounded. Expand each
equation $A(x)=c$ over $\Q$. In either case there is now a second
independent rational equation, so Lemma~\ref{lem:properslice} applies.
\end{proof}

In particular, if $\mathcal U_X$ is undecidable then $X(\Q)$ is
Zariski dense. Even restricting witnesses to any fixed dense open
subset leaves an undecidable test, since the omitted curves and
points contribute a decidable set by Theorem~\ref{thm:fixedsource}.
One may simultaneously discard the inputs of
Proposition~\ref{prop:unitboundary}, by testing those on the
whole surface first.

\begin{proposition}[Torus complements]\label{prop:toric}
For either surface model the test $D(x)=a\ne0$ with arbitrary
congruences is decidable whenever $U=X\setminus\{D=0\}$ is
geometrically isomorphic to $\mathbb G_m^2$. The algorithm is
uniform on these inputs. An effectively recognizable sufficient
condition is that two geometric linear forms $A,B$ supported on
the boundary, in the sense of Proposition~\ref{prop:unitboundary},
give algebraically independent functions $A/D,B/D$.
\end{proposition}
\begin{proof}
First suppose the geometric isomorphism is given. It can also be
found by searching over finite Galois extensions $K/\Q$ for inverse
polynomial maps between the affine chart and the torus with its
two inverse coordinates adjoined. Write $z_1,z_2$ for the torus
coordinates. Both $z_i$ and $z_i^{-1}$ are polynomials in $x/a$.
For integral $x$ a computable positive integer $b$ therefore makes
$b z_i$ and $b/z_i$ integral over $\Z$.

Choose independent units $\epsilon_1,\ldots,\epsilon_r$ of full
rank in $K$ by searching for a nonzero logarithmic minor.
Dirichlet's unit theorem guarantees success. The absolute norms
of $b z_i$ are bounded by $b^{[K:\Q]}$. Reducing the logarithms
of the archimedean absolute values modulo the unit parallelepiped
therefore bounds all conjugates of a representative of $b z_i$.
Enumerating algebraic integers in this bounded region gives finitely
many possibilities
\[
                   z_i=\gamma_i\epsilon^{n_i},\qquad n_i\in\Z^r
\]
with $\gamma_i$ in a computable finite list.

The Galois descent equations are monomial equations with constant
coefficients, since the units of a Laurent polynomial ring are
constant multiples of monomials. Choose $k>0$ for which every
$\sigma(\epsilon_j)^k$ lies in the subgroup generated by the
$\epsilon_i$, by search using finite index. After fixing the
exponents modulo $k$, each descent equation reads
$\epsilon^{L(n)}=c$ for an integral linear map $L$ on the new
exponents. Logarithms determine at most one candidate integral
vector for $L(n)$, found by approximation and checked exactly.
The coordinates of $x$ are Laurent polynomials in the $z_i$.
Clearing their fixed denominators, integrality and the prescribed
residues become congruences in the ring of integers of $K$.
These are periodic in the exponents, since the $\epsilon_i$ are
units. Smith normal form completes the test. This also treats
nonsplit forms and torsors.

To prove the sufficient condition, put $f=A/D$, $g=B/D$ and
$\omega=df/f\wedge dg/g$. Independence gives $\omega\ne0$.
A wedge of logarithmic differentials has poles of order at most
one along any divisor. Thus
$\operatorname{div}(\omega)+(D=0)$ is effective and linearly
trivial by adjunction, hence zero. On the minimal resolution all
discrepancies are nonpositive. Indeed the canonical class pairs
nonnegatively with each exceptional curve by adjunction and
minimality. A nonzero positive part of the discrepancy divisor
would pair negatively with that divisor by negative definiteness.
It follows that the inverse image of the boundary consists entirely
of simple poles. Above $U$ the form is regular and nowhere zero,
so no exceptional curve lies there, since $(f,g)$ would contract it.

The pole divisor on the resolution has only ordinary nodes as
singularities. A point of multiplicity at least three would create
a pole of order at least two on blowing up. A double point with
one tangent gives a simple exceptional pole meeting the strict
transform with multiplicity two at one point, hence a triple
point immediately or after one further blowup. At a node the
two vectors of orders of $f,g$ along the branches are independent,
since their determinant is the leading coefficient of $\omega$
in logarithmic coordinates. At a smooth boundary point the order
vector is nonzero. Consequently an arc on which $f,g$ both remain
units cannot specialize to the boundary, by taking valuations in
local parameters. The valuative criterion gives properness of
$(f,g):U\to\mathbb G_m^2$, and $\omega$ shows that the map is \'etale
on $U$. This connected finite \'etale cover is geometrically a
torus. Indeed over $\mathbb C$ its finite-index subgroup of $\Z^2$
is realized by a monomial covering. The covering isomorphism is
algebraic since its graph is a connected component of the fibre
product. Existence descends to $\overline{\Q}$ by the Nullstellensatz
applied to the coefficients of inverse maps of bounded degree.
The sufficient condition is tested on the finite list of supported
forms by computing the dimension of the image of $(f,g)$.
\end{proof}

For example, in the smooth sextic case take the rank-one matrices
\[
              \begin{pmatrix}
               t&x_{12}&x_{13}\\
               x_{21}&t&x_{23}\\
               x_{31}&x_{32}&t
              \end{pmatrix},
              \qquad D=t .
\]
This is the cyclic section for a pencil of diagonal equations
whose three singular members are distinct. On $t=1$ the entries
are $x_{ij}=z_i/z_j$ with $z_3=1$. The boundary is the hexagon
of six lines, and $x_{13}/t,x_{23}/t$ are independent units.
The same test applies to every rational form of this pair, even
when no individual boundary line is rational.

\subsection{The uniform problem with a radical}\label{sec:uniformseven}

The distinction between a fixed source and a varying source already
has arithmetic content in rank seven. Write $\mathrm{Rank}$ for
the problem of computing the Mordell--Weil rank of a given elliptic
curve over $\Q$.

\begin{theorem}\label{thm:rankoracle}
On varying members of $\mathcal C$ with $b_2=7$ and nonzero radical
of the cup cubic, retraction onto a primitive marked sphere is
Turing equivalent to $\mathrm{Rank}$. The upper reduction applies
to simultaneous restriction with arbitrary degree data on varying
closed connected oriented smooth six-manifolds satisfying
$\dim(V/R)\le6$. The lower reduction needs only a one-dimensional
radical and markings taking value two on a primitive radical
generator. It also holds with zero radical instead. In all these
reductions the queries can be chosen in advance.
\end{theorem}

\begin{proof}
For the upper reduction eliminate the saturated radical lattice
as in Corollary~\ref{cor:essentialrank}. By
Lemmas~\ref{lem:smallgeometry} and \ref{lem:smallarithmetic}
we need only make uniform the homogeneous genus-one test in
Theorem~\ref{thm:fixedsource}. No higher-genus curve occurs.
For each normalization $C$ of genus one, ask the rank of its
Jacobian $E/\Q$. For a rational divisor $H$ of positive degree $n$
pulled back from a hyperplane, the morphism
\[
             C\longrightarrow E,\qquad P\longmapsto[nP-H]
\]
sends translation by $T$ to translation by $nT$.
These data can even be found by search. Seek a rational elliptic
curve, a rational morphism $f$ and an isomorphism $\phi:C\to E$
over a number field such that $f=[n]\phi$. Existence follows by
translating an identification over $\overline{\Q}$, and the
identities including an inverse to $\phi$ are verifiable by
elimination. The conjugates of $\phi$ differ by constant
$n$-torsion translations, so the action of $E$ descends.

For clarity, knowing the rank suffices to compute generators.
Use the canonical height pairing \cite[Ch.~VIII]{Silverman}.
The difference between twice the canonical height and logarithmic
$x$-height has an effective bound. Indeed duplication on $\PP^1$
is given by coprime quartics, so the error from multiplying height
by four is effectively bounded by the homogeneous Nullstellensatz
and the reverse bound from the coefficients. Iteration gives
computable canonical heights. Search in parallel for a full rank
tuple $P_1,\ldots,P_r$ with certifiably positive Gram determinant.
Every coset modulo their span has a representative of canonical
height at most $(\sum_i\sqrt{\widehat h(P_i)})^2$ by reduction
to a fundamental parallelepiped modulo torsion. A finite search
in bounded $x$-height thus supplies the remaining generators.
It suffices to test fibres of $f$ over sums of these generators
with coefficients in $\{0,\ldots,n-1\}$ to find a rational origin
or certify its absence. The projective reduction test of
Theorem~\ref{thm:fixedsource} then applies.

Conversely, take a smooth genus-one complete intersection
$C=V(Q_1,Q_2)\subset\PP^3$ over $\Q$. Realize on one member
of $\mathcal C$ a sufficiently divisible multiple of
\[
        F=y_1Q_1(x)+y_2Q_2(x),\qquad
        (x,y,t)\in\Z^4\oplus\Z^2\oplus\Z.
\]
The radical is exactly the $t$-axis by independence of the
quadrics and absence of a common kernel, forced by smoothness.
Use the four primitive markings
\[
                    D_i(x,y,t)=x_i+2t,\qquad 1\le i\le4 .
\]
These may even be taken as part of one homology basis.
A critical point with $D_i=1$ has $Q_1(x)=Q_2(x)=0$ and $x_i$
odd. Conversely a rational point of $C$ has a primitive integral
representative with an odd coordinate, so setting $y=0$ and choosing
$t$ gives a retraction for at least one marking. Thus four queries
on this one manifold decide $C(\Q)\ne\varnothing$. For the version
with zero radical add $t(y_1^2+y_2^2)$ to $F$. The $t$-derivative
forces $y=0$ at every rational critical point, preserving the test,
and no nonzero direction annihilates the cubic identically.

Finally compute the $4$-Selmer group of an input elliptic curve
$E$ and its genus-one quartic models $C_s$ by
\cite[Theorem~2.2 and \S3]{CFOSS}. These algorithms work over
number fields. For a Selmer element the obstruction algebra splits,
so an isomorphism with the matrix algebra may also be found by
search. The Kummer sequence gives
\[
 \#\{s:C_s(\Q)\ne\varnothing\}
       =\#(E(\Q)/4E(\Q))
       =4^{\operatorname{rank}E(\Q)}\#E(\Q)[4].
\]
All models, hence all queries, are specified before the answers
are used.

For triangulated input one can enumerate closed oriented
combinatorial six-manifolds, certifying spherical links by
subdivisions and simple connectivity by null words in the
fundamental group presentation. Test the cohomology, spin and
Pontryagin data as in Theorem~\ref{thm:smallrank} and enumerate
basis changes. In this dimension PL manifolds are smoothable
\cite{KS}, and Wall realization guarantees termination. Embedded
sphere representatives can be found by subdivision and search
by the same general position argument as in
Theorem~\ref{thm:marks}.
\end{proof}

One can also use \emph{one} retraction test per quartic curve if
the coefficient two is allowed to vary. Choose a prime $p\ge11$
of good reduction of the embedded curve. Some hyperplane over
$\mathbb F_p$ misses all its rational points. Indeed split the
degree-four hyperplane bundle as a product of two degree-two
bundles using a rational point, which exists by the Hasse bound.
Each defines a double cover of the line. Its rational image has
size at most $(p+1+2\sqrt p+4)/2<p+1$ by the same bound and the
four branch points. In each pencil take a fibre without rational
points. The sum is a hyperplane section by linear normality.
Lift a defining form $\ell$ to integral coefficients. Then
$\ell(x)+pt$ is primitive, and a primitive representative $x$ of
any rational point has $\ell(x)$ prime to $p$. Scaling $x$ and
choosing $t$ gives value one, and the converse is immediate.

\section{The optimal cost of realizing a class}\label{sec:cost}

Fix a finite connected simplicial complex $X$ with its piecewise
Euclidean metric. Use a basis of the free part of $H^2(X;\Z)$ and
write $H(a)$ for the maximum absolute coordinate there. Write
$\lambda_X(a)$ for the infimum of Lipschitz constants among maps
$X\to S^2$ representing $a$.

\begin{theorem}\label{thm:cost}
There are constants depending only on $X$ and the basis such that
for every spherical class $a$,
\[
           c_X\sqrt{H(a)}\le\lambda_X(a)
             \le C_X\sqrt{1+H(a)} .
\]
If $H^3(X;\Q)=0$, the upper bound holds in \emph{each} homotopy
class representing $a$.
\end{theorem}

For the quadratic systems in Theorem~\ref{thm:marks}, each
solution lifts with complementary coordinates zero. Thus the least
Lipschitz constant under any feasible linear degree constraints
is comparable to $\sqrt{H_*}$ for positive minimum solution height
$H_*$, uniformly over the constraints. The height can itself grow faster than
any computable bound in the prescribed degrees.

\begin{proof}
The lower bound follows by integration on fixed cycles detecting
the free coordinates. Put $L=\sqrt{1+H(a)}$. We use the linear
nullhomotopy theorem for the scalable space $S^2$
\cite[Theorem~A]{Scalable}. On each fixed simplex a nullhomotopic
$O(L)$-Lipschitz boundary map extends with Lipschitz constant $O(L)$.
Use an outer collar for the nullhomotopy and take the extension
constant on an inner ball.

Start with any representative $f$. Make it constant on the
one-skeleton. Its degrees on the two-simplices form a cocycle.
By a homotopy on the one-skeleton with constant ends we can change
this cocycle by any integral coboundary, using degree maps on the
edge cylinders. Thus we can use a chosen cocycle for $a$ of size
$O(L^2)$, by fixing cocycles for the basis and for the finite torsion
subgroup. Realize each degree by disjoint rescaled disks in its
simplex with Lipschitz constant $O(L)$. All these changes extend
over $X$ by homotopy extension.

Fill the three-simplices with the linear estimate, obtaining $g$
on the three-skeleton. Its obstruction on the four-simplices is an
integral cochain $b$ of Hopf invariants of size $O(L^4)$.
Indeed the pulled-back area form has norm $O(L^2)$ on a boundary
three-sphere and has a primitive of $L^2$-norm $O(L^2)$ by the
bounded Hodge inverse on the round sphere, after fixed bi-Lipschitz
parametrization and smoothing. The Hopf integral gives the bound.

The changes of three-cell fillings are indexed by
$C^3(X;\pi_3(S^2))=C^3(X;\Z)$, acting by inserting bubbles.
They change $b$ by the cellular coboundary. Returning to the fillings
of $f$ gives some $u$ with $\delta u=-b$. The smallest possible
size of such a correction is $O(L^4)$ by Smith normal form for the
fixed matrix $\delta$. We must choose a small correction that
allows extension over \emph{all} higher cells.

The subgroup of $H^3(X;\Z)$ realized by maps $A:X\to S^3$ has
finite index. Realize a cocycle by degrees on three-cells, extend
over four-cells, then at each further stage postcompose by a power
map killing the finite obstruction group $\pi_i(S^3)$, $i>3$.
Such a power acts by that integer on homotopy groups since $S^3$
is a group. Only finitely many stages are needed.
Consequently, among the cocycles one can subtract from $u$ every
cocycle in a fixed finite-index subgroup of $Z^3(X;\Z)$ while
preserving extendibility. Indeed arrange $A$ constant at the
identity on the two-skeleton and give it the specified degree
cocycle by homotopies on the two-cells. Acting on $f$ by $A$ changes
the fillings by this cocycle, since the orbit map
$S^3\to S^2$ induces an isomorphism on $\pi_3$. Equivalently, support
the action in small balls of the three-cells where $f$ is made
constant. For a coboundary one can use a nullhomotopic $A$.
Subtracting the difference from a small Smith solution modulo this
finite-index subgroup leaves an extendible correction of size
$O(L^4)$. If $H^3(X;\Q)=0$ use only coboundaries, again of finite
index among cocycles, to preserve the given homotopy class.

A bubble of Hopf invariant $n$ costs $O(1+|n|^{1/4})$.
Write $|n|$ as four squares and follow a Hopf map by maps of the
four indicated degrees on $S^2$. A degree $d$ costs $O(\sqrt{|d|})$
for $d\ne0$ and multiplies the Hopf invariant by $d^2$.
Pinch four balls and reverse orientation if necessary. Thus the
corrected map on the three-skeleton still costs $O(L)$.
Track an extension by homotopy extension. In every dimension $i\ge4$
fill as above and match the relative class of that extension by one
of finitely many fixed $\pi_i(S^2)$ bubbles on the inner ball.
Induction finishes the proof.
\end{proof}

\section{The exact number of retractions in one class}\label{sec:count}

We first compute the multiplicity on simply connected spin
six-manifolds with free homology and $b_3=0$. The only extra datum needed there is the first Pontryagin
class. This determines the cyclic term $G_{12}$ of Li, Pan and Wu
\cite[Proposition~4.5]{Li} in the case below.

\begin{theorem}\label{thm:count}
Let $M$ be a closed simply connected smooth spin six-manifold with
free integral homology and $b_3=0$. Write $b=b_2(M)$ and put
\[
 \begin{aligned}
 r&=\operatorname{rank}_{\F}\bigl(\Sq^2:H^2(M;\F)\longrightarrow H^4(M;\F)\bigr),\\
 L&=\{a\in H^2(M;\Z):\red(a^2)=0\},\\
 g&=\gcd\bigl(12,\ \langle p_1(TM)a,[M]\rangle/4\ \text{for }a\in L\bigr).
 \end{aligned}
\]
Then
\[
 [M,S^3]_*\cong \Z/g\Z\oplus(\Z/2\Z)^{b-r}.
\]
For an embedded sphere $A\subset M$, each spherical class taking value
one on $A$ contains exactly $g\,2^{b-r}$ retractions up to homotopy
relative to $A$.
\end{theorem}

\begin{proof}
The quotients in the gcd are integers by the spin index formula
$\langle p_1 a,[M]\rangle\equiv 4\langle a^3,[M]\rangle\pmod{24}$.
Remove an open ball and write $K$ for the complement and
$\alpha:S^5\to K$ for the boundary inclusion. The Puppe sequence gives
\begin{equation}\label{eq:count-puppe}
 [\Sigma K,S^3]_*\xrightarrow{(\Sigma\alpha)^*}\pi_6(S^3)
 \longrightarrow [M,S^3]_*\longrightarrow [K,S^3]_* .
\end{equation}

\smallskip\noindent\emph{The four-dimensional part.}
Up to homotopy $K$ is a wedge of $b$ two-spheres with $b$ four-cells
attached. Indeed map the wedge to a homology basis. The mapping cylinder
pair is $3$-connected by relative Hurewicz, so a relative homology basis
in degree four lifts to relative homotopy. Attaching the corresponding
cells gives a homology equivalence between simply connected spaces.

The Hopf invariant of each attaching map projected to one two-sphere
is the corresponding diagonal cup coefficient. Suspension reduces this
integer modulo two, and there are no mixed terms in
$\pi_4(\bigvee S^3)$. Thus the sequence for the four-cells identifies
$[K,S^3]_*$ with the cokernel of $\Z^b\to(\Z/2\Z)^b$ given by the
mod-two cup square, of dimension $b-r$ over $\F$. The same calculation
shows that the pullbacks of a generator by $F:\Sigma K\to S^3$
correspond under suspension to precisely the elements $a\in L$.
Indeed the degrees on the bottom three-spheres extend exactly when the
suspended attaching maps have zero composite in $\pi_4(S^3)$.

Each integral class of degree four on $M$ is realized by a map to
$S^4$, by collapse about a framed embedded sphere representing its
dual. The normal bundle is trivial since $M$ is spin. Composing such
maps with the generator $\eta_3:S^4\to S^3$ lifts the generators of
$[K,S^3]_*$ to elements of order at most two on $M$. The group
$[M,S^3]_*$ is abelian. Indeed the commutator of two maps factors
through $S^3\wedge S^3=S^6$, and the map to $S^6$ has degree zero
since $H^3(M;\Z)=0$. Hence the last arrow of
\eqref{eq:count-puppe} is split surjective.

\smallskip\noindent\emph{The top cell.}
The stabilization
$\pi_6(S^3)=\Z/12\Z\to\pi_3^{\mathrm s}=\Z/24\Z$
is injective \cite{Toda}. Indeed the first suspension is split
injective by the loop of $S^4\to BS^3$ classifying the quaternionic
Hopf bundle. The kernel of the next suspension is generated by the
Whitehead square in $\pi_7(S^4)$, of Hopf invariant two, and so meets
torsion trivially. Subsequent suspensions are isomorphisms.

Write $\lambda=p_1/2$ for the integral spin class. In framed bordism
the residue
\[
 [Y,\tau]\longmapsto
 \langle\lambda(TW,\tau),[W,Y]\rangle\pmod{24}
\]
identifies $\Omega_3^{\mathrm{fr}}$ with $\Z/24\Z$, where $W$ is a
spin filling of the stably framed $Y$ and $\tau$ includes the boundary
normal. Such a filling exists since $\Omega_3^{\Spin}=0$. Gluing and
Rokhlin's theorem give independence of the filling, since the
$\lambda$-number of a closed spin four-manifold is three halves of
its signature. A framed bordism contributes zero. Changing the
boundary framing of a four-ball by a generator of $\pi_3(\Spin)$
changes the number by $\pm1$, as the quaternionic Hopf line
on $S^4$ has $\lambda=\pm1$. This proves the identification.

Represent $F$ on $K\times I$, constant near the two ends and the
basepoint segment, with basepoint on $\partial K$. Take a smooth
representative transverse, also on the boundary, to a value away
from the basepoint. Its inverse image $W$ is a compact four-manifold.
The projection $p:W\to K$ sends its relative fundamental class to
the Poincar\'e--Lefschetz dual of $a$, by the suspension isomorphism.
The normal framing gives
\[
 TW\oplus\mathbb R^3\cong p^*TM\oplus\mathbb R .
\]
Use a spin trivialization of $TM$ over the removed ball. On $\partial W$
this gives the stable framing of the regular inverse image for
$F\circ\Sigma\alpha$. Indeed the inverse image lies in the contractible
chart $(\partial K\setminus\{*\})\times(0,1)$, where the ambient
stable framing agrees up to homotopy with the coordinate framing.
Thus, up to orientation sign, the stabilized composite has residue
\[
 \langle\lambda(TW,\tau),[W,\partial W]\rangle
   =\langle\lambda(TM)a,[M]\rangle\pmod{24}.
\]
Here the relative spin class on $K$ is the restriction of that on
$M$ relative to the ball. Since stabilization identifies $\pi_6(S^3)$
with the even residues, the image of the first arrow in
\eqref{eq:count-puppe} has index $g$. This proves the group formula.

\smallskip\noindent\emph{The relative fibre.}
Homotopy extension supplies a retraction $f$ in each indicated class.
For the torsor description compare \cite[Lemma~16.3]{Ganz}.
For another such retraction $g$ the pulled-back Hopf circle bundles
are isomorphic. The isomorphism can be made the identity over $A$,
since its discrepancy there is a map $S^2\to S^1$ and thus extends
over $M$. Taking the quotient of corresponding unit quaternions
gives $g=u\cdot f$ with $u:M\to S^3$ equal to one on $A$.
Two choices differ by a circle gauge transformation trivial on
$A$, which is nullhomotopic relative to $A$ since $H^1(M,A;\Z)=0$.
The same construction over a homotopy, extending the initial
isomorphism relative to $A$ by the cylinder retraction, shows
that the fibre is a torsor for $[M/A,S^3]_*$.
This group maps isomorphically to $[M,S^3]_*$ by the cofiber
sequence since $[A,S^3]_*=0$ and $\Sigma A\to\Sigma M$ splits.
This proves the count.
\end{proof}

\begin{corollary}\label{cor:count}
For $M\in\mathcal C$ with $b_2=b$, the possible values of
$\kappa_M=|[M,S^3]_*|$ are exactly
\[
  12\cdot 2^{b-2j},\qquad 0\le 2j\le b .
\]
For manifolds admitting a sphere retraction the range is $0\le 2j<b$.
For a multiplier cubic $6\sum_i z_i Q_i(x)$ the value is always
$12\cdot 2^b$. In particular, for $m$ quadrics in $n$ coordinates,
including the anchor, the replacement in \cite[(31)]{Ganz} gives
$\kappa_M=12\cdot 2^{n+4m}$.
\end{corollary}
\begin{proof}
Here $g=12$. The bilinear form
$(x,y)\mapsto\langle x^2y,[M]_2\rangle$ over $\F$ has rank $r$.
It is alternating since every $x$ lifts integrally and every integral
cube evaluates to a multiple of six. Thus $r=2j$, and a class of
a retraction reduces to a nonzero vector in the radical.
Conversely take $j$ disjoint blocks $3xy(x+y)$ in the diagonal cubic
and $b-2j$ zero directions. Each block satisfies Wall's parity and
congruence conditions with $p_1=0$ and contributes rank two.
Wall realization \cite{Wall} gives the required examples. A zero
direction yields a spherical basis class and hence a retraction
onto an embedded dual sphere.

For the cubic $6\sum_i z_i Q_i(x)$,
all coefficients of the form $\mu(e_s,e_s,e_t)$ of the triple product
are even, giving $r=0$. The replacement adds two coordinates per
original equation and the new list has two multipliers per original
equation.
\end{proof}

It follows that the same least $b_2$ in Theorem~\ref{thm:samerank}
is attained even if every nonempty relative fibre in a spherical
class must have the maximal size $12\cdot2^{b_2}$. Indeed the even
triple products in that proof give $r=0$.

\begin{proposition}\label{prop:countnonspin}
Let $M$ satisfy the hypotheses of Theorem~\ref{thm:count} except that
$M$ is nonspin. Choose any integral lift $c$ of $w_2(TM)$, possible
since $H^3(M;\Z)=0$. With $b,r,L$ as before put
\[
 g'=\gcd\bigl(6,\ \langle(p_1(TM)-3c^2)a,[M]\rangle/4\
                       \text{for }a\in L\bigr).
\]
Then $[M,S^3]_*\cong\Z/g'\Z\oplus(\Z/2\Z)^{b-r-1}$.
Each retraction class in cohomology therefore has multiplicity
$g'\,2^{b-r-1}$.
\end{proposition}

\begin{proof}
Collapse the two-spheres in $K$ to obtain a wedge of four-spheres.
For $u\in H^4(M;\Z)$ let $q_u:K\to S^4$ be the corresponding pinch
and degree map. The element $q_u\alpha\in\pi_5(S^4)$ is detected by
$\langle\Sq^2\red u,[M]_2\rangle$, by naturality on the mapping cones
and the Hopf map calculation. This functional is onto by Wu's formula.
It vanishes on squares by the Cartan formula. Since $\eta_3\eta_4$
generates $\pi_5(S^3)$, the classes $\eta_3 q_u$ extending over $M$
form a hyperplane in $[K,S^3]_*$. For these classes the embedded
dual sphere has trivial normal bundle, so the same order-two lifts
as before give a splitting.

Choose $u$ with the functional equal to one. The map
$\eta_3\eta_4\circ\Sigma q_u$ on $\Sigma K$ then restricts on the
suspended attaching sphere to $\eta_3\eta_4\eta_5$. Its stabilization
is the element of order two in $\pi_3^{\mathrm s}$ \cite{Toda}.
Hence the image of the first arrow of \eqref{eq:count-puppe}
already contains the kernel of reduction from the even residues
modulo $24$ to the even residues modulo $12$.

Let $C$ be the complex line with first Chern class $c$. The bundle
$TM\oplus C$ is spin. In the transverse inverse image construction,
$TW\oplus p^*C$ is therefore spin, with $p^*C$ trivialized over
$\partial W$ using the ball. The relative characteristic number to use is
\[
 \left\langle\lambda(TW\oplus p^*C)-2c_1(p^*C)^2,
 [W,\partial W]\right\rangle\pmod{12}.
\]
The relative classes use the boundary framing and the ball trivialization of $C$. This is the earlier framed invariant reduced modulo $12$.
Indeed glue to the opposite of a spin filling with trivial line.
On the resulting closed four-manifold the number evaluates
$(p_1-3c_1^2)/2$, a multiple of $12$ by the spin$^c$ index formula.
Thus the stabilized residues modulo $12$ are exactly
$\langle(p_1(TM)-3c^2)a,[M]\rangle/2$ for $a\in L$.
They are even, proving integrality of the displayed quotients.
Their index in the even residues is $g'$, proving the formula
and its independence of the lift.
\end{proof}

\begin{corollary}\label{cor:third}
For arbitrary $b_3$ and free integral homology on a simply connected
closed smooth six-manifold, the same formulas compute the torsion
subgroup of $[M,S^3]_*$, which is central. If $b_3>0$, every nonempty
relative fibre of retractions is countably infinite.
\end{corollary}
\begin{proof}
Add $b_3$ three-spheres to the initial wedge for $K$. A basis of
$H_3$ lifts by the Whitehead exact sequence. The same relative
Hurewicz argument gives the four-cells, whose attachments have zero
degree on every three-sphere by homology. There are no mixed
Whitehead products with those spheres in degree three.
Thus $K$ is the former four-complex wedged with the three-spheres.
In \eqref{eq:count-puppe} restrict attention to classes with zero
primary class in $H^3$. The calculation on $K$ and the allowed $a$
on $\Sigma K$ are unchanged. The relative characteristic number
calculation applies to every $F$, so the kernel has the same finite
group formula. Commutators with this kernel vanish by the smash
product argument. The primary image contains $2H^3(M;\Z)$ since
doubling kills the attaching obstruction in $\pi_5(S^3)$.
The target is free, giving the torsion assertion. The relative
fibre argument in Theorem~\ref{thm:count} gives the count.
\end{proof}

\section{The sharp dimension for open manifolds}\label{sec:open}

We realize arbitrary countable quadratic systems in the
$\operatorname{Ext}(H_3,\Z)$ term of a one-ended five-manifold.
One step of the exhaustion records a quadratic form as the linking
number of two inverse images. Long intervals of pure doubling then
force each recorded value to vanish.

A set of integer tuples is \emph{lightface analytic} ($\Sigma^1_1$)
if membership is equivalent to existence of an infinite branch in a
recursive tree depending on the tuple. A computable exhaustion here
consists of finite triangulated pieces with computable inclusions,
allowing subdivisions, each piece in the interior of the next.

\begin{theorem}\label{thm:open}
For fixed $k\ge1$, simultaneous restriction spectra of $k$ spheres
on one-ended simply connected smooth open five-manifolds with a
computable exhaustion and specified finite marks are exactly the
lightface analytic subsets of $\Z^k$ containing zero and closed under
integer multiplication. The examples can be spin, with the spheres
forming part of a homology basis and
\[
 H_2(U;\Z)=\bigoplus_{\mathbb N}\Z,\qquad
 H_3(U;\Z)=\bigoplus_{\mathbb N}\Z[1/2].
\]
In these examples, every degree vector extends over each compact
piece containing the marks. Without computability \emph{every} subset containing
zero and closed under integer multiplication occurs.
\end{theorem}

\begin{corollary}\label{cor:open}
There is one such $U$ with basis elements $P,Q$ for which retraction
onto spheres of classes $P+tQ$ is $\Sigma^1_1$-complete. The spectra
are $\Z$ and $\Z\setminus\{-1,1\}$. Every inclusion splits after
one suspension and over every proper overring of $\Z$ in $\Q$.
Dimension five is least among one-ended simply connected smooth open
manifolds for this phenomenon.
\end{corollary}
\begin{proof}
Choose a $\Sigma^1_1$-complete set $I\subseteq\mathbb N$, for example
indices of ill-founded primitive recursive trees \cite{Sacks}.
Apply Theorem~\ref{thm:open} to
\[
 \{(d,0):d\ne\pm1\}\ \cup\
 \{m(1-3s,3):s\in I,\ m\in\Z\}.
\]
Evaluation on $P+tQ$ gives $d$ or $m(1+3(t-s))$.
The second expression is a unit exactly for $m=\pm1$ and $s=t$.
For each $t$ choose the sphere in the initial handlebody by general
position. A map on a compact stage can be adjusted on the sphere by homotopy extension before restricting to a given compact subset. A degree-one restriction gives a retraction by homotopy
extension. Degrees $2,3$ split the suspension, and for every inverted
prime $p$ degree $p$ gives the localized splitting. In dimensions at
most four all degree-two classes on such an open manifold are
spherical, so the image of evaluation on $P,Q$ is a fixed subgroup of
$\Z^2$ and the test is a gcd calculation. Indeed the square vanishes by top-dimensional cohomology and the quaternionic line is then trivial.
\end{proof}

\subsection{An embedding that adds a quadratic form}
Set $W(0,0)=D^5$. Otherwise let $W(r,s)$ be a boundary connected sum of $r$ copies of $S^2\times D^3$
and $s$ copies of $S^3\times D^2$. A map to $S^2$ is classified up to
homotopy by its degrees $x\in\Z^r$ and Hopf invariants $z\in\Z^s$
on the respective cores, since the handlebody retracts to a wedge.

\begin{lemma}\label{lem:hopfblock}
For $r'\ge r$, $s'\ge s$ and any integral homogeneous quadrics
$q_1,\ldots,q_s$ in $r'$ variables there is a smooth embedding
$W(r,s)\hookrightarrow\operatorname{int}W(r',s')$ inducing
\begin{equation}\label{eq:transition}
 (x,z)\longmapsto
 \big((x_i)_{i\le r},(2z_j+2q_j(x))_{j\le s}\big)
\end{equation}
on homotopy classes of maps to $S^2$ by restriction.
\end{lemma}
\begin{proof}
For an empty source list use an interior ball. Otherwise in $S^5$ take disjoint embedded three-balls $D_i$ and two-disks $B_j$.
Remove a small open regular neighbourhood of their boundary spheres
and boundary circles joined by a tree of thin arcs. The exterior is the
larger handlebody, with the meridians as two- and three-cores.
Indeed the disjoint balls and disks can be shrunk by isotopy into
separate coordinate balls. The joining arcs are unique up to isotopy
with fixed endpoints in the complement, by simple connectivity and
general position for a one-parameter family of arcs in dimension five.
In the separated model a single exterior is $S^2\times D^3$ or
$S^3\times D^2$. Joining two removed components along an arc
takes the boundary connected sum of the exteriors, as one sees by
cutting along a separating four-sphere punctured once by the tube.

Make a map with data $(x,z)$ by collapsing normal disks of the
truncated $D_i,B_j$ to $S^2,S^3$ respectively and then applying
a degree-$x_i$ map or a Hopf-invariant-$z_j$ map to $S^2$. Choose the
arcs away from the interiors of the disks and use collars so that
the truncated disks are properly embedded. Arrange that the arcs approach the boundary opposite the interior of each disk. Use one common basepoint
off the tubes. These maps have the specified restrictions to the
meridians.

We build a test three-sphere contributing $2x_a x_b$, allowing $a=b$.
In a separate chart $\mathbb R^4\times\mathbb R$ take the unit
three-sphere in height zero. Its intersections with the two three-balls
\[
 \begin{split}
 &\{(u,0,1-|u|^2+t): |u|\le 2,\ |t|\le 1/4\},\\
 &\{(0,v,|v|^2-1+t): |v|\le 2,\ |t|\le 1/4\},
 \qquad u,v\in\mathbb C,
 \end{split}
\]
are the two coordinate Hopf circles of Figure~\ref{fig:link}. Round corners away from the
sphere. The balls miss each other even over the origin, and both
intersections are transverse. The normal framings on the sphere
are the constant complementary complex coordinate framings.
They have self-linking zero and mutual linking one with suitable
orientations. Label the balls $a,b$. The linking formula for the
Hopf invariant, applied to two regular values, gives
\[
                    0\cdot x_a^2+2x_a x_b+0\cdot x_b^2 .
\]
Indeed each link component occurs with signed multiplicity its label
degree in both inverse images. Reversing the orientation of the
sphere changes the sign.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,font=\small]
\definecolor{rust}{RGB}{144,64,22}
\draw[very thin,black!25] (4.25,-1.34)--(4.25,1.45);
\draw[very thin,black!25] (8.85,-1.34)--(8.85,1.45);
\draw[ink,line width=1.3pt] (1.32,.2) ellipse (1.07 and .74);
\draw[rust,line width=1.3pt,preaction={draw=white,line width=5pt}] (2.64,.2) ellipse (.85 and 1.02);
\draw[ink,line width=1.3pt,preaction={draw=white,line width=5pt}] (1.32,.2) ++(-72:1.07 and .74) arc[start angle=-72,end angle=-21,x radius=1.07,y radius=.74];
\node[ink] at (1.02,.2) {$x_a$};
\node[rust] at (2.88,.2) {$x_b$};
\node at (1.93,-1.16) {$\operatorname{Hopf}=2x_ax_b$};
\draw[black!55,thick] (4.88,.2)--(8.35,.2);
\foreach \xx in {5.84,7.38} {
\draw[ink,line width=1pt] (\xx,.2) ellipse (.47 and .84);
\draw[white,line width=4pt] (\xx-.17,.2)--(\xx+.7,.2);
\draw[black!55,thick] (\xx-.17,.2)--(\xx+.7,.2);
\node[ink] at (\xx,.61) {$z_j$};
}
\node at (6.56,-1.16) {Two meridians};
\node at (11.63,.87) {Restriction to the connected sum};
\node at (11.63,.11) {$\displaystyle z'_j=\underbrace{2z_j}_{\text{meridians}}+\underbrace{2x_ax_b}_{\text{test sphere}}$};
\node at (11.63,-1.16) {One quadratic term};
\end{tikzpicture}
\caption{One mixed term in the restriction law. The two framed circles
in the test sphere have mutual linking one and self-linking zero.
Taking the connected sum with two three-meridians adds $2z_j$.}
\label{fig:link}
\end{figure}

Use separate charts for the terms, repeated according to the absolute
coefficients. Join all balls of each label along a tree of thin
one-handles away from every test sphere and the other balls. The
result is a single three-ball $D_i$ for each label, using an extra
small ball for an unused label. Choose orientations compatibly when
attaching the handles. The framings on each circle still have
self-linking zero, since a change of framing extends over the original
ball. Add the $B_j$ away from the charts and choose the removal arcs
away from the test spheres. All arc choices are possible by general
position.

For each $j\le s$ take the oriented connected sum of its test spheres
and two parallel copies of the $j$th three-meridian. In the simply
connected exterior this is addition in $\pi_3$, so its Hopf coordinate
is $2q_j(x)+2z_j$. Take small two-meridians for the first $r$ labels,
disjoint from all these spheres. Route connecting tubes along
disjoint arcs missing the other cores. The normal two-plane bundles
on the resulting three-spheres are trivial since $H^2(S^3;\Z)=0$.
A closed tubular neighbourhood of the cores joined by a tree of arcs
is the required smaller handlebody.
\end{proof}

\subsection{An obstruction invisible on every compact subset}
\begin{proposition}\label{prop:infinitequadrics}
For any finite or countable list of homogeneous integral quadrics
$Q_j$ in finitely or countably many variables, each of finite support,
there is a one-ended simply connected smooth open five-manifold
whose spherical classes, evaluated on a basis of $H_2$,
are precisely the integral solutions. One can use
$H_3=\bigoplus_j\Z[1/2]$. For a nonempty finite list one copy of
$\Z[1/2]$ suffices.
\end{proposition}
\begin{proof}
Exhaust by the handlebodies $W_n=W(r_n,s_n)$ of
Lemma~\ref{lem:hopfblock}, nested in the interiors, starting with all
marked variables. Introduce each variable and equation at a finite
stage, with the variables of an equation present when needed.
For each active $j$ take
$q_{j,n}=\epsilon_n Q_j$, where $\epsilon_n$ is one at factorial
indices $n=m!$ ($m\ge2$) and zero otherwise. The restriction law
requires a single sequence $x$ and integers satisfying
\begin{equation}\label{eq:carry}
             z_{j,n}=2z_{j,n+1}+2\epsilon_n Q_j(x).
\end{equation}
These conditions are sufficient. Choose maps with these coordinates
on each piece. Successively extend the homotopy on the preceding
piece across the next one by the cofibration property so that the
maps agree exactly.

Starting at any stage $N$ after introduction of $j$, iteration in
the $2$-adic integers gives
\[
 z_{j,N}=2Q_j(x)\sum_{n\ge N}\epsilon_n2^{n-N}.
\]
The series is irrational because the binary expansion has infinitely
many ones and unbounded gaps, whereas rational $2$-adic expansions
are eventually periodic by long division. Thus $Q_j(x)=0$.
Conversely zero Hopf coordinates work when all equations hold.

For $l$ equations with $l$ finite and positive use just one Hopf
coordinate. At the factorial stages cycle through the $l$ equations.
An integral starting value would make the weighted series of their
values an integer. Its truncation just after $m!$ has absolute value
$O_x(2^{m!})$ and agrees with this integer modulo $2^{(m+1)!}$
up to a fixed shift of indices. The difference must therefore vanish
for all sufficiently large $m$. Consecutive truncations show that
each value is zero.

The union is simply connected, and has one end since the boundaries
are connected and the nested complements outside each piece are
connected. It is spin since $w_2$ vanishes on every piece and every
mod-two two-cycle has compact support. Homology is the direct limit.
The two-cores persist, while each three-core maps to twice its
successor in homology. This gives the asserted groups. Every tuple
on the first two-cores is realized on every individual piece.
\end{proof}

In particular the squares here are genuine integral obstructions.
Indeed $H_4(U)=0$, so $H^4(U;\Z)=\operatorname{Ext}(H_3(U),\Z)$.
An open five-manifold has the homotopy type of a four-complex,
where triviality of a quaternionic line is detected by $c_2$.
Consequently the construction prescribes the zero set of the
integral cup square itself.

\subsection{From branches to degrees}
\begin{proof}[Proof of Theorem~\ref{thm:open}]
Compatible homotopy classes on an exhaustion suffice by homotopy
extension. On triangulated finite pieces both simplicial maps on
subdivisions and certificates of homotopy of successive restrictions
can be encoded by integers. The existence of an infinite list of
these maps and certificates, with the prescribed degrees, is
lightface analytic. Constants and postcomposition give the two
closure conditions.

Conversely, represent membership of $x\in\Z^k$ in the proposed set
by an infinite branch. The tests that the first $n$ entries form a
node are recursive predicates of finite tuples. By the effective
integer Diophantine theorem \cite{DPRM}, each has an integral
polynomial presentation, uniformly in $n$, with fresh witnesses.
Share the branch coordinates between tests. Introduce all arithmetic
gates and homogenize with a common $h$ as in Section~\ref{sec:quadrics}.
For each original input, branch or witness coordinate $u=u_0$
adjoin an infinite chain
\[
                  h u_{i+1}=u_i^2\qquad(i\ge0).
\]
If $h=0$ all inputs vanish. Otherwise
$u_i=h(u/h)^{2^i}$, so no prime may have negative valuation on $u/h$.
Hence division by $h$ gives an integral branch and witnesses.
The original output belongs to the set by scaling. Conversely every
accepted output lifts at $h=1$. Proposition~\ref{prop:infinitequadrics}
now applies, with dummy variables and zero equations if needed.

The exhaustion is effective also at the level of triangulations.
Search subdivisions of the standard finite PL handlebodies for
a simplicial embedding into the interior with locally flat boundary
and the required core data. The induced degrees, coefficients on
$H_3$, and the quadratic terms are detected by finitely many tests.
Indeed $\pi_3$ of the wedge is generated by the three-cores,
Hopf maps and Whitehead products of two-cores. Thus one evaluates on
the three-core projections followed by a Hopf map, and on the
two-core projections singly and in pairs, using the integral
cochain formula for the Hopf invariant. Local flatness has finite
certificates by subdivided ball-pair charts. The search terminates
by the smooth construction and compatible triangulations. The
resulting PL manifold admits a smoothing in dimension five \cite{KS}.

Finally, without effectiveness, simply exclude each forbidden integral
tuple $a$ in the affine chart by
$\sum_i(x_i-a_i)^2=1+\sum_{i=1}^4 v_i^2$ with fresh witnesses.
The same chains and homogenization work.
\end{proof}

\begin{corollary}\label{cor:universalopen}
A single computably exhausted $U$ in Theorem~\ref{thm:open}
realizes all the lightface analytic spectra in all finite arities
on varying basis frames. Arbitrary choices of one admissible tuple
in each frame can be realized simultaneously by one map.
\end{corollary}
\begin{proof}
Enumerate the primitive recursive tree predicates in every arity,
adjoin zero and take all integer multiples of the corresponding
analytic sets. This gives a uniform analytic family containing
every required spectrum. Use the construction above in disjoint
blocks with separate homogenizers, interleaving the lists of
equations in a computable schedule. Choose each frame on the stage
where its output coordinates have been introduced. The representatives
can be chosen disjoint from all earlier frames by general position.
Witnesses in distinct blocks are independent. Thus a choice of
admissible outputs lifts to one solution of the countable system
and hence to one map.
\end{proof}

\begin{corollary}\label{cor:hyperopen}
On this same $U$, for affinely varying spheres indexed by $\Z^d$,
the possible retraction sets are exactly the unions of integral affine
hyperplanes with a lightface analytic set of coefficients.
On $\mathbb N^d$ they are exactly the lightface analytic sets.
All the realizations may again have only the two spectra of
Corollary~\ref{cor:open}, with every compact piece admitting retraction.
\end{corollary}
\begin{proof}
The coefficients of the affine degree functions form a lightface
analytic set by the finite-stage description. Conversely, for an
analytic list of coefficients $a$ take the cone of all integer
multiples of $(1+3a_0,3a_1,\ldots,3a_d)$ and adjoin
$(n,0,\ldots,0)$ for every nonunit $n$. This cone is lightface
analytic. Apply Corollary~\ref{cor:universalopen} and evaluate at
$(1,t_1,\ldots,t_d)$. The only unit congruent to one modulo three
is one. The isolating equations of Theorem~\ref{thm:hyper} give the
orthant assertion.
\end{proof}

\subsection{Third homology of rational rank one}

There is a distinction even among torsion-free groups of rational
rank one. In the following theorem we identify a rank-one group,
after rescaling, with a subgroup $A\subseteq\Q$ containing $1$.
Its prime support is $\{p:1/p\in A\}$, up to a finite change.
For an effective construction we specify $A$ by a computable list
of successive denominator ratios.

\begin{theorem}\label{thm:rankone}
Let $U$ be a one-ended simply connected smooth open five-manifold.
\begin{enumerate}
\item If $H_3(U)$ is free, all degree-two classes are spherical.
If $b_2(U)<\infty$, the restriction spectrum on every fixed finite list of spheres is
computably enumerable.
\item If $H_3(U)$ is the sum of a free group and one copy of
$\Z[1/p]$, for any prime $p$, the restriction spectrum on every fixed finite list of spheres is computably enumerable, even for infinite $b_2(U)$.
No effectiveness assumption on $U$ is needed in these two assertions.
Every enumerable cone containing zero occurs with $H_3(U)=\Z[1/p]$
and finite $b_2(U)$.
\item For any $A$ of infinite prime support one can take
$H_3(U)=A$ in Theorem~\ref{thm:open} and
Corollaries~\ref{cor:open}, \ref{cor:universalopen}
and \ref{cor:hyperopen}, with the effectiveness convention above.
In particular one can use $\Q$ or the group of rationals with
squarefree denominator.
\end{enumerate}
Thus a spectrum that is not computably enumerable requires infinite
second Betti number, and the least possible third Betti number is
one. The same thresholds apply to a $\Sigma^1_1$-complete affine
retraction problem, since its affirmative parameters can be
enumerated from the spectrum of the finitely many coefficients
whenever that spectrum is computably enumerable.
\end{theorem}

\begin{proof}
Poincar\'e duality gives $H_4(U)=H^1_c(U)=0$ by simple connectivity
and one-endedness. Also $H_3(U)=H^2_c(U)$ is torsion-free.
Indeed $H_1(U,U\setminus K)$ injects into $H_0(U\setminus K)$
for compact $K$, so the relative universal coefficient theorem
and passage to the direct limit give the claim.
The square lies in $\operatorname{Ext}(H_3(U),\Z)$ and is the
entire obstruction, as above. This proves the free case.

Write $\Lambda=H^2(U;\Z)=\operatorname{Hom}(H_2(U),\Z)$.
For finite $b_2$ evaluation on a rational basis injects $\Lambda$
into a finite power of $\Z$. Thus $\Lambda$ and the image of
$\operatorname{Sym}^2\Lambda$ in $H^4$ are finitely generated.
In fixed generators the test consists of finitely many integral
quadrics and congruences. One can enumerate its solutions. This
argument is for a fixed source and need not find generators
uniformly from an exhaustion.

\smallskip\noindent\emph{Infinitely many primes.}
In Lemma~\ref{lem:hopfblock} any positive number $d$ of parallel
three-meridians gives the law $z\mapsto dz+2q(x)$ on a single
three-core. Write $A=\bigcup_n D_n^{-1}\Z$ with $D_0=1$ and
$D_{n+1}=d_nD_n$. By grouping successive ratios we can assume
that each $d_n$ contains an odd prime $p_n$ not dividing $D_n$.
Use one three-core throughout. For the desired countable list of
quadrics form a sequence $T_n$ visiting zero and each $Q_j$
infinitely often. Introduce the necessary two-cores in time.
Starting with $F_0=0$, choose an integral linear combination
$q_n$ of the quadrics used so far, including $T_n$, such that
\[
 F_{n+1}=F_n+2D_n q_n\equiv T_n\pmod {p_n}
\]
coefficientwise. This is possible by taking $q_n$ equal to
$T_n-F_n$ times an inverse of $2D_n$ modulo $p_n$.
Any compatible sequence satisfies
\[
                 z_0=D_{n+1}z_{n+1}+F_{n+1}(x).
\]
Thus $z_0\equiv T_n(x)\bmod p_n$ for every $n$. The zero visits
force $z_0=0$ and the other visits force every $Q_j(x)=0$.
Conversely the zero sequence works on every common zero.
The homology and exhaustion arguments are unchanged. One three-core
therefore realizes the entire countable system.
For a finite list and a fixed prime $p$, the factorial argument of
Proposition~\ref{prop:infinitequadrics} works with $d_n=p$,
using the sum of $2p^n q_n$ and the same truncation estimate.
Apply Theorem~\ref{spin:cones} and Theorem~\ref{thm:marks}
to obtain a finite list for any enumerable cone containing zero.
Linear output forms may be made coordinates by adding variables
and squaring their linear defining relations.

\smallskip\noindent\emph{A single prime.}
Choose finite or countably many coordinates identifying $\Lambda$
with a direct product of copies of $\Z$, with each fixed evaluation
depending on finitely many coordinates. Indeed restrict homomorphisms
to an increasing exhaustion of $H_2$ by finitely generated subgroups,
using only restrictions that extend to the whole group. The images
are finite free, the bonding maps are surjective and split, and
their inverse limit is $\Lambda$.
Represent the class of $x\in\Lambda$ by an integral cocycle $c_x$
linear in $x$ and depending simplex by simplex on finitely many
coordinates. This is obtained by splitting the chain group onto
the subgroup of cycles, since the boundary group in one lower
degree is free.

Choose cycles $a_n$ representing $p^{-n}$ in the indicated summand
of $H_3$ and chains $e_n$ with $\partial e_n=a_n-p a_{n+1}$.
The exact condition for a zero square is
\begin{equation}\label{eq:padicopen}
       f(x)=\sum_{n\ge0}p^n(c_x\smile c_x)(e_n)\in\Z
                  \quad\text{inside }\Z_p .
\end{equation}
Indeed in the free presentation of $\Z[1/p]$ the relations
$a_n-p a_{n+1}$ form a basis of the relation group. Lifting them
by $e_n$ computes the universal coefficient class by evaluating
the cocycle on these lifts. It vanishes precisely when the sequence
of evaluations is of the form $z_n-pz_{n+1}$ with $z_n$ integral.
Telescoping gives \eqref{eq:padicopen}, and subtracting partial
sums from an integral $f(x)$ gives all the $z_n$. The free summand
contributes no relations.

The series defines a continuous quadratic form on $\prod\Z_p$.
Modulo any $p^k$ it involves just finitely many coordinates.
Fix a finite initial segment containing all coordinates appearing
in the markings. Call the remaining coordinates the tail.

First suppose the pure quadratic part is nonzero on every tail.
We show that \emph{every} assignment of integers to the initial
segment extends to a solution of \eqref{eq:padicopen}.
With the segment fixed, choose a point of the $p$-adic product
where some tail partial derivative is nonzero. Such a point exists
already on a finite coordinate slice. Vary that coordinate.
The $p$-adic inverse function theorem gives an open set of values,
so we can obtain an ordinary integer $z$ while keeping the partial
derivative nonzero.

We now keep $f=z$ and fix the remaining coordinates as integers
one by one. At any step we can arrange a nonzero partial derivative
strictly beyond the next coordinate to be fixed. Indeed, if all
such derivatives vanish, choose a finite vector $v$ supported
strictly beyond that coordinate with $f(v)\ne0$. Write $i$ for
the current index of nonzero derivative. Move by
$t v+s(t)e_i'$ where $e_i'$ is the coordinate vector. The implicit
function theorem gives $s(t)=O(t^2)$ preserving the value, since
the derivative along $v$ is zero. At the new point the derivative
along $v$ is $2t f(v)+O(t^2)$, nonzero for small nonzero $t$.
Hence there is a new coordinate of nonzero derivative in the
required range. Approximate the next coordinate by an ordinary
integer and correct in that later coordinate by the implicit
function theorem, retaining nonvanishing. The resulting points
converge coordinatewise to an integral sequence. Continuity gives
$f=z$ there. This argument uses only one- and two-variable
$p$-adic implicit functions at each step.

Otherwise enlarge the initial segment until the pure tail
quadratic vanishes. With head $u\in\Z^r$ and tail $y$ write
\[
              f(u,y)=q(u)+\sum_{i\ge1}\ell_i(u)y_i
\]
where the $\ell_i$ are $p$-adic linear forms tending coefficientwise
to zero. The rational vectors $u$ for which only finitely many
$\ell_i(u)$ are nonzero form a rational subspace $V$ of $\Q^r$.
By taking a basis, all these supports are contained in one finite
set. For $u\notin V$ the linear sum over \emph{ordinary integer}
$y_i$ contains an open ideal of $\Z_p$. Choose a subsequence of
nonzero coefficients of strictly increasing valuations. Starting
at the first valuation, one integer multiplier at each step
matches the residual modulo the next power in this subsequence.
Thus an integer $z$ congruent to $q(u)$ modulo that ideal can
always be obtained.

On $V$ only finitely many variables remain relevant. For the finite
list of monomials in those variables the integral coefficient
vectors whose pairing with the corresponding $p$-adic coefficients
lies in $\Z$ form a subgroup of a finite free abelian group.
Fix generators. Membership is decidable by Smith normal form.
The subspace $V$ and the finite supports are likewise fixed data.
We can therefore enumerate all possible head values, and hence
all degree vectors. This completes the proof.
\end{proof}

\begin{corollary}\label{cor:openfinite}
Let $b_{\mathrm o}$ be the least finite $b_2$ permitting undecidable
retraction on primitive sphere classes in a fixed one-ended simply
connected smooth open five-manifold. It is unchanged if one prescribes
$H_3=\Z[1/p]$ for any fixed prime $p$. We have
\[
      5\le b_{\mathrm o}\le \min(39,b_{\min}).
\]
Equality $b_{\mathrm o}=5$ holds precisely when $\mathcal U_X$ is
undecidable for one fixed quartic model of type \textup{(i)} in
Section~\ref{sec:reverse}. In particular $b_{\mathrm o}=5$ implies
$b_{\min}=7$.
\end{corollary}
\begin{proof}
The open minimum equals the least number of coordinates in a fixed
homogeneous quadratic system with undecidable unit evaluation.
Indeed for finite $b_2$ use the finite equations and congruences
in the preceding proof. Apply the full-lattice argument of
Theorem~\ref{thm:samerank} with degree one to eliminate the
congruences. If the rank of $H^2$ drops, use only that many
coordinates. Conversely use the finite-list construction with
$H_3=\Z[1/p]$. Its second homology is free on the coordinates
and every primitive marking is represented by an embedded sphere.
The closed minimum gives such a system by
Theorem~\ref{thm:samerank}. Lemma~\ref{lem:trigger} gives another
with $2+37=39$ coordinates.

In at most four coordinates arbitrary homogeneous quadrics give
only linear spaces, quadrics and curves of genus at most one,
as in Lemma~\ref{lem:smallgeometry}. In five coordinates a
spanning surface cut out by two independent quadrics has degree
three or four. The first case is ruled and the second gives a
complete intersection, as in Proposition~\ref{prop:sevenmodels}.
One equation gives a quadric. Components in smaller spans,
conjugate intersections and fixed curves are covered by the
same arithmetic tests as in Section~\ref{sec:smallrank}.
The only case left is precisely the normal nonconical quartic,
which is itself cut out by two quadrics. The last implication
follows from Theorem~\ref{thm:seven}.
\end{proof}

\section{Quadratic equations for finite computations}\label{sec:arith}

\subsection{One binary test by integral quadrics}\label{sec:bridge}
We now reduce the number of coordinates. First we test disjoint
binary supports. Then we place all the local checks of a computation
in those supports. We count variables and equations separately
because each multiplier costs one further dimension.

For nonnegative integers write $S\perp T$ if they have no common
binary one. The use of a ratio of Lucas numbers to read a binomial
coefficient follows the method of Bayer, David, Hassler, Matiyasevich
and Schleicher \cite[Theorem~2]{Bayer}. We give the details of
a shorter system. The numerator will need no Pell equation of its own.

\begin{lemma}[An odd Lucas index]\label{lem:oddindex}
Let $m=2X+1>1$, $|a|>2m+4$ and $|C|>1$. Write
$\psi_i(A)$ for the recurrence with initial terms $0,1$ and
$\psi_{i+1}=A\psi_i-\psi_{i-1}$.
Then $C=\psi_m(2a)$ if and only if the following system has an integral
solution.
\[
 \begin{aligned}
 C&=4c+1-2X,& E&=(2u+1)C^2,& F^2&=1+(a^2-1)E^2,\\
 G&=a+(1-a)F,& H&=C+vF=m+w_0(F-1),& I^2&=1+(G^2-1)H^2 .
 \end{aligned}
\]
With $a,X$ supplied, the test, including the output $C$ by substitution,
uses $12$ integer variables and $9$ quadratic equations.
\end{lemma}
\begin{proof}
This shortens the index test in \cite[\S\S3--4]{Bayer}.
Write $P_i=\psi_i(2a)$ and let $T_i$ be the constant coefficient of
$(a+\sqrt{a^2-1})^i=T_i+P_i\sqrt{a^2-1}$. For $C=P_m$ the first
identity follows from $P_{2X+1}\equiv(-1)^X\pmod4$.
Take $E=P_{mC}$. Expanding the $C$th power of
$T_m+C\sqrt{a^2-1}$ shows $C^2\mid E$, and $E$ is odd.
Take $F=T_{mC}$ and $H=\psi_m(2G)$. The congruences for $H$ follow
from $G\equiv a\pmod F$ and $G\equiv1\pmod {F-1}$.

Conversely $|G|>1$. The Pell criterion
\cite[Lemma~3.2 and Corollary~3.3]{Bayer} gives
$E=\pm P_n$ for $n>0$, $F=\pm T_n$ and $H=\psi_j(2G)$ for some $j$.
Hence $P_j\equiv C\pmod F$. Since
$P_{2n+i}\equiv-P_i\pmod F$, we can fold $j$ to an index
$p$ with $|p|\le n$, $j\equiv\pm p\pmod{2n}$ and
$P_p\equiv C\pmod F$. Now
\[
 |P_p|\le |E|,\qquad |C|\le |E|,\qquad 2|E|<|F|.
\]
Thus $P_p=C$ exactly, dispensing with a separate Pell test on $C$.
We need a large common divisor of $C$ and $F-1$.
Both $n$ and $|p|$ are odd by parity. Moreover $|p|\mid n$.
Indeed $P_{|p|}\mid P_n$ and reduction by successive blocks
of length $|p|$ multiplies the remainder term of the sequence by
the unit $T_{|p|}$ modulo $C$. A nonzero remainder index would
give a nonzero term of magnitude smaller than $|C|$.
Thus $F\equiv\pm T_{|p|}\pmod C$ since $T_{|p|}^2\equiv1\pmod C$.
Write $|p|=2r+1\ge3$. The addition identities give
\[
 P_{2r+1}=P_{r+1}^2-P_r^2,\qquad
 T_{2r+1}\pm1=(a\pm1)(P_{r+1}\mp P_r)^2.
\]
Therefore one of $P_{r+1}\pm P_r$ divides both $C$ and $F-1$.
Each has magnitude at least $(2|a|-2)^r>m+|p|$, by the
recurrence. Modulo this common divisor we have $G\equiv1$ and
$H\equiv j\equiv m$. We also have $j\equiv\pm p$ since
$P_p^2\mid P_n$ implies $C\mid n$ by \cite[Lemma~3.9]{Bayer}.
Consequently $p=\pm m$, and the prescribed odd residue modulo four
fixes the positive sign.

The twelve variables are $c,u,v,w_0$ and
$C^2,E,aE,F,G,H,GH,I$. The second equation on $H$ accounts for
the ninth equation.
\end{proof}

\begin{lemma}\label{lem:bit}
Suppose $|N|\ge4096$, $0\le S,T<N^2/16$, and put
\begin{equation}\label{eq:bitX}
 Y=N^2,\qquad X=S(Y-N)+(T+1)(Y-1).
\end{equation}
With $N,S,T,X,Y$ supplied, there is a fixed system of $18$ integral quadratic equations in
$26$ further integer variables. Solubility forces $|N|$ to be
a power of two. If $N>0$ and $S,T<N/16$, solubility is equivalent
to $N$ being a power of two and $S\perp T$.
\end{lemma}

\begin{proof}
For $N=2^d$ and $S,T<N/16$, the three base-$N$ digits of $X$ from high to low
are $S+T,N-1-S,N-1-T$. By the factorial valuation formula,
\[
 v_2\binom{2X}{X}
 =s_2(X)=2d+s_2(S+T)-s_2(S)-s_2(T),
\]
where $s_2$ counts binary ones. Hence divisibility by $Y$ is
equivalent to $S\perp T$. For all admissible $N$ we have
$N^2-1\le X<N^4/6$. Write $m=2X+1$.

Use the system of Lemma~\ref{lem:oddindex} with
$C=4c+1-2X$ substituted throughout, and impose
\begin{equation}\label{eq:pellfirst}
\begin{gathered}
 L=Y(2\ell+1),\qquad V=Yw,\qquad a=L(V+1),\\
 J=X+1+k(a-L),\qquad J_1=J+2(a-L)(C-R),\qquad J_2^2+J^2-J_1^2=1,\\
 R=C-LJ,\qquad 8(J^2-4R^2)-5=r_1^2+r_2^2+r_3^2,\\
 3VC-2(V^2-1)=(4a-5)o .
\end{gathered}
\end{equation}
These nine equations use fourteen further variables, counting
$\ell,w,k,o$ and the three $r_i$. By Legendre's three-square
theorem the penultimate equation is exactly
$J\ne0$, $|C/J-L|<1/2$.

The last equation rules out $V=0$, since then $4a-5$ would divide
$2$ while $a$ is a multiple of $Y$. Set $P'=2L(a-L)$ and $P=1+P'$.
These are abbreviations only. Since $C-R=LJ$ we have $J_1=PJ$.
The odd factor in $L$ ensures
\[
 |L|\ge Y,\quad |V|\ge Y,\quad
 |a|\ge Y(Y-1)>2m+4,\quad |P'|=2L^2|V|.
\]
Now $|C|>1$ and Lemma~\ref{lem:oddindex} gives $C=\psi_m(2a)$.
Also $J=\psi_j(2P)$ with $j\equiv X+1\bmod (a-L)$, by reduction
of the recurrence. If $j\ne X+1$ then $|j|>3X+1$ since
$|a-L|=|LV|\ge Y^2>6X$.
For $i\ge1$ the recurrence gives
$(2|u|-1)^{i-1}\le|\psi_i(2u)|\le(2|u|)^{i-1}$ when $|u|\ge2$.
Since $2|a|<|P|$, this would give $|C/J|<1$.
Consequently $J=\psi_{X+1}(2P)$.

Set $\rho=(V+1)^{2X}/V^X$. The same estimates give
\[
 \left(1-\frac1{2|a|}\right)^{2X}
 \left(1+\frac1{|P'|}\right)^{-X}
 \le\frac{C/J}{\rho}
 \le\left(1-\frac3{2|P'|}\right)^{-X}.
\]
Indeed $2|P'|=(2|a|)^2|V|/(V+1)^2$ and the signs agree by the
recurrence. Since $|P'|>4|a|>16X$, Bernoulli's inequality gives
\[
          |C/J-\rho|\le 2X|\rho|/|a|,
 \qquad \tfrac12|\rho|\le |C/J|\le2|\rho|.
\]
In particular $|L|\ge|\rho|/4\ge (|V|/2)^X/4$.
Reducing the recurrence at $2a=5/2$ modulo the odd integer
$4a-5$ gives $3C\equiv2(2^m-2^{-m})$.
Thus the last line of \eqref{eq:pellfirst} gives
\[
            (4a-5)\mid (V-2^m)(2^m V+1).
\]
The product has magnitude at most $4|V|^2 2^{2m}$, less than
$|4a-5|$ since $|4a-5|>|V|(|V|/2)^X/2$ and $(|V|/32)^X>32|V|$.
Hence $V=2^m$ and $|N|$ is a power of two.

Assume from now on $N>0$ and $S,T<N/16$. Then $|\rho-C/J|\le8X/(V+1)<1/8$. In the binomial expansion
of $\rho$ the negative powers of $V$ sum to less than
$2^{2X-1}/V=1/4$, while the positive powers are all divisible by
$Y$. Thus $C/J$ is within $3/8$ of an integer congruent to
$\binom{2X}{X}$ modulo $Y$. The nearest integer $L$ is a multiple
of $Y$, proving necessity.

Conversely suppose $N$ is a power of two and $S\perp T$.
Take $V=2^m$ and let $L$ be the sum of the nonnegative powers
in the expansion of $\rho$. We have $Y\mid V$ and $L/Y$ is odd.
Indeed the central coefficient has valuation exactly $2d$ and
every positive power of $V$ is divisible by $2Y$. Take $C=\psi_m(2a)$ and $J=\psi_{X+1}(2P)$.
The Lucas congruences hold, and $L\ge|\rho|/2$ gives the same
ratio estimate. The remaining witnesses follow from the Pell
identities, Lemma~\ref{lem:oddindex} and the three-square theorem.
\end{proof}

\subsection{A computation in two binary supports}
A system of total degree two in the following theorem is over the
ordinary integers. All dependence on the finite transition table
is in its coefficients.

\begin{theorem}\label{thm:quartic}
\leavevmode
\begin{enumerate}
\item There is a fixed system of $26$ quadrics, with one input and
$39$ integer unknowns, for which the set of accepted positive
inputs is computably enumerable complete.
\item Every computably enumerable subset of $\mathbb N$ is the set
of accepted inputs of $29$ quadrics with $43$ integer unknowns
besides the input. Negative inputs are rejected.
\end{enumerate}
In particular, the integral decision problem for a single polynomial
of degree four in $39$ unknowns is undecidable. Lemma~\ref{lem:trigger}
will reduce this to $37$. There is a universal
bound of $43$ integer unknowns for the quartic representation of
unary enumerable sets.
\end{theorem}

\begin{proof}
We first describe a finite list of tiles. A tile carries incoming and
outgoing horizontal states $l,r$, incoming and outgoing vertical
symbols $t,b$, and a bit $f$ marking the end of the accepting row. Codes are
nonnegative integers, with zero the horizontal start state and the
vertical blank. Use the largest vertical code for the left sentinel.
For a word of $n$ tiles read from index $0$ to $n-1$, require
\begin{equation}\label{eq:tile}
 l_i=r_{i-1},\qquad t_i=b_{i-w}+x_i,\qquad
 f_{i-w}=[i=n-1],
\end{equation}
with missing earlier symbols zero. Here $w<n$ is the width and $x_i$
are the digits of the initial configuration, padded by zeros from
position $w$ onwards.

Choose a one-sided tape machine recognizing a complete enumerable
set of finite words. A row reads the current configuration on its
top and writes a successor on its bottom. Both begin with the
sentinel, which appears nowhere else. The horizontal states are
those of a finite automaton checking the pair of strings. Indeed a
legal step copies equal letters except in a window of at most two
cells spelling one of finitely many transitions with a marked head.
The automaton checks exactly one such window and forbids crossing
the tape ends. It may guess the end of a row and return to state
zero only at a valid end. From state zero a sentinel is compulsory
except for a special padding tile of type zero with all codes zero.
Other states refuse the sentinel. A separate terminal branch writes
zeros on the entire bottom, including the sentinel position. It
returns to state zero only with $f=1$ after reading an accepting
head. No other transition sets $f=1$.

Encode the finite initial word as $x=\sum x_iD^i$ for a radix
$D$ fixed below. Use a sentinel, a nonaccepting initial head, a
word and an end marker, all with nonzero codes. This computable
encoding forces the word to fit the width. Indeed the first
tile must write the sentinel. A guess of the terminal branch
there would have to see an accepting head, but the initial letters
have none and beyond them that branch supplies only blanks.
If $x_w>0$, then $t_w=b_0+x_w$ exceeds every code.
For each nonterminal row the next sentinel thus arrives exactly
$w$ cells after its start. An early return to state zero can
only pad both strings with blanks up to that sentinel. The
shifted $f$ test forces an accepting transition at index $n-w-1$.
If a terminal row continues beyond its width, it reads only
blanks there and hence has already seen an accepting head within
the genuine configuration. Conversely take an entire accepting
row and append a whole row of padding tiles.

\smallskip\noindent\emph{Packing the local conditions.}
Let $s$ be the number of tile types. Choose an integer $K$ so large
that each residual below, even for a subset of types at each
position, has absolute value less than $K/2$. Form the single
packed residual by using weights $1,K,K^2,K^3$ for the number of
selected tiles minus one, the horizontal difference, the vertical
difference and the last-bit difference. Define
\[
 a_j=1+Kl_j+K^2t_j,\qquad
 b_j'=-Kr_j,\qquad c_j'=-K^2b_j+K^3f_j
\]
for type $0\le j<s$. Choose a power of two $A$ sufficiently large
compared with the sum of the absolute values of these coefficients
and all constant contributions at one position. Take $D=A^{2s+1}$.
For $d=(d_j)$ write $[d]=\sum_{j<s}d_j A^{s-j}$.
If $Z$ has base-$D$ digits of the form $\sum_{j<s}\epsilon_jA^j$,
$\epsilon_j\in\{0,1\}$, then the coefficient of $A^s$ in one block
of $[d]Z$ is the sum of $d_j$ over the selected types.
All products stay in the same block, since $1\le s-j+j'<2s$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.06cm,y=.68cm,font=\small]
\definecolor{clay}{RGB}{158,65,32}
\foreach \i in {0,...,6}{
  \node[text=black!65] at (\i,2.77) {$\i$};
  \foreach \j in {0,1,2}{
     \draw[black!30] (\i-.49,\j-.44) rectangle (\i+.49,\j+.44);
  }
}
\node[anchor=east,text=black!65] at (-.67,2.77) {slot};
\node[anchor=east] at (-.67,2) {chosen types};
\node[anchor=east] at (-.67,1) {weights};
\node[anchor=east] at (-.67,0) {product};
\foreach \i/\txt in {0/0,1/1,2/2}{
 \node[ink] at (\i,2) {$\epsilon_{\txt}$};
}
\foreach \i/\txt in {3/0,2/1,1/2}{
 \node[clay] at (\i,1) {$d_{\txt}$};
}
\fill[ink!12] (2.51,-.44) rectangle (3.49,.44);
\draw[ink,thick] (2.51,-.44) rectangle (3.49,.44);
\foreach \i in {1,2,4,5} \node[black!50] at (\i,0) {$*$};
\node[ink] at (3,0) {$c_3$};
\node[anchor=west] at (6.78,0) {$\displaystyle c_3=\sum_{j=0}^2d_j\epsilon_j$};
\draw[ink,->] (3,-.50)--(3,-.93);
\node[ink,anchor=north] at (3,-.94) {tested by the mask};
\end{tikzpicture}
\caption{One block for three types, in increasing order of exponent.
The reversed weights bring the three matching products to the same
slot. The other products stay inside the block. Subtracting the
padding tile in a full final row removes even those other products
before the vertical shift.}\label{fig:slots}
\end{figure}

Put $B=D^n$, $W=D^w$, $M=(B-1)/(D-1)$. Compute a signed remainder $U$
by the single equation
\begin{equation}\label{eq:packed}
 U= ([a]+D[b']+W[c'])(Z-M)
   - A^s(K^2 x+K^3 B/D)
   +\frac A2\,\frac{B-1}{A-1}-B .
\end{equation}
Symbols in brackets are constants. Subtracting $M$ removes one
copy of type zero per block, thus subtracting one from the count
without affecting any other residual. The padding term places $A/2$ at
every base-$A$ digit below $B$. Take $A$ large enough that before
this addition each signed coefficient has absolute value less than
$A/4$. There are then no carries or borrows between the digits.
At slot $s$ of each block the low bits below the $A/2$ bit are
all zero precisely when the packed residual vanishes. Reduction
successively modulo $K$ gives the individual equalities.
Thus the two required masks for the low parts of $Z,U$ are
\[
        M_Z=M\Big(D-1-\sum_{j<s}A^j\Big),\qquad
        M_U=M A^s(A/2-1).
\]
The conditions $(Z\bmod B)\perp M_Z$ and $(U\bmod B)\perp M_U$
are exactly the tile test. For the reverse argument first apply
the mask on $Z$, then the coefficient bound to its least
nonnegative residue.

\smallskip\noindent\emph{Forcing the dimensions.}
Use the two affine expressions $B=D(1+(D-1)t)$ and
$W=1+(D-1)(2r+1)$ in integer variables $t,r$. Impose
\begin{equation}\label{eq:width}
 8(B^2-Z^2-U^2-W^2)-5=\sum_{i=1}^3 d_i^2 .
\end{equation}
Define $B_2=B^2$, $N=2^{16} B_2^2$ and
\begin{equation}\label{eq:fields}
\begin{aligned}
 S&=Z+2B+4B(U+2B)+16B_2(W+2B)+64 B_2^2,\\
 T&=M_Z+4B M_U+16B_2(W-1+4B)+128 B_2^2.
\end{aligned}
\end{equation}
Impose \eqref{eq:bitX} and Lemma~\ref{lem:bit}. All constant
denominators are cleared. The masks are affine in $B$.
Before applying the lemma we already have $|B|> |W|\ge D-2$
and $|Z|,|U|<|B|$. Also $|M_Z|,|M_U|\le |B|+1$.
Hence $0<S,T<N/16$ even when $B$ is negative.

The lemma forces $|B|$ to be a power of two. The residues of powers
of two modulo $D-1$ are $1,2,4,\ldots,D/2$. They exclude negative
$B$ and force $B=D^n$. Now the first two fields in \eqref{eq:fields}
have radix $4B$ and do not overflow. Their masks inspect exactly
the required low bits. The two high padding terms are disjoint and
above the width field. For $-|B|<W<0$, the numbers
$W+2B$ and $W-1+4B$ share the bit $B$, so $W$ is positive.
Their disjointness now means $W\perp(W-1)$, forcing $W$ to be
a power of two. Its congruence and \eqref{eq:width} give
$W=D^w$ with $1\le w<n$ for integers $w,n$. The sentinel argument above now proves
soundness on encoded inputs.

Conversely take an accepting computation of sufficiently large
width, with at least two rows and the entire last row.
Every such $D^w$ is available since $(D^w-1)/(D-1)$ is odd, and
$t=(D^{n-1}-1)/(D-1)$ is integral. Use the actual word of tiles.
The last $w$ blocks of $Z-M$ vanish identically, so neither
shift produces any term above $B$, including in the off-centre
slots. Before subtracting $B$ in \eqref{eq:packed}
the highest base-$A$ digit is exactly $A/2$, since products occupy
only slots $1$ through $2s-1$. We have
$0\le Z<B/4$, $-B/2\le U<0$ and $W\le B/D$.
Thus the three squares exist, and the masks give the required
disjointness.

The variables before Lemma~\ref{lem:bit}, including the input, are
\[
       x,t,r,Z,U,d_1,d_2,d_3,B_2,N,S,T,X,Y.
\]
Equations \eqref{eq:packed}, \eqref{eq:width}, the two powers,
\eqref{eq:fields} and \eqref{eq:bitX} cost eight equations.
This gives $14-1+26=39$ unknowns and $8+18=26$ equations.

\smallskip\noindent\emph{Ordinary integer input.}
For the second assertion we must read $x$ itself. Start the machine
on a fixed blank initial configuration with the sentinel, and use
a single pulse at the beginning of row $j$ to supply the input $j$
in unary. During initialization each ordinary row appends one unary
symbol. A pulse switches to the recognition phase. The pulse bit is zero
on type zero. Add its weighted contribution to $a_j$ for each
tile type. This is a regular
test on pairs of rows, with an extra bit on the first tile.
Initialization cannot accept, and it cannot write past the right
boundary. Thus at the pulse necessarily $0\le j<w$. The initial
row may itself carry the pulse. Use a fixed initial word consisting
only of the sentinel. The initialization phase can be recognized
from the blank tape or the unary marks. On leaving that phase
write a head in an ordinary machine state and require a valid row
end. Use disjoint alphabets for the two phases apart from the
sentinel and the blank. Require the transition out of initialization
to read the entire unary prefix, copying its length faithfully.
A premature row ending would leave a nonblank top symbol to read
from state zero.

Add a fifth residual, with weight $K^4$, equating the pulse bit to
the corresponding digit of $P_0$. Make the same choices of $K,A,D$
after enlarging the alphabet. In \eqref{eq:packed} replace $x$ by
the fixed initial word and add $-A^s K^4 P_0$. Now use a separate variable
$W$ with the equation
\[
          W=1+(D-1)(2x+1)(2r+1)
\]
and add
\[
        R_0=x+(W-1)t_0,\qquad P_0=1+(W-1)R_0,\qquad
        P_*=WP_0 .
\]
Subtract $8P_0^2$ on the left of \eqref{eq:width}. Replace $N$
and the two fields \eqref{eq:fields} by
\begin{equation}\label{eq:pulse}
\begin{aligned}
 N&=2^{16}B_2 P_*,\qquad S=Z+2B+4B(U+2B),\\
 T&=M_Z+4\frac{A^s(A/2-1)}{D-1}(B_2-B)+16B_2 .
\end{aligned}
\end{equation}
Here $T$ is an integral affine expression in $t,B_2$ on solutions,
substituted throughout, since $B_2-B=B(B-1)$. Thus it needs no
variable or equation. Since $|W|\ge D-2$, the congruence
$P_0\equiv1\bmod W-1$ excludes zero. We have $|N|\ge 2^{16} B^2$
and $0<S,T<32B^2$, so the first part of Lemma~\ref{lem:bit}
forces $|B|,|W|,|P_0|$ to be powers of two. As before this gives
$B=D^n$, $W=D^w$ with $1\le w<n$. Reducing powers of two
modulo $W-1$ now forces $P_0=W^j$ for $j\ge0$, including the
positive sign. The second part of the lemma applies.
Since $S<16B^2$, the only active masks are $M_Z,4BM_U$.
The pulse is present below $B$, at position $wj$.
Reduction of $R_0$ modulo $W-1$ gives $j\equiv x\bmod W-1$.
Since $j<w$ and $|x|\le((W-1)/(D-1)+1)/2$, this forces $j=x$.

For an accepted input $x$ take the pulse on row $x$, choosing
arbitrarily large widths $w$ with
$D^w\equiv1\bmod (D-1)|2x+1|$. They exist by coprimality,
and $(D^w-1)/((D-1)(2x+1))$ is odd. Now $P_0\le B/D$, so the strict
inequality for the three-square test still holds. The added $W,R_0,t_0,P_0,P_*$ and the
elimination of $T$ cost four variables and three equations in total. Squaring and adding the equations
in either construction proves the last assertions.
\end{proof}

\par\Needspace{12\baselineskip}
\subsection{Reading an input by the position of a single tile}

\par\Needspace{9\baselineskip}
\begin{lemma}\label{lem:trigger}
For each computably enumerable set $E$ of positive integers one
can choose a power of two $D$ and $24$ fixed integral quadrics in
an input $x$ and $37$ further integer variables such that, for
every $j\ge1$, the input $x=D^j$ is accepted exactly when $j\in E$.
There is a fixed computable positive multiple $a$ of six such
that, in the homogeneous system with homogenizer $h$, every
prime dividing $h$ and not dividing $a$ divides $x$. Moreover
$h=0$ forces $x=0$. Thus adjoining the single marking
$(1+an)h-ax=1$ forces $h=1$ and $x=n$.
\end{lemma}

\begin{proof}
We describe the local checks, pack them into two binary supports,
then force the sizes used in the packing. We represent the vertical shift as a quotient $W/B$.
The product $BW$ both sets the scale for the binary test and
allows the entire mask to be an affine expression.

\smallskip\noindent\emph{Rows.}
Use a finite set of tiles checking a one-sided tape machine for
$E$. A tile carries horizontal states $l,r$ and vertical symbols
$t,b$. Use nonnegative codes, with zero for the horizontal start
state and the vertical blank. Use distinct nonzero symbols
$\tau,\sigma$ for the initial and ordinary left sentinels.
Reserve a symbol $\kappa$ larger than all the other vertical codes
for output only. A word of $n$ tiles of width $w>0$ must satisfy
\[
 l_i=r_{i-1},\qquad
 t_i+\kappa[i=n-1]=b_{i-w}+\tau[i=0]\qquad (0\le i<n),
\]
with missing earlier symbols zero. Type $0$ is a padding tile with
all four codes zero. All other tiles read a sentinel exactly when
their incoming state is zero. Only a valid row ending returns
to zero.

The first tile reads $\tau$ and writes $\sigma$. The rest of
the first row reads blanks. On its bottom it writes a unary
word with one symbol per pair of cells, marking the first symbol
with the initial head. More precisely the odd positions
$1,3,\ldots,2j-1$ carry unary symbols. The intervening even
positions are separators, and at position $2j$ a distinguished
tile of type $1$ writes the end marker. This regular check requires
exactly one occurrence of type $1$, with the same transition for
all $j\ge1$. One may finish the row with blanks.

Ordinary rows copy $\sigma$ and check the pair consisting of a
configuration and its successor. This is a finite automaton test,
since the strings agree outside one window of at most two cells
implementing the transition, with exactly one head and no move
past either end. No sentinel is written in the interior. A separate
terminal branch reads $\sigma$ and writes zeros until it finishes
with output $\kappa$ and state zero, possible only after reading
an accepting head. No other tile writes $\kappa$. Type $1$ occurs
only in initialization.

The last matching condition forces the terminal output exactly
$w$ places earlier, so $n>w$. Before the terminal branch each
sentinel forces the next sentinel exactly $w$ positions later.
An earlier return to zero within such a row merely pads out both
strings by blanks, since no other interior tile can follow it.
Thus every completed step is genuine and the terminal branch
witnesses acceptance. Conversely every accepting run fits arbitrarily
large widths. End the terminal branch in the last column and append
one whole row of padding tiles. Its last tile matches the output
$\kappa$ by the displayed condition.

\smallskip\noindent\emph{Packing.}
Let $s$ be the number of types, numbered from $0$ to $s-1$,
and write $e_i=[i=1]$ for the distinguished type. We use four
residuals. The first counts the selected tiles minus one. The
next two check the two matching conditions. The fourth compares
the indicator for the distinguished type to a prescribed bit.
Choose a power of two $K$ so large that each residual has absolute
value less than $K/2$, even if any subset of types is selected at
each position. Put
\[
 a_i=1+Kl_i+K^2t_i+K^3 e_i,\qquad
 b'_i=-Kr_i,\qquad c'_i=-K^2 b_i,
\]
where the indices now denote types. For a sufficiently large power
of two $A$ put
\[
 D=A^{2s+1},\qquad C_0=A^s K^3,\qquad
 [d]=\sum_{i=0}^{s-1} d_i A^{s-i}.
\]
Require $16\le C_0<D/4$. In a base-$D$ block encoding a subset as
$\sum_i\epsilon_i A^i$ with $\epsilon_i\in\{0,1\}$, the coefficient
at slot $s$ after multiplication by $[d]$ is $\sum_i d_i\epsilon_i$.
All products occupy slots $1$ through $2s-1$.

We allow one extra term $(K^3/4)A^s$ in a block of the encoding.
Its products occupy only slots $s+1$ through $2s$ and so have
no effect at slot $s$. This precaution will handle a possible
spill of the moving input into the next field.

Use the affine expressions
\[
 B=D(1+(D-1)t),\qquad W=D(1+(D-1)r),\qquad
 M=\frac{B-1}{D-1}=1+Dt .
\]
The intended powers are $B=D^n$ and $W=D^{n+w}$.
Put $\alpha=[a]+D[b']$, $\gamma=[c']\ne0$, and define $U$ by
one quadratic equation
\begin{equation}\label{eq:triggerpack}
\begin{aligned}
 BU={}&(B\alpha+W\gamma)(Z-M)\\
 &-BA^sK^2\big(\tau-\kappa B/D\big)
       +\frac A2\,B\,\frac{B-1}{A-1}-B^2 .
\end{aligned}
\end{equation}
All these coefficients are integral since $D\mid B$ and
$(B-1)/(A-1)=M(D-1)/(A-1)$.

When the intended powers hold, divide by $B$ and work modulo $B$.
Suppose the least residue of $Z$ has the subset format, possibly
with the allowed extra term. For a bit string $p_0,\ldots,p_{n-1}$
write $P=\sum_i p_i D^i$. In $U-C_0 P$ the coefficient at slot
$s$ of block $i$ before adding the $A/2$ digits is the sum of the
four residuals with weights $1,K,K^2,K^3$, using $p_i$ as the
prescribed bit. Indeed subtracting $M$ from $Z$ subtracts one
copy of type $0$ in each block, affecting only the count in
the central slot.
Choose $A$ large enough that \emph{every} coefficient before
padding has absolute value less than $A/4$. This is possible by
summing the absolute values of the fixed tile and constant
contributions, including the extra term with coefficient $K^3/4$.
The padding adds $A/2$ at every slot, so there are no carries
or borrows. The bits below the $A/2$ bit in slot $s$ are zero
precisely when the packed residual vanishes, which by reduction
successively modulo $K$ is equivalent to all four checks.
Consequently the required mask on $U-C_0P$ is
\[
 M_U=M A^s(A/2-1).
\]
The mask enforcing the subset format on a block string without
the extra term is $M_Z=\lambda(B-1)$, where
\[
             \lambda=1-\frac{\sum_{i=0}^{s-1}A^i}{D-1}
                         \quad\text{lies in }(1/2,1).
\]

\smallskip\noindent\emph{Forcing the dimensions.}
After division by $B$, equation~\eqref{eq:triggerpack} has the
form
\[
       U=(\alpha+\gamma R)(Z-M)+c B+d,\qquad R=W/B
\]
with fixed rational $c,d$. Choose an integer $J_0\ge16$ so large
that
\[
       |\alpha+\gamma R|>4(\sqrt R+|c|+|d|)
                         \qquad(R>J_0).
\]
This choice is effective since $\gamma\ne0$. In addition to
\eqref{eq:triggerpack}, impose three equations
\begin{equation}\label{eq:triggerfields}
\begin{aligned}
 N&=2^{16}BW,\\
 S&=U-C_0x^2+2W+4W(Z+2B),\\
 8(BW-J_0B^2-Z^2-U^2-C_0^2x^2)-5&=d_1^2+d_2^2+d_3^2 .
\end{aligned}
\end{equation}
Use the affine expression
\[
       T=M_U+4\lambda\big(N/2^{16}-W\big)=M_U+4W M_Z .
\]
Impose \eqref{eq:bitX} and the system of Lemma~\ref{lem:bit},
substituting the affine expression for $T$ and clearing constant
denominators. The second expression shows integrality.

The three-square equation forces $BW>J_0B^2$, so $R>J_0$ and
$B,W$ have the same sign. We have
\[
 |U|<\sqrt{BW}<|W|/4,\qquad C_0x^2<BW/C_0,\qquad
 |Z-M|\le\frac{|U|+|cB|+|d|}{|\alpha+\gamma R|}<|B|/4 .
\]
Since $|B|,|W|\ge D$ we have $|M|<|B|/4$, so $|Z|<|B|/2$. Thus
$0<S,T<16BW<N/16$ even if both signs are negative.
Lemma~\ref{lem:bit} forces $N$, hence $|B|,|W|$, to be powers of
two, and gives $S\perp T$. The residues of powers of two modulo
$D-1$ run by doubling from $1$ to $D/2$, excluding $-1$.
Thus the affine expressions force $B=D^n$ and $W=D^{n+w}$
with $n,w>0$.

\smallskip\noindent\emph{Reading the input.}
Let $x=D^j$. First suppose $x^2<W$. Then $x^2\le W/D$ and
\[
                 0<U-C_0x^2+2W<4W .
\]
The high field of the disjointness test therefore imposes the
mask $M_Z$ on $Z\bmod B$. The low field imposes $M_U$ on
$(U-C_0x^2)\bmod B$, since $B\mid W$. If $x^2<B$ this prescribes
the single distinguished tile at index $2j$, so the initial row
supplies exactly input $j$. If $B\le x^2<W$, it prescribes no
distinguished tile, which is impossible.

It remains to exclude $x^2\ge W$. Write $x^2=WD^k$ with $0\le k<n$,
using $C_0^2x^2<BW$. In this case
\[
        S=U+2W+4W\big(Z-(C_0/4)D^k+2B\big).
\]
The first field is again between zero and $4W$. Thus
$(Z-(C_0/4)D^k)\bmod B$ has the subset format and $Z\bmod B$
has exactly the allowed extra term in block $k$, with no carry.
The low field checks $U\bmod B$ against $M_U$. By the packing
argument this again certifies a word with no distinguished tile,
a contradiction.

Conversely take an accepting word with the dimensions specified
above, using a width so large that $D^w>J_0+2$. Put $B=D^n$,
$W=D^{n+w}$. The word gives $0\le Z<B/4$. In
\eqref{eq:triggerpack} after division by $B$ there is no spill
beyond the last block. Indeed the entire last row of $Z-M$
vanishes block by block, so even the off-centre coefficients
of both shifted products stay below $B$. Before subtracting $B$ the
padded value belongs to $[B/2,B)$ by its top digit, so $|U|\le B/2$.
Also $x^2=D^{2j}<B$ and we may take $B>C_0^2$. Thus the
three-square equation is soluble by Legendre's theorem. Both
masks pass, so Lemma~\ref{lem:bit} supplies the remaining witnesses.

Besides $x$ the variables preceding the binary test are
\[
                 t,r,Z,U,d_1,d_2,d_3,N,S,X,Y .
\]
Equations \eqref{eq:triggerpack}, \eqref{eq:triggerfields} and
\eqref{eq:bitX} cost six equations. The totals are $11+26=37$
unknowns and $6+18=24$ equations.

Finally put $a=6C_0|\gamma|(D-1)$. In the homogeneous system take a
prime dividing $h$ but not $a$. The equation for $N$ gives
$BW=0$ modulo that prime. If $B=0$ then $(D-1)M=B-h$ gives
$M=0$, and \eqref{eq:triggerpack} gives $W\gamma Z=0$,
using the integral affine expressions
for the quotients there. In either case $WZ=0$, and the equation
for $S$ now gives $C_0x^2=0$ modulo the prime. At $h=0$ this
argument works over $\Q$ as well. A marking of value one forces
$h$ coprime to $a$ and to $x$, hence $h=\pm1$. Reduction modulo
$a$ gives $h=1$, and the marking then gives $x=n$.
\end{proof}

\subsection{Universal pairs}

Use the convention of \cite[Definition~0.2]{Bayer}. A pair $(\nu,\delta)$
is universal over a domain of unknowns if every enumerable subset of
$\mathbb N$ has a single polynomial representation in at most $\nu$
unknowns there, of total degree at most $\delta$ including the parameter.
For comparison, the bounds of Jones discussed after
\cite[Corollary~B]{Bayer} are $(58,4)$ and $(32,12)$ over
$\mathbb N$, the latter stated without proof.

\begin{corollary}\label{cor:pairs}
The following pairs are universal.
\[
\begin{array}{c|rrrrrr}
\delta &4&6&8&12&16&20\\ \hline
\nu\ \text{over }\mathbb N&38&32&27&25&22&21\\
\nu\ \text{over }\Z&43&37&32&30&27&26
\end{array}
\]
In particular $(11,\eta(27,8))$ is universal over $\Z$, where
\[
 \eta(27,8)=15616+233856\cdot8+
 (233952\cdot8+467712\cdot64)17^{28}<9.018\cdot10^{41}.
\]
\end{corollary}
\begin{proof}
Start with the ordinary input construction of Theorem~\ref{thm:quartic}.
For nonnegative unknowns express
$B^2-Z^2-U^2-W^2-P_0^2$ as one plus a nonnegative slack,
saving two variables. Replace $J,R$ by the two nonnegative unknowns
$J+2R-1,J-2R-1$, saving the three $r_i$ and their equation.
This enforces $J>2|R|$. Although the inverse change is rational,
$J=X+1+k(a-L)$ and $R=C-LJ$ ensure integrality. Clear constant
denominators. Use $U+B,-G,-GH$ in place of $U,G,GH$.

All these signs are attainable. For the accepting run $t,r,t_0,R_0$
are nonnegative, as is $U+B$. In the Lucas construction all of
$L,V,a,P,C,J$ are positive and $J\ge X+1$, giving $k\ge0$.
Also $C\ge (2a-1)^{m-1}>V$, giving $o>0$.
Choose positive square roots. Then $E=P_{mC}>0$, $F=T_{mC}>0$,
$G<-1$ and $H=\psi_m(2G)>C>m$. These choices make $c,u,v,w_0$
and the remaining variables nonnegative. This proves the quartic
column by summing squares.

For the other columns we give the full substitution list. Put
$C_2=C^2$, $E_1=aE$, $H_1=GH$. The following $20$ variables are
explicit assignments, using $H=C+vF$ for its definition.
\[
 U,W,R_0,P_0,B_2,P_*,N,S,Y,X,V,L,a,J_1,C_2,E,E_1,G,H,H_1 .
\]
Retain the assignments in the indicated row and substitute the others
recursively before squaring. All substitutions are integral, since
$D\mid B$ and $D-1\mid B-1$. For the nonnegative formulation the
signs of deleted variables are immaterial in the reverse direction.
The strict inequalities and the two integrality equations for
$J,R$ are retained.

\[
\begin{array}{c|l}
\text{maximum degree before squaring}&\text{retained assignments}\\ \hline
3 & U,W,P_0,B_2,N,Y,X,V,a,J_1,E,E_1,H,H_1\\
4 & W,P_0,N,Y,X,a,J_1,E,H_1\\
6 & P_0,N,Y,X,a,C_2,G\\
8 & W,N,X,a\\
10 & N,X,a
\end{array}
\]
For example in the degree-four row $U,P_*,B_2,G,H,E_1$ have degree
at most two, $S$ at most three, and the expression defining $X$
has degree at most four. For the last row $W,R_0,P_0$ have degrees
at most $2,3,5$, so $P_*$ has degree at most seven and the largest
degree in the ball inequality is at most ten.
The remaining products are checked by adding degrees, using degree
one at every retained assignment. This gives the table.
The eleven-variable assertion follows from \cite[Theorem~A]{Bayer}.

With the sparse inputs in Lemma~\ref{lem:trigger} the same changes
of variables give undecidability with $32$ nonnegative unknowns
at degree four. Use $U+W$ in this case since $|U|<W$ on the
chosen runs. Over $\Z$ the $37$ unknowns of that lemma suffice.
These last two assertions are decision lower bounds for quartics
with a parameter, while the table gives representations on every
natural input.
\end{proof}

\par\Needspace{6\baselineskip}
\section*{A question}
Can a single normal anticanonical surface of either type in
Theorem~\ref{thm:seven} have undecidable $\mathcal U_X$?
A positive answer gives $b_{\min}=7$. A decision procedure for
each fixed model would imply $b_{\min}\ge8$.


\begin{thebibliography}{99}
\raggedright
\bibitem{AtSpin} M. F. Atiyah, Riemann surfaces and spin structures, \emph{Ann. Sci. \'Ecole Norm. Sup.} 4 (1971), 47--62.
\bibitem{ABS} M. F. Atiyah, R. Bott and A. Shapiro, Clifford modules, \emph{Topology} 3 Suppl. 1 (1964), 3--38.
\bibitem{AS} M. F. Atiyah and I. M. Singer, The index of elliptic operators III, \emph{Ann. of Math.} 87 (1968), 546--604.
\bibitem{Baker} A.~Baker, \href{https://doi.org/10.1098/rsta.1968.0010}{Contributions to the theory of Diophantine equations. I. On the representation of integers by binary forms}, \emph{Philos. Trans. Roy. Soc. London Ser. A} \textbf{263} (1968), 173--191.
\bibitem{BC} A.~Baker and J.~Coates, \href{https://doi.org/10.1017/S0305004100045904}{Integer points on curves of genus 1}, \emph{Proc. Cambridge Philos. Soc.} \textbf{67} (1970), 595--602.
\bibitem{Barden} D. Barden, \href{https://doi.org/10.2307/1970702}{Simply connected five-manifolds}, \emph{Ann. of Math.} (2) 82 (1965), 365--385.
\bibitem{Bayer} J.~Bayer, M.~David, M.~Hassler, Yu.~Matiyasevich and D.~Schleicher, \emph{Diophantine equations over $\Z$: Universal bounds and parallel formalization}, \href{https://arxiv.org/abs/2506.20909v3}{arXiv:2506.20909v3} (2026).
\bibitem{Scalable} A. Berdnikov and F. Manin, \href{https://arxiv.org/abs/1912.00590}{Scalable spaces}, \emph{Invent. Math.} 229 (2022), 1055--1100.
\bibitem{BB} M. Bhargava and A. Burungale, \emph{A Diophantine definition of $\Z$ in $\Q$}, \href{https://arxiv.org/abs/2611.16130v2}{arXiv:2611.16130v2} (2026).
\bibitem{BM} G. Brumfiel and J. Morgan, \emph{The Pontrjagin dual of $4$-dimensional spin bordism}, \href{https://arxiv.org/pdf/1803.08147\#page=11}{arXiv:1803.08147} (2018), \S2.1, pp.~11--12.
\bibitem{EGHP} D.~Eisenbud, M.~Green, K.~Hulek and S.~Popescu, \href{https://arxiv.org/abs/math/0404517}{Small schemes and varieties of minimal degree}, \emph{Amer. J. Math.} 128 (2006), 1363--1389.
\bibitem{Faltings} G. Faltings, Endlichkeitss\"atze f\"ur abelsche Variet\"aten \"uber Zahlk\"orpern, \emph{Invent. Math.} 73 (1983), 349--366.
\bibitem{FK} M. Freedman and R. Kirby, A geometric proof of Rochlin's theorem, \emph{Proc. Sympos. Pure Math.} 32, Part 2 (1978), 85--97.
\bibitem{GanzFrontier} D.~Ganz, \emph{The decidability frontier of Diophantine problems: few unknowns, fields, function rings, incidence geometry, varieties, manifolds and semirings}, \href{https://hexagonmath.org/2612.00860v1}{Hexagon 2612.00860v1}, 9 December 2026.
\bibitem{Gahlen} V. C. Gahlen, \href{https://d-nb.info/127659738X/34}{Quaternionic line bundles on spin $7$-manifolds}, doctoral thesis, Freiburg (2022), \S7.
\bibitem{Gaifullin} A. A. Gaifullin, \emph{Configuration spaces, bistellar moves, and combinatorial formulae for the first Pontryagin class}, \href{https://arxiv.org/abs/0912.3933}{arXiv:0912.3933} (2009).
\bibitem{Ganz} D. Ganz, \emph{Arithmetic and universality in six-dimensional topology: Spherical classes, simultaneous extensions and the limits of local tests}, \href{https://hexagonmath.org/2612.01531v1}{Hexagon 2612.01531v1}, 13 December 2026.
\bibitem{GS} F. Grunewald and D. Segal, \href{https://doi.org/10.1017/S030500410005787X}{How to solve a quadratic equation in integers}, \emph{Math. Proc. Cambridge Philos. Soc.} 89 (1981), 1--5.
\bibitem{Johnson} D. Johnson, \href{https://doi.org/10.1112/jlms/s2-22.2.365}{Spin structures and quadratic forms on surfaces}, \emph{J. London Math. Soc.} (2) 22 (1980), 365--373.
\bibitem{KS} R. C. Kirby and L. C. Siebenmann, \emph{Foundational essays on topological manifolds, smoothings, and triangulations}, Annals of Mathematics Studies 88, Princeton University Press, 1977.
\bibitem{KT} R. C. Kirby and L. R. Taylor, Pin structures on low-dimensional manifolds, \emph{Geometry of Low-Dimensional Manifolds, 2}, London Math. Soc. Lecture Note Ser. 151, Cambridge University Press, 1990, 177--242.
\bibitem{Laza} R.~Laza, \href{https://doi.org/10.1090/S1056-3911-08-00506-7}{The moduli space of cubic fourfolds}, \emph{J. Algebraic Geom.} \textbf{18} (2009), 511--545, \href{https://arxiv.org/abs/0704.3256}{arXiv:0704.3256}.
\bibitem{Li} P. Li, J. Pan and J. Wu, \href{https://doi.org/10.1112/tlm3.70010}{Cohomotopy sets of $(n-1)$-connected $(2n+2)$-manifolds for small $n$}, \emph{Trans. London Math. Soc.} (2025).
\bibitem{CilRus} C.~Ciliberto and F.~Russo, \href{https://doi.org/10.1016/j.aim.2004.10.008}{Varieties with minimal secant degree and linear systems of maximal dimension on surfaces}, \emph{Adv. Math.} 200 (2006), 1--50.
\bibitem{DolgachevCAG} I.~V.~Dolgachev, \emph{Classical algebraic geometry. A modern view}, Cambridge University Press, 2012.
\bibitem{CFOSS} J.~E.~Cremona, T.~A.~Fisher, C.~O'Neil, D.~Simon and M.~Stoll, \href{https://doi.org/10.1090/S0025-5718-2014-02858-5}{Explicit $n$-descent on elliptic curves. III. Algorithms}, \emph{Math. Comp.} \textbf{84} (2015), 895--922, \href{https://arxiv.org/abs/1107.3516}{arXiv:1107.3516}.
\bibitem{DPRM} Yu. V. Matiyasevich, Enumerable sets are Diophantine, \emph{Soviet Math. Dokl.} 11 (1970), 354--358.
\bibitem{RM} R. Miller, HTP-complete rings of rational numbers,
\emph{J. Symbolic Logic} 87 (2022),
\href{https://doi.org/10.1017/jsl.2021.96}{doi:10.1017/jsl.2021.96}.
\bibitem{Miller} T. J. Miller, On the formality of $(k-1)$-connected compact manifolds of dimension less than or equal to $4k-2$, \emph{Illinois J. Math.} 23 (1979), 253--258.
\bibitem{Sacks} G. E. Sacks, \emph{Higher recursion theory}, Perspectives in Mathematical Logic, Springer, 1990.
\bibitem{Silverman} J. H. Silverman, \emph{The arithmetic of elliptic curves}, 2nd ed., Graduate Texts in Mathematics 106, Springer, 2009.
\bibitem{Toda} H. Toda, \emph{Composition methods in homotopy groups of spheres}, Annals of Mathematics Studies, vol.~49, Princeton University Press, Princeton, NJ, 1962.
\bibitem{Wall} C. T. C. Wall, Classification problems in differential topology V. On certain $6$-manifolds, \emph{Invent. Math.} 1 (1966), 355--374; corrigendum, ibid. 2 (1966), 306.
\end{thebibliography}
\end{document}